\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm,mathrsfs}
\usepackage[margin=28mm,headheight=15pt]{geometry}
\usepackage{booktabs,longtable,array,enumitem,xcolor,fancyhdr}
\usepackage{graphicx,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Eo}{E^{\circ}}
\newcommand{\CC}{C_{\circ}}
\newcommand{\kk}{\mathfrak k}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathcal D}
\newcommand{\Hh}{\mathbb H}
\newcommand{\DD}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\var}{\mathrm{var}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ran}{\operatorname{ran}}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=22pt}
\allowdisplaybreaks[2]
\hypersetup{pdfauthor={Alberto Gandolfi},pdftitle={Towards a conformal field theory of critical percolation. II. Scalar responses and null identities},pdfsubject={Scalar responses, null identities, and connections with small obstacles}}

\makeatletter
\newcommand{\equationalias}[2]{%
  \@ifundefined{r@#2}{}{%
    \protected@write\@auxout{}{\string\newlabel{#1}{\csname r@#2\endcsname}}%
    \@ifundefined{r@#2@cref}{}{%
      \protected@write\@auxout{}{\string\newlabel{#1@cref}{\csname r@#2@cref\endcsname}}%
    }%
  }%
}
\makeatother

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\centering
\vspace*{10mm}
{\LARGE\bfseries Towards a conformal field theory\par
of critical percolation.\par
II. Scalar responses and null identities\par}
\vspace{8mm}
{\large Alberto Gandolfi\textsuperscript{1,2}\par}
\vspace{5mm}
\begin{minipage}{0.96\textwidth}
\centering\small
\textsuperscript{1}Division of Science, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, United Arab Emirates.\par
\vspace{3mm}
\textsuperscript{2}NYUAD Center for Interdisciplinary Data Science \& AI (CIDSAI),\\
NYUAD Research Institute, New York University Abu Dhabi,\\
PO Box 129188, Abu Dhabi, UAE.\par
\vspace{3mm}
Email: \href{mailto:ag189@nyu.edu}{ag189@nyu.edu}\par
\end{minipage}\par
\vspace{6mm}
{\small  December 18, 2026\par}
\vspace{6mm}
\begin{minipage}{0.93\textwidth}
\begin{abstract}
We continue the construction of the  percolation CFT on the triangular lattice. Given that two sites are connected, we determine the asymptotic probability that every open path joining them intersects a shrinking disk. This leads to the construction of a scalar field of dimension $5/4$. We relate its correlations to those of the microscopic energy field introduced by Camia and Feng through a mesh-dependent factor whose convergence remains open.

We prove the level-two null identities for the scalar field and use them together with the Ward identities of Paper~I to compute the four-point function with two scalar and two density insertions. This function describes the joint effect of two circular obstacles on a connection. We show that it takes both signs, depending on whether the obstacles are more likely to be successive bottlenecks or to lie on alternative routes.

We consider two limits of this same four-point function. As the centers of the disks approach each other, the leading term is determined by the stress tensor of Paper~I. As an endpoint of the connection approaches one of the centers, the leading term after angular averaging is given by the density field. The first correction reveals a further primary field of dimension $77/48$, already present in the proposed percolation spectrum. We construct its joint correlations and compute its two-point function.
\smallskip

{\bf Status of this version.} This is a preliminary preprint. The detailed verification of the mathematical arguments and their dependencies is ongoing and is not yet complete. The manuscript is being made public to make the arguments available for scrutiny and discussion while this verification continues. Its mathematical claims should therefore be regarded as provisional.
\end{abstract}
\end{minipage}
\vfill
\end{titlepage}
\hypersetup{pageanchor=true}
\pagenumbering{roman}
\begingroup
\small
\linespread{0.96}\selectfont
\setlength{\parskip}{0pt}
\tableofcontents
\endgroup
\clearpage
\pagenumbering{arabic}

\section{Introduction}\label{sec:introduction}

In Paper~I~\cite{StressPaper} we constructed the bulk holomorphic stress tensor $T$ of critical site percolation on the triangular lattice by studying how the probability of a connection between two distant sites depends on the orientation of a small elliptical obstacle. Here we study how the introduction of a circular obstacle changes this probability. In particular, given that the two sites are connected, we determine the asymptotic probability that every open path joining them intersects a small disk centered at a prescribed point.

We thus construct a scalar field $\Eo$ of dimension $5/4$, together with its joint correlations with the density field $\Phi$ introduced by Camia~\cite{Camia} and with both components $T$ and $\bar T$ of the stress tensor. The field $\Eo$ is generated by closing all sites in a disk of radius $\varepsilon$ centered at the point of insertion. We divide the resulting decrease in the normalized connection probability by $\varepsilon^{5/4}$ and let $\varepsilon$ tend to zero after taking the mesh limit. We show that, in the separated correlations considered below, an insertion of the microscopic energy field introduced by Camia and Feng~\cite{CFEnergy} can be replaced, up to an error tending to zero, by $k_a\Eo$, where $k_a$ depends only on the lattice mesh $a$.

We prove the level-two null identities for $\Eo$ and use them together with the Ward identities of Paper~I to determine explicitly the four-point function
\[
 \langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle .
\]
Here $u$ and $v$ are the endpoints of a connection and $z$ and $w$ are the centers of two circular obstacles. To measure their joint effect, we subtract the loss in connection probability due to closing both disks from the sum of the losses due to closing each disk separately.

We consider two different limits of this same four-point function. In both cases we first take the mesh limit and then let the radii of the disks tend to zero, keeping the four points distinct.

If we let $w$ approach $z$, keeping $u$ and $v$ fixed, the leading term depends on the direction of the line joining the two centers. It is given by the correlations of $T$ and $\bar T$ with $\Phi(u)$ and $\Phi(v)$ (Proposition~\ref{prop:scalar-scalar-stress}). Thus, by varying the relative positions of two circular obstacles, we recover the directional response obtained in Paper~I by rotating a single ellipse.

If we let the endpoint $v$ approach $z$, keeping $w$ and $u$ fixed, we obtain a different result. Let $r=|v-z|$ and average over the direction of approach. To leading order, the normalized joint effect of the two obstacles is obtained by placing the endpoint at $z$ and multiplying the effect of the remaining obstacle by $\CC r^{-5/4}$. In terms of the fields, the leading term in the angular average of $\Eo(z)\Phi(v)$ is $\CC r^{-5/4}\Phi(z)$.

Subtracting the leading term and rescaling the remainder in correlations with any finite number of separated density, scalar and stress insertions, we construct a second primary field $\Psi$ in the fusion of $\Eo$ with $\Phi$. Returning to the four-point function above, we find that the first correction to its angular average is of relative order $r^{3/2}$ and is determined by the three-point function $\langle\Psi(z)\Eo(w)\Phi(u)\rangle$. This correction is strictly negative (Corollary~\ref{cor:near}), which proves, in particular, that $\Psi$ is nonzero.

\medskip

\section{Previous results}\label{sec:background}

\subsection{Density correlations and percolation estimates}
Density correlations encode the connections between marked points. Camia introduced the cluster-sign density field and studied its conformal covariance \cite[Section~1.2]{Camia}. Averaging independent symmetric signs selects configurations in which every marked cluster contains an even number of marks. For the existence and covariance of this sum we use the fixed-root argument of Paper~I \cite[Theorem~10.1 and Lemma~11.1]{StressPaper}. The density has dimension $5/48$. We normalize its plane two-point coefficient to one in Section~\ref{subsec:formal-density}.

For the full scaling limit and the exploration path in a Jordan domain we use Camia and Newman \cite{CN,CNPath}. For deterministic positive-scale observations we use the simply connected cluster collection and the restricted quad-crossing configuration in the respective settings of Camia, Conijn and Kiss \cite[Theorems~7.1 and~9.5]{CCK}. The boundary-partition argument in Section~\ref{six:section} constructs its crossings on a common sample of free colors. One-arm ratios, quasi-multiplicativity, and polychromatic arm exponents control the connection events used below \cite{LSW,SW,GPS}. Zhan's two-curve Green theorem gives the positive small-disk asymptotic for a selected pair of SLE$_6$ curves, with relative error exponent $11/15$ \cite[Theorem~1.1, (1.1)--(1.3)]{ZhanGreen}. Section~\ref{sec:scalar-construction} transfers this estimate to the complete signed connectivity response.

The coupling behind the leading fusion is related to the open-circuit arguments in Camia \cite[Lemma~2.1]{Camia} and the connected-cutset construction of Hillairet \cite[Lemmas~2.1--2.3 and Section~2.5]{Hillairet}. The extension needed here keeps the parity of every marked component and all its unmarked outgoing connections. It also keeps the survival probabilities when a signed local response is propagated through an annulus.

\subsection{The inputs from Paper I}
Paper~I supplies the complete-record boundary-strip estimate, protected exploration, and angular stabilization used to construct the stress tensor \cite[Theorems~4.3, 8.4, and 9.1]{StressPaper}. Its finite-hole density theorem provides the fixed-radius mesh limits and the bounded exterior completions \cite[Theorem 10.1 and Sections 15--16]{StressPaper}. The holomorphic stress hierarchy and local contour operations are given in \cite[Theorem~17.1 and Appendix~A.3]{StressPaper}.

We use these statements on their specified record spaces and domain classes. Section~\ref{sec:inputs} recalls the conventions needed here and explains how parity labels enter the completion. Section~\ref{sec:scalar-construction} then proves the scalar extension and the Ward hierarchy containing both stress chiralities. All locators for Paper~I refer to Revision C, December 7, 2026, cited in the bibliography.

\subsection{Analytic blocks and related field constructions}
The screening integrals used for the six-tip calculation appear in the Coulomb-gas formulas of Flores, Kleban and Ziff \cite[Section~3.1.3, (53), (55)--(56)]{FKZ}. We use their analytic form and prove its identification with the complete signed disk response in Section~\ref{six:section}. The weight $77/96$ occurs in the one-cluster spectrum of Jacobsen and Saleur \cite[(77)]{JS}, following an earlier occurrence in the candidate spectrum of Picco, Ribault and Santachiara \cite[(2.7)]{PRS}. The subsequent development of that spectrum is described in \cite{JS,HJS}. The mixed conformal blocks and their fusing coefficients appear in \cite[Section~4.1.1]{HJS} and \cite[Appendix~A.1]{He}. Our four-point calculation fixes their normalization for the disk-deletion observable.

Camia and Feng study the logarithmic term in the four-density correlation \cite[Theorem~1.1 and Section~3.2]{CFLog}. They also define a microscopic energy from a centered sign pair and a logarithmic partner from a mesoscopic density pair \cite[(1.8), (1.15), and (1.18)--(1.26)]{CFEnergy}. Section~\ref{sec:energy-identification} uses the four-arm coupling and strong separation of Garban, Pete and Schramm \cite[Proposition~3.1 and Lemma~3.3]{GPS} and the sharp arm estimates of Du, Gao, Li and Zhuang \cite[Theorem~1.3]{DGLZ} to compare the microscopic energy with the disk response independently of the mixed-correlation limits in \cite[Theorem~1.4, (1.9), (1.11)]{CFEnergy}. Pivotal responses also enter the construction of near-critical percolation \cite{GPS,NearCritical}.

Dub\'edat's boundary-SLE fusion arguments give a related use of null equations and regularity to identify collision coefficients \cite[Sections~4--5]{Dubedat}.

The probabilistic development of Liouville conformal field theory provides a useful comparison. Kupiainen, Rhodes and Vargas establish Ward identities, second-order BPZ equations, and a degenerate four-point formula under their stated charge restrictions \cite[arXiv version, Theorems~2.1--2.3]{KRVLocal}. Baverez and Wu identify irreducible quotient modules and the vanishing of singular descendants for negative Kac charges \cite[Theorem~1.2 and (1.6)]{BWIrreducible}. In the present setting the vanishing identity is proved through finite-tip percolation responses and localization. Guillarmou, Kupiainen, Rhodes and Vargas subsequently establish a convergent four-point bootstrap and crossing symmetry for Liouville theory \cite[Theorem~1.1 and Corollary~1.2]{GKRVBootstrap}. This suggests further questions about compatible overlapping fusions and complete field expansions for percolation.

\section{Outline of the results}\label{sec:overview}

\noindent\textbf{A single circular obstacle.}
Let $u,v,z$ be distinct points in the plane. On the lattice of mesh $a$, denote by $p_a$ the probability that the sites nearest to $u$ and $v$ belong to the same open cluster, and by $p_a^D$ the probability that an open path joins them avoiding $D$. Equivalently, $p_a^D$ is the connection probability after closing all sites in $D$. For $D=B_\varepsilon(z)$, we obtain
\[
 \lim_{\varepsilon\downarrow0}\lim_{a\downarrow0}
 \frac{p_a-p_a^D}{\varepsilon^{5/4}p_a}
 =\frac{\langle\Eo(z)\Phi(u)\Phi(v)\rangle}
        {\langle\Phi(u)\Phi(v)\rangle}
 =\CC\left(\frac{|u-v|}{|z-u|\,|z-v|}\right)^{5/4},
 \qquad \CC>0.
\]
The exponent $5/4$ is the four-arm exponent of critical percolation~\cite{SW}. In fact, for the closing of the disk to destroy the connection, two open paths must extend from its vicinity towards the marked sites, separated on either side by closed paths.

As in Paper~I, we surround the obstacle by a larger disk and record which sites on its boundary are open and which of them are connected by open paths in its interior. We estimate how closing the inner disk changes the joint law of these boundary colors and connections. This allows us to construct correlations with any fixed finite number of separated insertions of $\Eo$, taking the mesh limit first and then letting the radii tend to zero at arbitrary relative rates (Theorems~\ref{thm:scalarrow} and~\ref{thm:scalarjoint}).

\medskip
\noindent\textbf{Two circular obstacles.}
Consider now two disjoint disks $D=B_\varepsilon(z)$ and $D'=B_\delta(w)$ away from $u$ and $v$. Applying the same prescription twice gives
\[
 \mathcal I(z,w;u,v)
 :=\frac{\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle}
         {\langle\Phi(u)\Phi(v)\rangle}
 =\lim_{\varepsilon,\delta\downarrow0}\lim_{a\downarrow0}
   \frac{p_a-p_a^D-p_a^{D'}+p_a^{D\cup D'}}
        {p_a\,\varepsilon^{5/4}\delta^{5/4}} .
\]
Already at fixed mesh, the numerator on the right is the difference of two probabilities. The first is the probability that the sites are connected and every connecting path intersects both disks. The second is the probability that there is a path avoiding $D$ and a path avoiding $D'$, but no path avoiding their union. Thus the two disks can either be successive bottlenecks for the same connection or lie on alternative routes.

We show that either of these two contributions can prevail. For instance, let $u=-1$, $v=1$ and place the centers of the disks at $z=-s\mathrm e^{i\theta}/2$ and $w=s\mathrm e^{i\theta}/2$. It follows from Proposition~\ref{prop:scalar-scalar-stress} that, as $s\downarrow0$,
\[
 \mathcal I(z,w;-1,1)=A\,s^{-1/2}\cos(2\theta)+O(s^{1/2}),\qquad A>0 .
\]
Here we first let both disk radii tend to zero at fixed $s$ and only then let $s$ tend to zero.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 markedpoint/.style={circle,fill=black,inner sep=1.45pt},
 exampledisk/.style={circle,draw=blue!55!black,fill=blue!10,inner sep=3.5pt}]
\foreach \shiftx/\ang in {0/0,7.3/90}{
 \begin{scope}[shift={(\shiftx,0)}]
  \draw[black!35,densely dashed] (-2.65,0)--(2.65,0);
  \node[markedpoint,label=left:{$u$}] at (-2.65,0) {};
  \node[markedpoint,label=right:{$v$}] at (2.65,0) {};
  \ifnum\ang=0
   \node[exampledisk,label=above:{$z$}] at (-.50,0) {};
   \node[exampledisk,label=above:{$w$}] at (.50,0) {};
   \node at (0,-1.02) {$\theta=0,\quad\mathcal I>0$};
  \else
   \draw[black!35,densely dashed] (0,-.5)--(0,.5);
   \node[exampledisk,label=right:{$z$}] at (0,-.50) {};
   \node[exampledisk,label=right:{$w$}] at (0,.50) {};
   \node at (0,-1.02) {$\theta=\pi/2,\quad\mathcal I<0$};
  \fi
 \end{scope}
}
\end{tikzpicture}
\end{center}

\noindent
Notice that for sufficiently small $s$ the response is positive when the two centers lie on the line joining $u$ and $v$, and negative when they lie on its perpendicular bisector. In fact, the leading term in this collision is given by the correlations of $T$ and $\bar T$ with the two densities. Thus we recover the directional response of Paper~I by means of two circular obstacles.

\medskip
\noindent\textbf{The null identities.}
In Paper~I we used the Ward identities to express correlations involving the stress tensor in terms of density correlations and their derivatives. Here we obtain differential equations for the correlations of $\Eo$ and $\Phi$ themselves. To this end we prove the level-two null identities~\cite{BPZ}
\[
 L_{-2}\Eo(z)=\tfrac23\partial_z^2\Eo(z),\qquad
 \bar L_{-2}\Eo(z)=\tfrac23\partial_{\bar z}^2\Eo(z),
\]
where $L_{-2}$ and $\bar L_{-2}$ are defined by contour integrals of $T$ and $\bar T$ around $z$. We first establish the identities for each of the five possible ways in which three open boundary arcs, alternating with three closed arcs, can be connected. We then extend them, in the sense of distributions, to correlations with any finite number of separated density, scalar and stress insertions (Theorem~\ref{thm:null}).

In particular, applying the Ward identities to the left-hand sides gives a second-order equation for the mixed four-point function. In terms of the cross ratio of the four points this becomes a hypergeometric equation. We identify the combination of the known conformal blocks~\cite{HJS,He} corresponding to the two circular obstacles and determine its normalization (Theorem~\ref{thm:four}).

\medskip
\noindent\textbf{The microscopic energy.}
Camia and Feng~\cite{CFEnergy} defined a microscopic energy by centering and normalizing the product of two cluster signs at sites two lattice spacings apart. We show that a single bounded nonnegative coefficient $k_a$ relates this observable to $\Eo$. In the separated correlations of Theorem~\ref{thm:energy-identification}, replacing $m$ disk insertions by microscopic energies multiplies the correlation by $k_a^m$, up to an error tending to zero. Whether $k_a$ converges and whether its limit would be strictly positive remain open. The sign change above nevertheless rules out a strictly positive limit at every configuration for the correlation of two microscopic energies and two densities (Section~\ref{cf:subsec:sign}).

\medskip
\noindent\textbf{A further scalar field.}
Finally, we let a density mark approach the scalar insertion at $z$. Averaging over the direction of approach, we obtain, in the sense of distributions in the insertion coordinates,
\[
 \frac{r^{5/4}}{2\pi}\int_0^{2\pi}
       \Eo(z)\Phi(z+r\mathrm e^{i\theta})\,d\theta
 =\CC\Phi(z)+r^{3/2}\Psi(z)+O_{\D'}(r^2).
\]
Here $r$ is the distance between the two insertions, the disk radius having already been sent to zero. The coefficient of $r^{3/2}$ defines a nonzero field $\Psi$ of weights $(77/96,77/96)$. These weights already occur in the proposed percolation spectrum~\cite{PRS,JS}. We construct the joint correlations of any finite number of separated $\Psi$ insertions and compute the two-point function (Theorems~\ref{thm:psi} and~\ref{thm:joint-psi}, Proposition~\ref{cor:joint-two-point}).

\section{Framework and main results}\label{sec:inputs}
We now specify the local experiments and the information retained when they are joined. Each source is enclosed by a fixed region. Sampling the remaining percolation configuration then combines the sources through their boundary records.

\subsection{Lattice model, domains, and density normalization}\label{subsec:formal-density}
Work with critical site percolation on the triangular lattice of mesh $a>0$, identifying a site with its hexagonal cell. Each sampled cell is independently open or closed with probability $1/2$. For a planar set $K$, its inner-cell approximation $K^a$ consists of the cells contained in $K$. Forcing $K$ closed means closing precisely those cells and retaining the sampled colors elsewhere. These are the conventions of \cite[Section~4.1]{StressPaper}. A marked point is represented by its nearest lattice site, with ties resolved by the real and then imaginary coordinate.

Unless a domain is indicated, correlations are in the plane. The finite-hole domains used below have the form
\[
 U=D_0\setminus\bigcup_{j=1}^m K_j,
\]
where $D_0$ is the plane or a bounded simply connected domain with analytic Jordan boundary, and the $K_j$ are pairwise disjoint compact Jordan bodies with analytic boundaries, contained in $D_0$. Their cells and the cells outside $D_0^a$ are forced closed. Distinct insertions have disjoint fixed source neighborhoods inside the domain before their own regulator holes are forced. These neighborhoods remain separated from the background boundary components, and density marks lie outside the unmarked source neighborhoods. At fixed positive hole sizes, uniform geometric estimates use a fixed number of marks and holes, positive lower bounds on their separations, and the analytic boundary charts and tubular neighborhoods of \cite[Sections~4.1 and 10]{StressPaper}. The exterior completion bound of \cite[Theorem~10.1(iii)]{StressPaper} is uniform as regulator holes shrink inside their fixed source neighborhoods. An admissible conformal map between these domains extends holomorphically across every analytic boundary component with nonzero derivative. At infinity we use the coordinate $1/z$ and the spherical convention of \cite[Section~10]{StressPaper}; connections are still made by finite lattice paths.

Conditional on the percolation colors, give each open cluster an independent sign taking the values $+1$ and $-1$ with equal probability. Let $S_a(z)$ be that sign at the marked site, and zero if the site is closed. Put
\[
 \pi_a=\Prob_a(0\leftrightarrow\partial B_1(0)),
 \qquad \Phi_a(z)=c_\Phi\pi_a^{-1}S_a(z),
\]
where $c_\Phi>0$ is the fixed normalization for which the continuum density insertion satisfies
\begin{equation}\label{eq:density}
 \langle\Phi(u)\Phi(v)\rangle=|u-v|^{-2x},
 \qquad x=\frac5{48},\quad h_\Phi=\bar h_\Phi=\frac5{96}.
\end{equation}
For distinct marks, the density correlation in $U$ is
\[
 \left\langle\prod_{i=1}^n\Phi_U(z_i)\right\rangle
 =\lim_{a\downarrow0}\E_U^a\prod_{i=1}^n\Phi_a(z_i),
\]
where $\E_U^a$ averages both the colors and the cluster signs.
We use Camia's cluster-sign observable \cite[Section~1.2, (1.8)--(1.10)]{Camia}. In the analytic domains just specified, existence and covariance follow by summing the exact partitions into even blocks in \cite[Theorem~10.1 and Lemma~11.1]{StressPaper}. For the plane pair, \cite[Corollary~14.2]{StressPaper} gives the coefficient $C_\Phi>0$ before sign normalization, so $c_\Phi=C_\Phi^{-1/2}$. The fixed-root lemma also permits finitely many prescribed closed-circuit events in smooth annuli away from the root neighborhoods. The separate joint convergence arguments for explored domains below retain their boundary marks, banks, and access paths. Signs are assigned independently to the clusters of each forced configuration. Averaging the signs gives one precisely when all marked sites are open and each resulting cluster contains an even number of marks, and zero otherwise.

We write $\alpha_1^a(s,d)$ for the probability of an open arm across the annulus with radii $s<d$, and $\alpha_j^a(s,d)$ for $j$ disjoint alternating arms when $j\ge2$ is even. A polychromatic arm pattern is a fixed sequence containing both colors; it need not alternate. We also use the corresponding polychromatic upper bounds for such patterns. At fixed positive radii, $\alpha_j(s,d)$ denotes the continuum probability. Fixed changes of the annular radii are absorbed in the constants. The arm events, their separation estimates, and quasi-multiplicativity are used as in \cite[Section~2.1 and Appendix~A]{GPS}; the exponents are those of \cite{LSW,SW}. The Russo--Seymour--Welsh (RSW) crossing bounds are used in the form specified in \cite[proof of Lemma~7.3]{StressPaper}.

\subsection{Records, parity, and completion}\label{subsec:formal-records}
For a fixed source region $D$, its frontier is the set of cells of $D^a$ adjacent to the complement. A complete frontier record lists the color of every frontier cell, the partition of the open frontier cells according to their connections inside $D^a$, and the parity of the number of density marks in each open class. A frontier cell used as the endpoint of a connection is called a port. A record is realizable if it is produced by a coloring and the specified marks in the sampled region. Fixed connections supplied by an adjoining region are called its wiring. All labels are retained when regions are combined.

For a marked region, a coloring has zero weight if any marked site is closed or if an open cluster confined to the interior contains an odd number of marks. Otherwise we retain the frontier record and the parities of its open classes; each interior even class contributes one. With $n$ density marks, the normalized marked row multiplies these weights by $(c_\Phi/\pi_a)^n$.

A row is a finite complex measure on this finite record space. If its masses are $m(s)$, its variation norm is
\[
 \|m\|_{\var}=\sum_s|m(s)|=\sup_{|F|\le1}|m(F)|.
\]
Joining regions takes the equivalence relation generated by their open connections and adds the parities modulo two. A component that ceases to meet the outgoing frontier contributes zero if its parity is odd; an even component is erased. These rules follow directly from the cluster-sign average above. A complete exterior filling imposes even parity on every final marked cluster.

For fixed exterior data, this operation maps each local record either to one completed record or to zero. Averaging over exterior colors gives a substochastic completion kernel. Its row sums are at most one, so it contracts the variation norm. This is the completion convention of \cite[Sections~4.1, 9.2, and 10]{StressPaper}, with the parity labels just specified.

\begin{lemma}[Parity and local source bounds]\label{lem:parity-completion}
An unmarked source row can be combined with any fixed realizable marked exterior record without increasing its variation norm. More generally, the row obtained by gluing finitely many disjoint marked or unmarked source regions has variation norm at most the product of their row norms. A normalized density root in a disk of radius $d$ has row norm at most $Cd^{-x}$ after the mesh limit.
\end{lemma}
\begin{proof}
For a fixed marked exterior record, joining partitions and adding parities is a deterministic map, with an odd disappearing class sent to zero. The triangle inequality proves contraction. For several regions, independent local fillings give the tensor product of the local rows; its variation norm is the product of their variation norms. Exterior completion contracts this product. In a disk containing one density root, a surviving row requires an open connection from that root to the frontier. Its mass is
$c_\Phi\pi_a^{-1}\Prob_a(z^a\leftrightarrow\partial B_d(z))$.
The one-arm ratio of Paper~I \cite[(11.3)]{StressPaper} bounds its mesh limit by $Cd^{-x}$. Marked composite regions are formed by this gluing procedure from disjoint root disks and unmarked source disks.
\end{proof}

For a common fixed cut $D$ of scale $d$, a family $m=(m^a)$ of rows has upper seminorm
\[
 \|m\|_{D,*}=\limsup_{a\downarrow0}\|m^a\|_{\var}.
\]
We identify families whose difference has zero seminorm and take the Banach completion, as in \cite[Section~9.2, (9.5)]{StressPaper}. The notation $\|\cdot\|_{d,*}$ suppresses the fixed cut. When uniformity over frontier occupations is stated, the supremum over those words is taken inside the mesh upper limit. Fixed realizable exterior wirings and parities are then attached by contraction. At each fixed separated configuration, scalar and stress radii are removed in this completed space using the Cauchy estimates and finite gluing proved in Section~\ref{sec:scalar-construction}; normalized density rows are mesh families in the same space. Only after these local source limits are formed do collision radii vary. A bound stated before the source limit means its mesh upper limit followed by the upper limit over the indicated positive source radii. Every difference is formed at the same mesh and on the same labeled record space.

\begin{lemma}[A common transcript for protected sources]\label{lem:protected-sources}
Fix a closed protecting disk inside a source region and perform the exploration of \cite[Section 8.1]{StressPaper}, which reveals cells only outside that disk. Its transcript is the ordered record of revealed colors, traced interface segments, labels, and connections. For any collection of forced sets contained in the protecting disk, the transcript is the same. Conditional on it, the unrevealed cells have their independent fair law before forcing. The original frontier record is recovered by a common completion map of variation norm at most one.
\end{lemma}
\begin{proof}
Each exploration decision uses only previously revealed colors outside the protecting disk. Replaying a feasible transcript fixes the revealed colors. Product independence gives the conditional law of every unrevealed cell. Joining the remaining partition to the connections stored in the transcript recovers the original record. Contraction follows from the triangle inequality, as in \cite[Lemma~8.1]{StressPaper}. Thus the same exploration applies to circles as well as to the ellipses used there.
\end{proof}

\subsection{Stress insertions and the testing convention}\label{subsec:formal-stress}
The local strip estimates use strictly convex Jordan bodies with real-analytic boundary. After rescaling by the target size, their inner and outer radii are uniformly comparable, their normal neighborhoods are uniformly injective, and their analytic boundary charts have derivatives bounded above and away from zero. We call these \emph{controlled analytic targets}; the precise bounds are those of \cite[Section~4.1 and Theorem~4.3]{StressPaper}. Disks, fixed-shape ellipses, and their sufficiently small holomorphic deformations satisfy these bounds.

Fix an ellipse parameter $0<e<1$. Let $K_{r,e,\phi}(w)$ have center $w$, semiaxes $r(1+e)$ and $r(1-e)$, and orientation $\phi$. With $N_a(K)$ denoting the number of cells in $K^a$, the holomorphic stress regulator is
\[
 \tau_{a,r,e}(w)=\frac{1}{2\pi e r^2}
   \int_0^{2\pi}e^{-2i\phi}\,
   2^{N_a(K_{r,e,\phi}(w))}
   \one_{\{K_{r,e,\phi}(w)^a\text{ closed}\}}\,d\phi.
\]
This is precisely \cite[(4.8)]{StressPaper}; $e$ is its semiaxis parameter. The limits of its correlations define $T$ in \cite[Theorem~17.1]{StressPaper}. We use the complex-conjugate regulator for $\bar T$. The completed-row estimates are \cite[Theorem~9.1]{StressPaper}. Section~\ref{sec:scalar-construction} proves the joint extension containing both chiralities and the scalar source introduced next. At a source cut of scale $d$, the angular row has norm at most $Cd^{-2}$, and its normalized Cauchy error at radius $s$ is at most $Cd^{-2}(s/d)^{1/4}$.

A finite separated word is a product of finitely many specified insertions at pairwise distinct centers, with fixed disjoint source neighborhoods. A spectator word is such a product outside the region being studied. A local source or a product contained in one such region will also be called a local insertion. Brackets denote the joint limit of the corresponding regulated expectation, in the order specified below and in the relevant theorem.

The weights $(h,\bar h)$ of a primary insertion mean that under an admissible conformal map $f$ its correlation transforms with the factor $f'(z)^h\overline{f'(z)}^{\bar h}$ in that slot. For scalar weights this is $|f'(z)|^{2h}$. Stress and density weights are $(2,0)$, $(0,2)$, and $(5/96,5/96)$, respectively. The Ward sums displayed below are plane identities. Finite-tip domains have the boundary variation terms derived in Section~\ref{sec:ward-geometry}.

We use Wirtinger derivatives: for $z=u+iv$, $\partial_z=(\partial_u-i\partial_v)/2$ and $\partial_{\bar z}=(\partial_u+i\partial_v)/2$. Source derivatives in correlation identities are understood distributionally.

When needed, correlations are distributions in the original source coordinates. On a compact separated configuration set, the notation $F_r=O_{\D'}(r^\alpha)$ means that there are $C<\infty$ and an integer $M$ such that
\[
 |\langle F_r,\psi\rangle|
 \le Cr^\alpha\max_{|\beta|\le M}\|\partial^\beta\psi\|_\infty
\]
for every smooth test supported there. Derivatives use the real coordinates of all tested sources. The constants and test order may depend on the fixed word and compact set. For joint auxiliary parameters we use the same finite seminorm after smooth testing in those parameters; the required uniformity is established in the proofs. This is the weak-transport convention of \cite[Lemma~17.2]{StressPaper}.

\subsection{The scalar prescription}\label{subsec:scalar-prescription}
Let $N_a(r,z)$ count the cells in $B_r(z)^a$, and define
\begin{equation}\label{eq:source}
 H^a_{B_r(z)}=2^{N_a(r,z)}\one_{\{B_r(z)^a\text{ is closed}\}},
 \qquad
 \Eo_{a,r}(z)=r^{-y}(1-H^a_{B_r(z)}),
 \qquad y=\frac54.
\end{equation}
For any integrable regulated observable $Y_a$, with all other source supports disjoint from the disk,
\begin{equation}\label{eq:forcing}
 \E[\Eo_{a,r}(z)Y_a]
 =r^{-y}\{\E[Y_a]-\E_{\C\setminus B_r(z)}[Y_a]\}.
\end{equation}
For a general target $K$, the notation $H_K^a$ denotes the same forcing weight $2^{N_a(K)}\one_{\{K^a\text{ closed}\}}$. The second expectation in \eqref{eq:forcing} uses the same exterior product law with every cell of $B_r(z)^a$ forced closed. Conditioning proves the identity at each mesh.
We write $\Eo$ for the continuum insertion constructed from these regulators in Theorem~\ref{thm:scalarrow}; its joint correlations are established in Theorem~\ref{thm:scalarjoint}.

The mesh is removed first at fixed positive source radii. These radii then tend to zero with separated centers. A collision of centers is taken subsequently. In the endpoint asymptotic, both obstacle radii are removed at each fixed endpoint separation before that separation tends to zero.

\subsection{Scalar rows and the correlation class}\label{subsec:scalar-rows}
Let $D$ be a fixed source disk containing no density marks. Write $\nu_0^{a,D}$ and $\nu_{B_r}^{a,D}$ for its outgoing record laws, respectively before and after forcing $B_r(z)$ closed. The cut has scale $d$, and $z$ stays a fixed positive fraction of $d$ from it. Define
\begin{equation}\label{eq:scalar-row-definition}
 R_r^{a,D}=r^{-y}(\nu_0^{a,D}-\nu_{B_r}^{a,D}).
\end{equation}
For a controlled analytic target $K$ inside $D$, use
$\nu_K^{a,D}$ for the same record law with $K^a$ closed. For two such
targets of size $r$ separated by normal displacement $\delta$,
Paper~I gives
\begin{align}
 \|\nu_{K'}-\nu_K\|_{d,*}
 &\le C\alpha_4(Cr,d)\,\delta/r,\label{eq:strip-input}\\
 \|\nu_{B_r}-\nu_\varnothing\|_{d,*}
 &\le C\alpha_4(Cr,d).\label{eq:hole-input}
\end{align}
Here the notation suppresses the common cut $D$ and the mesh-family
superscript; the seminorm is that of Section~\ref{subsec:formal-records}.
These are \cite[Theorem~4.3, (4.1), and (4.6)]{StressPaper}.
The arm estimate is $\alpha_4(r,d)\le C_p(r/d)^p$ for each $p<5/4$
\cite{SW,GPS}.

The term \emph{physical row} refers to the response defined by this lattice prescription. Below we call it the scalar row. The norm is the completed-record norm of Section~\ref{subsec:formal-records}. Let
\begin{equation}\label{eq:class}
 \mathscr C_0=\{\text{finite separated words in }\Phi,\Eo,T,\bar T\}.
\end{equation}
Theorem~\ref{thm:scalarjoint} constructs the correlations of this class. For a fixed word, its normalized exterior completion is bounded after the independent arms from its density roots have been extracted, by Lemma~\ref{lem:parity-completion} and \cite[Theorem~10.1(iii)]{StressPaper}.

A \emph{local packet} is a finite linear combination of products from
$\mathscr C_0$ inside one source region, evaluated on the same outgoing
record. When a packet contains a subtraction, its terms are kept together
in variation-norm estimates.

\subsection{Scalar construction and leading fusion}

\begin{theorem}[Scalar completed-record construction]\label{thm:scalarrow}
For a source whose distance from its outgoing cut is comparable with $d$, the rows \eqref{eq:scalar-row-definition} satisfy
\begin{equation}\label{eq:scalar-input}
 \|\Eo\|_{d,*}\le Cd^{-y},\qquad
 \sup_{0<r\le\epsilon}\limsup_{a\downarrow0}
 \|R_r^{a,D}-R_\epsilon^{a,D}\|_{\var}
 \le Cd^{-y}(\epsilon/d)^{11/15}.
\end{equation}
For $R/2\le r\le R$ the unnormalized signed scaling defect obeys
\begin{equation}\label{eq:scalar-defect-main}
 \limsup_{a\downarrow0}
 \left\| (\nu_{B_r}^{a,D}-\nu_0^{a,D})
       -(r/R)^y(\nu_{B_R}^{a,D}-\nu_0^{a,D})\right\|_{\var}
 \le C(R/d)^{119/60}.
\end{equation}
The estimates are uniform over frontier occupations in this unmarked source region, with every frontier label retained. Fixed realizable exterior wirings and parity labels are attached by the completion of Lemma~\ref{lem:parity-completion}; the bounds hold after every common bounded exterior completion.
\end{theorem}
The exponent $11/15$ comes from Zhan's positive two-curve estimate \cite[Theorem~1.1, (1.1)--(1.3)]{ZhanGreen}. Section~\ref{sec:scalar-construction} transfers that estimate to the signed complete record by summing over the interface pairs and applying protected exploration.

\begin{theorem}[Finite joint scalar, density, and stress correlations]\label{thm:scalarjoint}
Every finite separated word in $\mathscr C_0$ has a joint plane correlation after the mesh limit and arbitrary relative source-radius limits. The scalar and density slots are primary, with weights $(5/8,5/8)$ and $(5/96,5/96)$. The stress slots have weights $(2,0)$ and $(0,2)$. If $Y=\prod_j X_j(z_j)$ is such a word, the separated Ward identities are
\begin{align}
 \langle T(w)Y\rangle
 &=\sum_j\left\{\frac{h_j}{(w-z_j)^2}
             +\frac{1}{w-z_j}\partial_{z_j}\right\}\langle Y\rangle,
 \label{eq:joint-Ward-main}\\
 \langle\bar T(w)Y\rangle
 &=\sum_j\left\{\frac{\bar h_j}{(\bar w-\bar z_j)^2}
             +\frac{1}{\bar w-\bar z_j}\partial_{\bar z_j}\right\}\langle Y\rangle.
 \notag
\end{align}
The identities have central charge zero and hold in the stated distribution topology. Words with exactly two density roots and any finite number of the other sources also have pointwise continuous representatives at every separated configuration. In particular,
\begin{equation}\label{eq:three-input}
 \langle\Eo(z)\Phi(u)\Phi(v)\rangle
 =\CC\frac{|u-v|^{y-2x}}{|z-u|^y|z-v|^y},
 \qquad\CC>0.
\end{equation}
\end{theorem}
Section~\ref{sec:scalar-construction} derives this theorem from Theorem~\ref{thm:scalarrow} and the finite-hole and stress framework of \cite{StressPaper}, including mixed $T,\bar T$ words and the pointwise two-root extension. Conformal covariance fixes the three-point form; the disk response calibrates its positive amplitude.

\begin{theorem}[Leading mixed fusion in the complete record]\label{thm:leading-fusion}
For every $0<\gamma<x$, uniformly in the collision angle and for $r\ll d$,
\begin{equation}\label{eq:leading-input}
 \|r^y\Eo(z)\Phi(z+re^{i\theta})-\CC\Phi(z)\|_{d,*}
 \le Cd^{-x}(r/d)^\gamma.
\end{equation}
The outgoing record retains all even connections and all odd parity marks. The coefficient is the constant in \eqref{eq:three-input}.
\end{theorem}
Section~\ref{sec:leading-fusion} proves this theorem by odd-parity screening and a bounded remote detector at the completion cut.

The same screening argument gives a symmetric leading coefficient for three nearby density marks. Proposition~\ref{prop:triple-main}, in Appendix~\ref{sec:triple-projection}, states the complete-record estimate and its far-density calibration.

\subsection{Finite-tip response and null identities}
A finite-tip domain is a simply connected proper subdomain of $\C$ with finitely many cyclically ordered marked boundary prime ends and alternating open and closed boundary arcs. Its lattice approximations, separate slit banks, and marked Carath\'eodory convergence are those of \cite[Sections~7.1--7.2 and 8.4]{StressPaper}. A quad has four such tips. A link pattern is the noncrossing pairing of tips made by its boundary-to-boundary interfaces. We write $\DD$ for the unit disk and $\Hh$ for the upper half-plane.

The positive constant $c_E$ is the coefficient of the probability-weighted four-tip scalar response; its precise calibration is given in Section~\ref{sc:sec:fourtip-calibration}, equation~\eqref{sc:quad-calibration}. The plane amplitude $\CC$ is fixed by \eqref{eq:three-input}. In the unit disk, the four-tip coefficient is $c_EG_{4,\DD}$,
where
\begin{equation}\label{eq:quad-input}
 G_{4,\DD}(0;\theta_1,\ldots,\theta_4)
 =\prod_{j<k\le4}|e^{i\theta_j}-e^{i\theta_k}|^{1/3}.
\end{equation}
It multiplies the difference of the connected and separated
open-arc partition states; the selecting crossing probability is
included. Section~\ref{sc:sec:fourtip-calibration} derives this formula
from Cardy's formula, \cite[Theorem~1.1]{ZhanGreen}, and
\cite[Lemma~6.1]{StressPaper}.

\begin{theorem}[The signed six-tip response]\label{thm:six}
In a simply connected domain with six alternating boundary tips, the scalar response is a signed row on the five partitions of its three open arcs. If a conformal map $f:D\to\DD$ sends the source $z$ to $0$, that row is
\begin{equation}\label{eq:main-six}
 R_D(z)=|f'(z)|^{5/4}\,c_EVM^+K.
\end{equation}
Here $V$ and $M$ are the finite partition maps defined in Section~\ref{six:sec:quotient}, $M^+$ is the inverse on the complement of its kernel defined there, and $K$ is the vector of six screening integrals in \eqref{eq:main-K}, evaluated at the image tips. The equality holds in every partition coordinate and after every common bounded exterior completion. The normalized row is bounded uniformly over the boundary-tip positions. Its locally uniform simple-pair limits are the corresponding four-tip responses described in Lemma~\ref{six:cascade}.
\end{theorem}
Section~\ref{six:section} gives the formulas and proves their identification with the disk response. The analytic integrals specialize \cite[Section~3.1.3, (53), (55)--(56)]{FKZ}.

For the next statement, $L_{-1}\Eo=\partial_z\Eo$ and $L_{-2}\Eo$ is the contour insertion
\begin{equation}\label{eq:descendant-definition-main}
 \langle (L_{-2}\Eo)(z)Y\rangle
 =\frac{1}{2\pi i}\oint_\Gamma
   \frac{\langle T(w)\Eo(z)Y\rangle}{w-z}\,dw,
\end{equation}
where the positively oriented fixed contour encloses the scalar source patch and excludes the spectator sources. The antiholomorphic descendant is defined by conjugation. These are source-coordinate distributions, using the joint Ward construction proved in Section~\ref{sec:scalar-construction} and the local contour convention of Paper~I \cite[Appendix A.3]{StressPaper}.

The level-two null operation and its conjugate are
\begin{equation}\label{nf:eq:N}
 \mathcal N_z\Eo(z)=(L_{-2}\Eo)(z)-\frac23\partial_z^2\Eo(z),
 \qquad
 \mathcal N_{\bar z}\Eo(z)=(\bar L_{-2}\Eo)(z)
                         -\frac23\partial_{\bar z}^2\Eo(z).
\end{equation}

\begin{theorem}[The common-spectator null identity]\label{thm:null}
For every $Y\in\mathscr C_0$ separated from $z$,
\begin{equation}\label{eq:main-null}
 \left\langle\mathcal N_z\Eo(z)Y\right\rangle=0,
 \qquad
 \left\langle\mathcal N_{\bar z}\Eo(z)Y\right\rangle=0.
\end{equation}
The identities hold for the stress descendants in the source-coordinate distribution topology.
\end{theorem}
The proof combines Theorem~\ref{thm:six}, the reflected stress variation and eight-arm localization. The formal singular vector is classical \cite{BPZ}.

The finite-boundary identities will also be used separately: Propositions~\ref{prop:finite-tip-ward} and~\ref{prop:physical-null} prove the Ward and level-two identities coordinatewise on the four- and six-tip boundary partitions. A common bounded exterior completion preserves these identities. Localization then gives the bulk theorem in source distributions.

\subsection{The scalar--density four-point function}
For the connectivity interpretation, let $p_a(u,v)$ be the probability that two lattice approximations to $u,v$ are in the same open cluster, and let $p_a^K(u,v)$ be the probability that an open path between them exists outside $K$. With the arguments suppressed in the numerator, define
\begin{equation}\label{eq:intro-difference}
 \mathcal I(z,w;u,v)=
 \lim_{\epsilon,\delta\downarrow0}\lim_{a\downarrow0}
 \frac{p_a-p_a^{B_\epsilon(z)}-p_a^{B_\delta(w)}
       +p_a^{B_\epsilon(z)\cup B_\delta(w)}}
      {p_a\epsilon^{5/4}\delta^{5/4}}.
\end{equation}
The two terms in this signed inclusion--exclusion response count successive bottlenecks and alternative routes, as described in Section~\ref{sec:probabilities}. Set
\begin{equation}\label{eq:intro-crossratio}
 \eta=\frac{(z-v)(u-w)}{(z-w)(u-v)}.
\end{equation}
\begin{equation}\label{eq:intro-k}
 \kk=\frac5{12}\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2.
\end{equation}
Here $\Gamma$ is the gamma function \cite[5.2.1]{DLMF}. The constant $\kk$ is fixed by the normalization of the blocks below; its evaluation follows from the Gauss connection formula in Section~\ref{sec:fourpoint} \cite[15.10.21]{DLMF}.

\begin{theorem}[The mixed four-point function and two-hole response]\label{thm:four}
Let
\begin{equation}\label{eq:F-definition}
 F(\eta,\bar\eta)=\langle\Eo(\infty)\Phi(1)\Eo(\eta)\Phi(0)\rangle.
\end{equation}
The field at infinity is defined in a regular spherical chart. Then
\begin{equation}\label{eq:F-formula}
 F(\eta,\bar\eta)=\CC^2\bigl(|f_0(\eta)|^2-\kk^2|f_1(\eta)|^2\bigr),
\end{equation}
where
\begin{align}
 f_0(\eta)&=[\eta(1-\eta)]^{-5/8}
 {}_2F_1\left(-\frac54,\frac34;\frac14;\eta\right),\notag\\
 f_1(\eta)&=[\eta(1-\eta)]^{-5/8}\eta^{3/4}
 {}_2F_1\left(-\frac12,\frac32;\frac74;\eta\right).
 \label{eq:blocks}
\end{align}
The Gauss function ${}_2F_1$ is defined by its power series and analytic continuation as in \cite[15.2.1]{DLMF}. The branches are fixed on $0<\eta<1$ and then continued together. For separated $z,w,u,v$, the limit \eqref{eq:intro-difference} exists pointwise and equals $|z-w|^{-5/2}F(\eta,\bar\eta)$ with \eqref{eq:intro-crossratio}. After the mesh limit, the expression inside the outer limit in \eqref{eq:intro-difference} differs from $\mathcal I$ by $O(\epsilon^{11/15}+\delta^{11/15})$ on fixed separated configurations, with geometry-dependent constants.
\end{theorem}
The null equation reduces the correlation to a hypergeometric equation. Leading fusion fixes the first coefficient, and single-valuedness fixes the second. The rate of convergence of the disk response is the exponent in Theorem~\ref{thm:scalarrow}.

\subsection{Comparison with the microscopic energy}
\label{subsec:energy-main}
The disk prescription measures how a local obstruction changes the
exterior connections. The microscopic energy begins with two nearby
density marks. The following comparison identifies the information
that the two sources send to a fixed surrounding cut.

For $0<a<1$, choose a lattice site $z^a\to z$ and the two sites
$z^a-a,z^a+a$. Write
$p_\infty=\Prob_a(z^a-a\leftrightarrow z^a+a)$ for their full-plane
connection probability. Translation and scaling of the lattice make
this constant independent of $z^a$ and $a$. The microscopic energy of Camia and Feng is
\begin{equation}\label{cf:eq:source}
 \phi_a(z^a)=
 \frac{S_a(z^a-a)S_a(z^a+a)-p_\infty}
      {a^y|\log a|},\qquad y=\frac54,
\end{equation}
as in \cite[(1.8), (1.15)]{CFEnergy}. In a fixed source disk
$D=B_d(z)$ containing these two marks, let $\sigma_a^D$ be the
outgoing row of the two unnormalized cluster signs. With the record and parity
rules of Section~\ref{subsec:formal-records}, the row of
\eqref{cf:eq:source} is
\begin{equation}\label{cf:eq:row}
 \mathsf L_a^D
 =\frac{\sigma_a^D-p_\infty\nu_0^{a,D}}{a^y|\log a|}.
\end{equation}
The unmarked row $\nu_0^{a,D}$ is viewed on the same record space
with zero parity on every open class.
The comparison disk $B_\rho(z^a)$ has the same lattice center as the
pair. At fixed $\rho$, the strip estimate \eqref{eq:strip-input}
identifies its mesh limit with that of the disk centered at $z$.

Fix the plane configuration $z_*=0$, $u_*=-2$, $v_*=2$. By
\eqref{eq:three-input} and the positive calibration in
Section~\ref{sec:scalar-construction}, its disk amplitude
$D_{\rm pair}=\langle\Eo(0)\Phi(-2)\Phi(2)\rangle$ is strictly positive. Define
\begin{equation}\label{cf:eq:three}
 k_a=\frac{\E[\phi_a(0)\Phi_a(u_*^a)\Phi_a(v_*^a)]}{D_{\rm pair}}.
\end{equation}
The sites in $\phi_a(0)$ are exactly $-a$ and $a$.

\begin{theorem}[Comparison with the microscopic energy]
\label{thm:energy-identification}
The numbers $k_a$ are nonnegative and bounded for sufficiently small $a$.
For every fixed source disk $D=B_d(z)$,
\begin{equation}\label{cf:eq:identification}
 \lim_{\rho\downarrow0}\limsup_{a\downarrow0}
 \|\mathsf L_a^D-k_a R_\rho^{a,D}\|_{\var}=0 .
\end{equation}
The estimate is uniform over frontier occupations and is preserved by
bounded exterior completion. For distinct $z_1,\ldots,z_m$ and a
separated spectator word $Y\in\mathscr C_0$, the correlation with $m$
microscopic energy insertions differs from
$k_a^m\langle\prod_{i=1}^m\Eo(z_i)Y\rangle$ by a term tending to zero.
For regulated $Y$, this means that the mesh upper limit of the absolute
difference tends to zero as the spectator radii tend to zero, after
source testing wherever required. In particular, on every sequence
$a_j\downarrow0$ with $k_{a_j}\to k$,
\begin{equation}\label{cf:eq:joint-identification}
 \lim_{j\to\infty}\E\!\left[\prod_{i=1}^m
     \phi_{a_j}(z_i^{a_j})\,Y_{a_j}\right]
 = k^m\left\langle\prod_{i=1}^m\Eo(z_i)Y\right\rangle .
\end{equation}
For regulated spectators the left side denotes the mesh limit followed
by removal of their radii as in Section~\ref{subsec:formal-stress},
with source testing where specified there.
\end{theorem}

\paragraph{A square-crossing measurement of the coefficient.}
Let $Q_0=[-1,1]^2$ be the square centered at the midpoint of the two sites,
and let $U_{Q_0}$ be its left--right crossing indicator. Let $H_0>0$ be
the normalized response of this crossing to closing a small disk at
zero, defined in Section~\ref{cf:subsec:calibration}. In the normalization
of \eqref{cf:eq:source}, Lemma~\ref{cf:lem:square-pair} gives
\begin{equation}\label{cf:eq:square-summary}
 \E[\phi_a(0)U_{Q_0}]=H_0k_a+o(1).
\end{equation}
Lemmas~\ref{cf:lem:square-switch} and~\ref{cf:lem:square-normalization}
give the corresponding normalization by the probability that the
central site is pivotal. Both measurements use the pair at $-a,+a$.

\subsection{The subleading field and its joint separated insertions}
\begin{theorem}[One nonzero subleading odd insertion]\label{thm:psi}
There is a correlation insertion $\Psi$ at one new source, against the entire class $\mathscr C_0$, such that for every $0<\gamma<5/48$,
\begin{align}
 A_r(z)&:=\frac{r^y}{2\pi}\int_0^{2\pi}\Eo(z)\Phi(z+re^{i\theta})\,d\theta\notag\\
 &=\CC\Phi(z)+r^{3/2}\Psi(z)
   +25\CC r^2\partial_z\partial_{\bar z}\Phi(z)
   +O_{\D'}(r^{2+\gamma}).\label{eq:main-extraction}
\end{align}
The limit defining $\Psi$ exists through all positive radii. Its plane correlations are M\"obius covariant with weights
\begin{equation}\label{eq:main-weight}
 h_\Psi=\bar h_\Psi=\frac{77}{96}.
\end{equation}
Its separated stress action is the corresponding primary Ward action. Moreover,
\begin{equation}\label{eq:main-detector}
 \langle\Psi(z)\Eo(w)\Phi(u)\rangle
 =-\kk^2\CC^2
 \frac{|w-u|^{1/4}}{|z-w|^{11/4}|z-u|^{11/24}},
\end{equation}
so $\Psi$ is not the zero insertion.
\end{theorem}
The weight occurs in the one-cluster spectrum \cite[(77)]{JS}. The coefficient agrees with the fusing data in \cite[(A.3)--(A.5)]{He}, with the scalar normalization fixed by the disk response.

\begin{theorem}[Joint construction of finitely many subleading insertions]
\label{thm:joint-psi}
With $A_r$ as in \eqref{eq:main-extraction}, define
\begin{equation}\label{eq:joint-Q-main}
 Q_r(z)=r^{-3/2}\bigl[A_r(z)-\CC\Phi(z)\bigr].
\end{equation}
For every fixed $m<\infty$ and $Y\in\mathscr C_0$, with disjoint collision regions and all spectator sources separated, the joint limit
\begin{equation}\label{eq:joint-limit-main}
 \left\langle\prod_{i=1}^m\Psi(z_i)Y\right\rangle
 =\lim_{r_1,\ldots,r_m\downarrow0}
       \left\langle\prod_{i=1}^m Q_{r_i}(z_i)Y\right\rangle
\end{equation}
exists in source distributions, at arbitrary relative rates of the positive radii. On every compact separated configuration set,
\begin{equation}\label{eq:joint-error-main}
 \left\langle\prod_{i=1}^m Q_{r_i}(z_i)Y\right\rangle
 =\left\langle\prod_{i=1}^m\Psi(z_i)Y\right\rangle
   +O_{\D'}\!\left(\sum_{i=1}^m r_i^{1/2}\right).
\end{equation}
The mesh and all scalar, density, and stress source regulators are removed at each fixed positive collision-radius tuple before this joint limit. The result agrees with the one-slot insertion, is symmetric in the new slots, is independent of auxiliary source regions, contours, radial averaging windows, and integral approximations, and agrees with every iterated limit of these disjoint collisions. Constants and test seminorms may depend on $m$, $Y$, and the compact separation geometry.

For every $0<\gamma<5/48$, the descendant-subtracted regulators
\begin{equation}\label{eq:joint-improved-main}
 \widehat Q_r(z)=Q_r(z)
   -25\CC r^{1/2}\partial_z\partial_{\bar z}\Phi(z)
\end{equation}
give the same joint limit with error
$O_{\D'}(\sum_i r_i^{1/2+\gamma})$.
\end{theorem}
Section~\ref{sec:joint-psi} uses a fixed stress contour and two Euler inverses to obtain a bounded local representative after source testing, with an integrable tail. Gluing disjoint regions then proves the joint theorem. The inputs are the leading complete-record estimate and the null identity on $\mathscr C_0$.

Write
\begin{equation}\label{eq:joint-class-main}
 \mathscr C_1=\{\text{finite separated words in }
                      \Phi,\Eo,T,\bar T,\Psi\}.
\end{equation}
Corollary~\ref{cor:joint-structure}, in Section~\ref{jp:sec:joint-covariance}, gives its M\"obius covariance, Ward identities, scalar null identities, and parity rule. The two-point normalization is proved in Proposition~\ref{cor:joint-two-point}; the endpoint connection asymptotic is Corollary~\ref{cor:near}.

\section{Construction of the scalar response}
\label{sec:scalar-construction}

A shrinking disk changes a distant connection only when it blocks an
essential passage. We compare the full connection record before and after
closing the disk, and then attach the other observations outside a fixed
cut. This gives the scalar response and its joint correlations in
Theorems~\ref{thm:scalarrow} and~\ref{thm:scalarjoint}.
We use the surgery and protected exploration of Paper~I \cite[Sections~7--9]{StressPaper} to reduce the local estimate to Zhan's two-curve Green theorem \cite[Theorem~1.1]{ZhanGreen}.

Write
\begin{equation}\label{sc:exponents}
 y=\frac54,\qquad \beta=\frac{11}{15},\qquad
 \lambda=y+\beta=\frac{119}{60}.
\end{equation}
For a common lattice cut $D=B(c,d)$ and a source $z$ a fixed positive
fraction of $d$ from its boundary, let $\nu_K^{a,D}$ be the law of the
outgoing record of \cite[Sections~4.1, 8.1, and 9.2]{StressPaper} when $K$ is forced closed.  Every frontier occupation
and every identification of open frontier vertices is retained.  For
the scalar source, \eqref{eq:forcing} gives the row
\begin{equation}\label{sc:row-definition}
 R_r^{a,D}=r^{-y}(\nu_\varnothing^{a,D}-\nu_{B_r(z)}^{a,D}).
\end{equation}
The variation norm is the full sum of absolute masses.  All comparisons below use the same finite-mesh record space, followed by
the mesh-first upper limits specified in Section~\ref{sec:inputs}.

\subsection{A positive quad estimate and its retained-pair summation}

In a simply connected conditional quad $\Omega$, let $H_\Omega(r)$ be
the probability, under its normalized two-SLE$_6$ law, that both selected
curves meet $B_r(z)$.  Put $S=\dist(z,\partial\Omega)$.  Zhan's Green theorem at $\kappa=6$ \cite[Theorem~1.1, (1.1)--(1.3)]{ZhanGreen}
gives
\begin{equation}\label{sc:positive-green}
 H_\Omega(r)=c_*\mathcal G_\Omega(z)r^y
       \left\{1+O\bigl((r/S)^\beta\bigr)\right\},\qquad c_*>0,
\end{equation}
with an error constant independent of the four marked prime ends.
Choose a fixed sufficiently small $c_0>0$.  If $\ell\le S<2\ell$ and
$r<c_0\ell/2$, then, uniformly in $b\in[1/2,1]$,
\begin{equation}\label{sc:quad-defect}
 \left|H_\Omega(r)-b^{-y}H_\Omega(br)\right|
 \le C(r/\ell)^\lambda H_\Omega(c_0\ell).
\end{equation}
Indeed, the two leading terms in \eqref{sc:positive-green} cancel.
The remainder is at most
$C\mathcal G_\Omega(z)r^y(r/\ell)^\beta$, whereas the same positive
asymptotic, at the fixed fraction $c_0\ell$, gives
$H_\Omega(c_0\ell)\ge c\mathcal G_\Omega(z)\ell^y$.

Begin with a fixed finite family of alternating boundary arcs.  Write
$\alpha$ for the link pattern of the boundary-to-boundary interfaces,
$p_\alpha$ for its probability, and $s_\alpha$ for the associated
open boundary partition.  If a connected target meets exactly two
boundary chords $i,j$, the surgery of \cite[Lemma~7.1 and Section~7.1]{StressPaper} changes the partition to a deterministic
$s_{\alpha,ij}$.  Set
\[
 J_{\alpha,ij}=\delta_{s_\alpha}-\delta_{s_{\alpha,ij}},
 \qquad \|J_{\alpha,ij}\|_{\var}\le2.
\]
A target meeting at most one boundary chord changes no boundary
partition.  Interior loops carry no outer labels.  These facts identify the whole partition change.

Use one common buffer radius $R_0\in[Mr,2Mr]$, with $M$ a fixed large
constant, for both $B_r$ and $B_{br}$.  Conditional on $\alpha$, retain
the marginal $\mu_{\alpha,ij}$ of all interfaces other than
$i,j$.  By multiple-SLE resampling \cite{ZhanMulti} as applied in \cite[Lemmas~7.3--7.4 and Section~7.2]{StressPaper}, if the selected pair lies in one complementary component
containing $z$, its conditional law is the normalized two-SLE$_6$ law
in the resulting quad $\Omega_{ij}$; otherwise its contribution is
zero.  Set $S_{ij}=\dist(z,\partial\Omega_{ij})$.  If $N_R$ denotes
the number of original boundary chords meeting $B_R(z)$, the surgery
identity gives
\begin{align}\label{sc:pair-decomposition}
 D_{r,b}^{D}
 &:=(\nu_\varnothing^{D}-\nu_{B_r}^{D})
       -b^{-y}(\nu_\varnothing^{D}-\nu_{B_{br}}^{D})\notag\\
 &=\sum_\alpha p_\alpha\sum_{i<j}J_{\alpha,ij}
   \int\one_{\{S_{ij}>R_0\}}
       [H_{\Omega_{ij}}(r)-b^{-y}H_{\Omega_{ij}}(br)]
          \,d\mu_{\alpha,ij}+\mathcal E_{r,b},\\
 \|\mathcal E_{r,b}\|_{\var}
 &\le C\Prob(N_{R_0}\ge3).\label{sc:buffer-error}
\end{align}
Here the continuum expression initially refers only to finitely many
marked arcs and their finite partition space.  At the lattice level
the same decomposition is made before taking the limit.  When at most
two chords enter the buffer, there is at most one selected pair that
can change the record.  When three or more enter, the exceptional
contribution is bounded by the probability in
\eqref{sc:buffer-error}.  The pattern probabilities $p_\alpha$ and retained marginals
$\mu_{\alpha,ij}$ weight every term.

Consider a dyadic shell $\ell\le S_{ij}<2\ell$ with $2\ell<cd$.
Another retained boundary chord then comes within $2\ell$ of $z$.
If the two selected chords both hit $B_{c_0\ell}(z)$, at least three
original chords hit $B_{2\ell}(z)$.  Conditional expectation followed
by summation over the original weights gives
\begin{align}\label{sc:shell-tower}
 &\sum_\alpha p_\alpha\sum_{i<j}
   \int\one_{\{\ell\le S_{ij}<2\ell\}}
          H_{\Omega_{ij}}(c_0\ell)\,d\mu_{\alpha,ij}\notag\\
 &\hspace{28mm}\le
   \E[N_{2\ell}^2\one_{\{N_{2\ell}\ge3\}}]
   \le C_\eta(\ell/d)^{35/12-\eta}.
\end{align}
The final inequality is the count-weighted six-arm estimate of \cite[Lemma~7.5 and Section~7.3]{StressPaper}.  It
combines the six-arm exponent $35/12$ \cite[Theorem~4]{SW} and the separated-arm estimates \cite[Section~2.1 and Appendix~A]{GPS} with the exponential tail for
the number of traversing chords.  It is taken in the unconditioned
law, so its constant does not depend on $\alpha$ or the number of
initial boundary arcs.  For the macroscopic shell the corresponding
second moment is bounded by a constant.

Applying \eqref{sc:quad-defect} inside \eqref{sc:pair-decomposition}
and using \eqref{sc:shell-tower} bounds a shell by
\begin{equation}\label{sc:shell-power}
 C_\eta(r/\ell)^{119/60}(\ell/d)^{35/12-\eta}
 =C_\eta(r/d)^{119/60}(\ell/d)^{14/15-\eta}.
\end{equation}
Choose $0<\eta<14/15$.  The dyadic shell sum is finite, with a
constant independent of its number of shells.  The macroscopic shell
contributes $C(r/d)^{119/60}$, and the buffer error has the higher
power $35/12-\eta$.  This proves the finite-marked-boundary version
of the defect estimate.  Here absolute values are taken after the probability-weighted
decomposition, so the positive conditional bound controls the signed row.

\subsection{From finitely many tips to the microscopic frontier}

Protect $B_R(z)$, with $R$ a fixed small fraction of $d$, and run the
source-independent exploration of
\cite[Theorem 8.4 and Section 8]{StressPaper}.  Since it queries no
site in the protecting disk, the transcript has the same
law for the unforced experiment and for both deleted disks.  The
remaining source component contains $B_{R-O(a)}(z)$ and has
alternating active tips.  A deterministic completion of norm at
most one restores every original frontier label and every outer
identification.

Restrict first to transcripts with at most $M_0$ active tips and
separation at least $\delta$, keeping $r,R,M_0,\delta>0$ fixed.
The continuity needed to pass the finite-boundary estimate to these
transcripts concerns curves and targets in the protected interior.
The passage to the limit uses the following continuity properties.

Take any sequence of meshes tending to zero and of such transcript
values, allowing also the comparison factors $b\in[1/2,1]$ to vary.
Translate the source to zero.  By
\cite[Lemma~8.3 and Theorem~8.4(iii)]{StressPaper}, a subsequence has
a fixed number and cyclic order of tips, a limiting factor $b$, and
marked Carath\'eodory convergence to a domain containing $B_R(0)$.
The limiting prime ends are distinct.  The conditional color law in
each domain is the ordinary percolation law with these alternating
boundary colors.  Therefore \cite[Theorem~7.2, Lemma~7.3, and
Proposition~8.5]{StressPaper} give convergence of its labeled interface
tuple in disk coordinates, together with its link-pattern labels.

To pass the buffer tests to the limit, choose $L<R/2$ larger than all
buffer radii.  If $f_n$ and $f$ are the normalized disk maps, the
functions
\[
 \min\{L,|f_n^{-1}(\zeta)|\},\qquad
 \min\{L,|f^{-1}(\zeta)|\},
\]
extended by $L$ to the unit circle, converge uniformly on the closed
disk.  Indeed, their nonconstant parts lie in a common compact subset
of the disk, since the source domains contain $B_{R/2}(0)$, and the
inverse maps converge locally uniformly there.  The minimum of a
continuous function along a curve is continuous in the uniform curve
metric modulo reparametrization.  There are finitely many limiting
curves, so choose the buffer radius outside the countable union of
atoms of their minimum-distance laws.  The buffer-avoidance indicators
and buffer counts then converge jointly.  This buffer may be chosen
for the limiting law of the sequence; the estimates above are uniform
throughout its allowed fixed-factor range.

The disks $B_r$ and $B_{br}$ have positive radii at this stage.
The maps and their derivatives converge on a neighborhood of them;
their images, including the lattice-cell error, lie between arbitrarily
close smooth offsets of the limiting targets.  For a selected pair,
convergence of the full labeled tuple brackets the lattice probability
of buffer avoidance and two target contacts between the corresponding
limiting probabilities for an inner and an outer offset.  Inner hits
have a positive margin and survive small curve perturbations; limits
of lattice contacts lie in every outer offset.  The buffer indicator
converges by the preceding minimum-distance argument.

To make these two bounds agree, fix a contributing tuple of the other
curves with $S_{ij}>R_0$.  Its selected pair has the two-SLE law in
$\Omega_{ij}$, and its crossing probability $p_{{\rm cr},\Omega_{ij}}$
is positive.  The two-contact probability is the lost-crossing
probability divided by this number \cite[(6.3) and the proof of Lemma~7.4]{StressPaper}. The strip estimate, applied
to the lost crossing, gives continuity of
$H_{\Omega_{ij}}(K)$ under small target offsets.
For a nonsmooth complementary domain, first map to the disk.  The
buffer separates the target from every other curve, so the normalized
map is nearly affine on the target when $r/R_0$ is small.  The images
of its circular offsets then satisfy the controlled analytic-target
bounds required in \cite[(6.3)]{StressPaper}.  Hence, for each such tuple,
\[
 H_{\Omega_{ij}}(K^{(+h)})-
 H_{\Omega_{ij}}(K^{(-h)})\longrightarrow0
 \qquad(h\downarrow0).
\]
Here $K^{(\pm h)}$ are the outer and inner normal offsets, respectively.
The continuity estimate for a fixed tuple may contain
$p_{{\rm cr},\Omega_{ij}}^{-1}$.  The displayed difference itself lies
between zero and one, so bounded convergence integrates it against the
original marginal $\mu_{\alpha,ij}$.  In the other-component cases the
joint hitting probability is zero.  The limiting inner and outer
brackets therefore agree at the original target radius.  This proves
convergence of the joint selected-pair event before its limiting law
is disintegrated, with the original pattern and marginal probabilities
as its weights.

The limiting row consequently has the probability-weighted
decomposition \eqref{sc:pair-decomposition}.  The shell and buffer
bounds use only the independent colors in the protected disk, so they
give the same constant $C(r/R)^{119/60}$ for every such limit.
For the fixed number of tips the partition space is finite; convergence
of its coordinates implies convergence in variation norm.  If the
limiting upper bound were not uniform over the transcripts, one could
select meshes and transcripts exceeding it by a fixed positive amount.
The sequence just considered would preserve that excess in its limiting
row, contradicting the shell bound.  Original frontier labels enter
through the norm-one completion and impose no continuity requirement
on that completion.

The excluded transcripts have probability at most
$Ce^{-cM_0}+C\delta/R$.  On them use the elementary defect bound
$2(1+2^y)$.  The norm-one completion and the estimate just obtained
therefore give, uniformly in the original microscopic boundary data,
\begin{align}\label{sc:protected-bound}
 \limsup_{a\downarrow0}\|D_{r,b}^{a,D}\|_{\var}
 \le C(r/R)^{119/60}
   +2(1+2^y)\{Ce^{-cM_0}+C\delta/R\}.
\end{align}
Send $M_0$ to infinity and $\delta$ to zero at fixed $r,R$, before
any factor $r^{-y}$ is allowed to diverge.  Since $R$ is comparable
with $d$, the full-frontier defect is
\begin{equation}\label{sc:defect}
 \limsup_{a\downarrow0}
 \left\|(\nu_\varnothing^{a,D}-\nu_{B_r}^{a,D})
       -b^{-y}(\nu_\varnothing^{a,D}-\nu_{B_{br}}^{a,D})
 \right\|_{\var}
 \le C(r/d)^{119/60}.
\end{equation}
The same bound holds after any admissible common exterior
identification, because that operation is a norm-one kernel.

Dividing \eqref{sc:defect} by $r^y$ compares $R_r$ and $R_{br}$.
For any fixed $0<r\le\epsilon$, telescope a finite chain of dyadic
scales and use one final factor $b\in[1/2,1]$.  The mesh upper limit
is taken after this finite telescoping.  Its bound is at most
\begin{equation}\label{sc:dyadic-sum}
 C d^{-y}(\epsilon/d)^\beta
               \sum_{k\ge0}2^{-k\beta}.
\end{equation}
This is uniform in $r$, and hence proves the Cauchy conclusion in
\eqref{eq:scalar-input}.  Finally compare with one reference radius
$r_0=cd$, for which
$\|R_{r_0}^{a,D}\|_{\var}\le2r_0^{-y}$.  The same telescoping
proves the bounded-row assertion.  This completes the proof of
Theorem~\ref{thm:scalarrow}.

\subsection{Arbitrary finite joint insertions}

Take finitely many scalar disks, stress ellipses, and density roots
with disjoint fixed protecting neighborhoods.  Let $\tau_{a,r}$
denote the holomorphic angular source of
\cite[(4.8) and Theorem 9.1]{StressPaper}, and use its complex conjugate for
$\bar T$.  Conjugation preserves its variation norm, its bounded-row
estimate, and its $1/4$ Cauchy rate.  At positive source radii, expand
the product of factors $1-H_{B_r}$ and the angular integrals.  Every
term is a density correlation in a domain with a fixed finite number
of smooth holes.  It has a mesh limit by
\cite[Theorem~10.1 and Sections~15--17]{StressPaper}, and angular dominated convergence is
valid because all radii are fixed at this stage.

The normalized exterior completion is uniformly bounded
before the source rows are integrated.  Given any realizable
tuple of source records, Camia's sign rule \cite[(1.8)--(1.9)]{Camia} makes the completion the indicator
that every final marked cluster has even parity.  It can be nonzero
only if each density root has an open arm through its own disjoint
root disk.  Factoring these independent probabilities before the
density normalization gives a bound by a constant on every compact
separated configuration set.  This is pointwise in the density roots;
the established density-coordinate testing may subsequently be
applied.

Now replace one source row at a time.  Use
Theorem~\ref{thm:scalarrow} in a changed scalar slot, the angular
Cauchy estimate of \cite[Theorems~9.1 and 17.1]{StressPaper} in a changed stress slot, and bounded rows in every
unchanged slot.  If the scalar reference radii are $\epsilon_j$ and
the stress reference radii are $r_k$, the finite multilinear
telescoping identity gives
\begin{equation}\label{sc:joint-cauchy}
 \left|\left\langle F_{\boldsymbol\rho,\boldsymbol s}
             -F_{\boldsymbol\epsilon,\boldsymbol r},\psi
       \right\rangle\right|
 \le C_\psi\left(\sum_j\epsilon_j^{11/15}
                    +\sum_k r_k^{1/4}\right),
 \qquad \rho_j\le\epsilon_j,\quad s_k\le r_k.
\end{equation}
Fixed separation lengths are absorbed in $C_\psi$.  Compare two
cutoff tuples through their coordinatewise minimum.  This proves a
unique joint limit with all radii tending to zero at arbitrary
relative rates, and the same bound estimates its cutoff error.
The constants may depend on the fixed insertion count. The symmetry of
the finite-radius products passes to the joint limit.

\subsection{Conformal covariance and pointwise two-root correlations}

Let $f$ be conformal and regular on the separated source
neighborhoods.  The image of a radius-$r$ disk differs from its
affine image by normal displacement $O(r^2)$.  For every fixed
$1<p<5/4$, the strip estimate \eqref{eq:strip-input} and the relaxed
four-arm bound give the scalar-row error
\begin{equation}\label{sc:scalar-shape}
 C r^{-y}\alpha_4(Cr,d)\frac{r^2}{r}
 \le C_p r^{p-1/4}=o(1).
\end{equation}
The affine radius is $|f'(z)|r$, so the scalar multiplier is
$|f'(z)|^y$.  By \cite[Section~17]{StressPaper}, the corresponding normalized angular-row error is
$O(r^{p-1})$, and changing the angular variable gives the exact
affine multipliers $f'(w)^2$ and $\overline{f'(w)}^2$ for $T$
and $\bar T$.  Finite-hole density covariance \cite[Theorem~10.1]{StressPaper} and bounded
multilinear completion pass these comparisons through every fixed
finite word.  Thus the weights are
\begin{equation}\label{sc:weights}
 (h,\bar h)_\Phi=(5/96,5/96),\quad
 (h,\bar h)_{\Eo}=(5/8,5/8),\quad
 (h,\bar h)_T=(2,0),\quad
 (h,\bar h)_{\bar T}=(0,2).
\end{equation}
In particular all the plane words have their asserted M\"obius
covariance.  The same local transport proves covariance in the
controlled finite-hole domains whenever the conformal map is
admissible for the finite-hole theorem.

We also need continuous representatives.  To move a
scalar center by $h$ with $|h|\ll d$, first use an intermediate
radius $\epsilon\gg|h|$.  The row Cauchy estimate at the two centers
and then the strip estimate for translating the fixed-radius disk
give
\begin{equation}\label{sc:scalar-center}
 C d^{-y}\left\{(\epsilon/d)^{11/15}
  +( |h|/d)(\epsilon/d)^{p-y-1}\right\}.
\end{equation}
For $p=6/5$, choose $\epsilon/d=(|h|/d)^{60/107}$.  Both terms are
$O((|h|/d)^{44/107})$.  By \cite[Section~9.4, (9.13)--(9.14)]{StressPaper}, stress centers have the sufficient modulus
$O(|h|^{5/41})$ obtained from their $1/4$ Cauchy rate and the same
strip comparison.  Multilinear telescoping transfers these moduli
to every fixed finite joint word after the required density tests,
and also pointwise for fixed external density roots.

Suppose now that there are exactly two density roots $u\ne v$.
At every fixed separated configuration the finite-hole theorem and
the pointwise root-completion bound give the finite-radius mesh
limit.  Applying \eqref{sc:joint-cauchy} before testing the two
roots gives a pointwise limit, uniformly on separated compact
sets of root and source positions. This convergence is uniform in the source cutoffs after taking the
pointwise mesh limit. Continuity in the source
centers follows from \eqref{sc:scalar-center} and its stress
counterpart at fixed $u,v$.

To obtain continuity in the roots as well, use
$A_{u,v}(\zeta)=(\zeta-u)/(v-u)$.  It sends them to the fixed
pair $0,1$.  The exact affine source multipliers and the two
density factors express the original correlation as a smooth
nonzero prefactor times the correlation at these fixed roots and
at the continuously moving source centers $A_{u,v}(z_j)$.
On a neighborhood of any separated configuration these transformed
centers remain separated.  Their just-proved continuity therefore
proves joint continuity in all original coordinates.  This argument
applies to any fixed finite numbers of scalar, holomorphic stress,
and antiholomorphic stress insertions.  Equality of such a
continuous representative with a distributionally identified
continuous formula holds everywhere, by testing their difference.
This proves the two-root assertion of Theorem~\ref{thm:scalarjoint},
including the two-scalar correlations used in Section~\ref{sec:probabilities}.

\subsection{The Ward hierarchy with both stress chiralities}

We give the extension explicitly, since the principal theorem of
Paper~I is stated for holomorphic
stress words.  For a separated word $X=\prod_j X_j(\xi_j)$ with
weights from \eqref{sc:weights}, the asserted identities are
\begin{align}
 \langle T(w)X\rangle
 &=\sum_j\left\{\frac{\partial_{\xi_j}}{w-\xi_j}
              +\frac{h_j}{(w-\xi_j)^2}\right\}
                      \langle X\rangle,\label{sc:holo-ward}\\
 \langle\bar T(w)X\rangle
 &=\sum_j\left\{\frac{\partial_{\bar\xi_j}}{\bar w-\bar\xi_j}
              +\frac{\bar h_j}{(\bar w-\bar\xi_j)^2}\right\}
                      \langle X\rangle.\label{sc:anti-ward}
\end{align}
The coordinate derivatives act on the full expression to their
right and are distributional in the original scalar and density
coordinates.  The central charge is zero.
The differential form is the standard zero-central-charge Ward recursion, with a conformal-restriction antecedent in \cite[(4.11)]{DRC}. The following argument proves its realization on the enlarged class, including mixed chirality.

Insert first a holomorphic stress at $w$ with ellipse radius $s$.
The Joukowski map of \cite[Section~17]{StressPaper} and its inverse are
\begin{equation}\label{sc:circularization}
 f_t(\zeta)=\zeta+\frac{t}{\zeta-w},\qquad
 t=es^2e^{2i\phi},\qquad
 g_t(\zeta)=\zeta+\frac{t}{w-\zeta}+O(t^2).
\end{equation}
The derivatives of the remainder are uniform on the other source
neighborhoods.  In particular
$g_t'(\zeta)=1+t/(w-\zeta)^2+O(t^2)$, and the true image of another
radius-$r$ target differs from its affine image by normal width
$O(|t|r^2)$.  Applying \eqref{eq:strip-input} with the scalar normalization $r^{-5/4}$ to disks and the stress-image estimate of \cite[Section~17]{StressPaper} to ellipses gives
\begin{equation}\label{sc:transport-row-errors}
 \|E_j(t)\|_{\var}\le C_p|t|a_j,\qquad
 a_j=\begin{cases}
      r_j^{p-1/4},&\text{scalar slot},\\
      r_j^{p-1},&\text{either stress chirality}.
     \end{cases}
\end{equation}
The unchanged affine rows have a common bound $B\ge1$ on a fixed
separated compact set.  For $N$ other source slots, expanding the
multilinear completion in all nonempty error subsets and dividing
by the first angular normalization $|t|=es^2$ gives
\begin{equation}\label{sc:transport-product}
 C\sum_{\varnothing\ne I\subseteq\{1,\ldots,N\}}
 |t|^{|I|-1}B^{N-|I|}\prod_{j\in I}a_j
 \le C_N\sum_{j=1}^N a_j=o(1).
\end{equation}
Every exponent in $a_j$ is positive.  This proves vanishing as the source radii tend jointly to zero.  The estimate also holds with
the first ordinary circular hole present, whose probability row
has norm one.

To remove the first circle, we transfer the coordinate changes to smooth tests by the duality argument of \cite[Lemma~17.2 and Sections~17.3--17.4]{StressPaper}. For scalar radii and either angular sign, we test all moving coordinates and average each remaining source radius $r_j$ over $r_je^{\ell_j}$ with a smooth compactly
supported kernel $\chi_j(\ell_j)$ of integral one.  These averages
have the independently constructed raw limit by
\eqref{sc:joint-cauchy}.  A coordinate transport together with its
affine radius changes acts, after change of variables, on a smooth
test $\Xi_t$.  Radius multiplication becomes translation of $\ell_j$ and acts on the
smooth kernel $\chi_j$.  For one fixed sufficiently high test
seminorm $p_M$,
\begin{equation}\label{sc:weak-transport}
 \begin{split}
 p_M(\Xi_t-\Xi_0)&\le C|t|,\\
 p_M(\Xi_t-\Xi_0-t\Xi_+-\bar t\Xi_-)&\le C|t|^2.
 \end{split}
\end{equation}
Thus a distribution family of size $A$ contributes only $O(A)$
to its normalized second angular coefficient after its constant
term is subtracted.  This follows directly by pairing the family
with $\Xi_t-\Xi_0$ and then dividing by $es^2$.

Let $B_{s;\boldsymbol r}$ be the difference between the remaining
word with the ordinary circle $B_s(w)$ closed and the same word in
the plane.  The ordinary-hole estimate \eqref{eq:hole-input},
bounded other source rows, and root completion give
\[
 |\langle B_{s;\boldsymbol r},\psi\rangle|
       \le C_{\psi,p}s^p.
\]
This is uniform on the enlarged logarithmic-radius windows.
The untransported circle term is independent of $\phi$ and has
zero second harmonic.  Apply \eqref{sc:weak-transport} to its
transported difference: its normalized angular contribution is
$O(s^p)$ and tends to zero.  Similarly the plane correlation of
the remaining regulators differs from its raw limit by
$O(\sum_{\rm scalar}r_j^{11/15}+\sum_{\rm stress}r_j^{1/4})$.
Transporting that error by duality retains this same vanishing
bound after angular normalization.  Therefore only the transport
of the existing radius-independent limit contributes.

The coefficient of $t$ in this transport is the operator
in \eqref{sc:holo-ward}.  A scalar multiplier $|g_t'|^y$
contributes $y/2=5/8$, a density multiplier contributes $x/2=5/96$,
and the two angular multipliers $g_t'^2$ and
$\overline{g_t'}^2$ contribute holomorphic weights $2$ and
$0$.  The velocity of every unbarred coordinate is
$1/(w-\xi_j)$.  The $\bar t$ coefficient is killed by
$e^{-2i\phi}$, and the tested second-order remainder contributes
$O(s^2)$.  Using the conjugate angular source selects $\bar t$
instead and proves \eqref{sc:anti-ward}.

Induct on the total number of stress insertions, keeping the
arbitrary finite scalar--density word as the initial correlation.
The two preceding error estimates and
\eqref{sc:transport-product} prove the induction at each order.
After testing the original scalar and density coordinates, the
recursion is holomorphic in each $T$ center and antiholomorphic in
each $\bar T$ center: start with all stresses of one chirality and
then add the others.  A term differentiating the opposite
chirality vanishes, and the remaining rational kernels preserve
this property.  Permutation symmetry of the raw lattice products
then gives the same identity in every insertion order.

Finally remove the temporary logarithmic averages using the raw
joint Cauchy bound.  The equality holds as a distribution in all
moving centers.  The center moduli above identify its continuous
representative at every fixed separated source configuration
whenever the original density tests are kept.  The pointwise
two-root interpretation was proved separately and is compatible
with this equality.  This establishes the Ward part of
Theorem~\ref{thm:scalarjoint}.

\subsection{The probability-weighted four-tip calibration}\label{sc:sec:fourtip-calibration}

In a clean quad there are two open boundary arcs.  Write
$e_{\rm join}$ and $e_{\rm separate}$ for the two boundary
partitions, and let $p$ be the probability that the open arcs
join.  Closing the disk can only change join to separate.  The
two-interface surgery of \cite[Lemma~6.1]{StressPaper}, with its strip estimate for target offsets, therefore gives, after the
fixed-radius mesh limit,
\begin{equation}\label{sc:quad-loss}
 \nu_\varnothing-\nu_{B_r(z)}
   =pH_\Omega(r)(e_{\rm join}-e_{\rm separate}).
\end{equation}
Together with \eqref{sc:positive-green}, it identifies the
scalar row as $c_*p\mathcal G_\Omega(z)$ times this signed vector.

To determine the angular dependence, map
$z$ to $0$ in $\DD$ and label the four endpoints $a_1,b_1,a_2,b_2$
in cyclic order for the selected link pattern.  Put
$d_{uv}=|u-v|$ and
\[
 R=\frac{d_{a_1b_2}d_{a_2b_1}}{d_{a_1a_2}d_{b_1b_2}},\qquad
 F(R)={}_2F_1(1/3,2/3;4/3;R),\qquad
 c_C=\frac{\Gamma(2/3)}{\Gamma(1/3)\Gamma(4/3)}.
\]
Cardy's formula for the selecting crossing \cite[preprint (1.1)--(1.2)]{SheffieldWilson}, in the coordinates of \cite[Section~6.4]{StressPaper}, and Zhan's conditional Green factor \cite[Theorem~1.1]{ZhanGreen} at $\kappa=6$ give
\begin{equation}\label{sc:cardy-green}
 p=c_CR^{1/3}F(R),\qquad
 \mathcal G_{\DD}(0)=\frac14
 \frac{(d_{a_1b_1}d_{a_2b_2})^{1/3}
       (d_{a_1a_2}d_{b_1b_2})^{2/3}}{F(R)}.
\end{equation}
The factors $F(R)$ cancel in the product. Substituting the definition of $R$ leaves each of the six chord lengths to the power $1/3$, so
\begin{equation}\label{sc:quad-calibration}
 c_*p\mathcal G_{\DD}(0)
   =c_E\prod_{j<k\le4}|e^{i\theta_j}-e^{i\theta_k}|^{1/3},
 \qquad c_E=\frac{c_*c_C}{4}>0.
\end{equation}
This proves the probability-weighted formula
\eqref{eq:quad-input}, with its join-minus-separate sign.  In a
general domain it has the scalar conformal factor $|f'(z)|^y$.

\subsection{The positive plane calibration}

The pointwise construction with two roots and M\"obius covariance
give the three-point form \eqref{eq:three-input}, initially with
a finite constant $\CC\ge0$.  The exponent of $|u-v|$ is
$y-2x=25/24$.  Its nonnegativity follows at each mesh from the
probability of a connection lost on closing the disk.  To prove that the scalar couples nontrivially to the density pair, we
construct a connection that the disk must interrupt.

The positive quad calculation first gives the lower four-arm bound
needed for this construction.  Choose one fixed nondegenerate quad containing
$B_{2R}(0)$.  Its lost-crossing event supplies four alternating
sampled arms from $B_{2r}(0)$ to $\partial B_R(0)$: two portions
of the original open crossing and two portions of the closed
separator created by disk deletion.  Outside the deleted disk
the latter are closed in the original configuration.
The annulus is wholly inside the quad, where the sampled sites
have the ordinary product law.  Hence, after removing the mesh,
\begin{equation}\label{sc:lower-arm-from-green}
 \alpha_4(2r,R)\ge pH_\Omega(r)\ge c_R r^y
\end{equation}
for sufficiently small $r$. Separated-arm comparison \cite[Section~2.1 and Appendix~A]{GPS} absorbs the fixed offsets of the inner radius, and \eqref{sc:positive-green} gives the last inequality in this fixed quad.

It is enough to test $z=0,u=-2,v=2$.  Choose a small fixed $R$
and disjoint fixed root disks around $u,v$.  Require four
alternating arms across the annulus from $2r$ to $R$, with
separated landing arcs.  At the inner boundary use fixed-ratio
corridors to join the two open arms through $B_r$ and bring the
two closed arms to that disk.  At the outer boundary join the
open arms to the two root disks.  Join the two closed arms by a
closed corridor outside $B_R$ which, after completion through the
closed source disk, surrounds $u$ and excludes $v$.  The fixed
corridors can be chosen disjoint except at their same-color
junctions.  Before deletion they give an open $u$--$v$ connection;
after deletion the closed circuit prevents every such connection,
including any path attempting a distant detour.

Separated-arm extension and RSW \cite[Section~2.1 and Appendix~A]{GPS} give a constant cost for these
fixed-aspect corridors. At each root require an arm to the outer
edge of its private disk, an open circuit in a concentric annulus
inside that edge, and an open corridor ending inside the circuit.
The arm and corridor then meet the same circuit. In each private
disk these are increasing events, so Harris--FKG and RSW give a
cost bounded below by a constant times the root-arm probability.
The two root neighborhoods are disjoint and avoid the closed
corridors. By the one-arm ratio \cite[(11.3)]{StressPaper}, each root-arm probability is comparable to $\pi_a$.  Therefore, at sufficiently fine mesh,
\begin{equation}\label{sc:strict-density-positive}
 \Prob_a\{u^a\leftrightarrow v^a,
             \ u^a\not\leftrightarrow v^a
                      \text{ after closing }B_r\}
 \ge c\pi_a^2\alpha_4^a(2r,R).
\end{equation}
The open and closed parts are glued through disjoint corridors.  Divide
by $\pi_a^2r^y$, remove the mesh at fixed $r$, and then let $r$
tend to zero using \eqref{sc:lower-arm-from-green}.
The limiting scalar--two-density
correlation is strictly positive, so $\CC>0$.  This completes the
calibration part of Theorem~\ref{thm:scalarjoint}.

The constant $c_E$ calibrates a boundary-partition response, whereas
$\CC$ uses the normalized plane density pair.
Every scalar regulator has mean zero, as does each angular
regulator.  Products of any nonempty finite family supported in
disjoint source neighborhoods therefore have zero vacuum
expectation by product independence.  Their limiting vacuum
correlations vanish as well.  The positive calibrations above identify its nonzero correlations with
boundary partitions and density pairs.

\section{Leading scalar--density fusion}
\label{sec:leading-fusion}

At a distance, a small group of marked clusters can lose the details of
its internal connections. An open circuit screens those details while
preserving the total parity of the marks. We use this mechanism to prove
that $\rho^y\Eo(z)\Phi(z+\rho u)$ approaches a multiple of one density
row, uniformly under bounded exterior completion. The three-point
function \eqref{eq:three-input} then identifies that multiple.

The open-cutset coupling follows the methods of
\cite[Lemma~2.1]{Camia} and
\cite[Lemmas~2.1--2.3 and Section~2.5]{Hillairet}. We extend it below to
odd parity and signed rows.

\subsection{Odd survival is an increasing event}

Work first at a fixed mesh $a$, with $a\ll s<d/10$. An incoming realizable
record $c$ on the cut surrounding $B_s(z)$ specifies all occupied ports,
their connections through the inner region, and a parity for each open
block. Its connections are realized entirely inside the cut; the annular
occupations retain their product law. Assume that its
total parity is odd. The number and geometry of its even blocks are
unrestricted. For the scalar--density packet there is just one odd block,
but the finite argument permits any odd total parity.

Fill the collar to the cut at radius $d$ with its original product law.
Let $\mathsf S_c$ be the event that every component that fails to reach
the outer cut has even parity. Write
\begin{equation}\label{odd:kernel}
 K_{s,d}^a(c,\cdot)
 =\Prob_a\bigl(\hbox{complete outgoing marked record}\in\cdot,
                    \mathsf S_c\bigr),
 \qquad q_c=K_{s,d}^a(c,\one)=\Prob_a(\mathsf S_c).
\end{equation}
Camia's sign rule \cite[(1.8)--(1.9)]{Camia} makes $K_{s,d}^a$ substochastic. A trapped odd component kills the row, and
a trapped even component is erased. The outgoing record retains every
frontier occupation and every equivalence class, including the even
classes. Denote an ordinary radial open-arm probability by
$\alpha_1^a(s,d)$, allowing fixed changes of the two radii in inequalities
with a constant $C$.

\begin{lemma}[Odd survival and its mass]\label{odd:monotonicity}
The event $\mathsf S_c$ is increasing in the sampled occupations. Its
surviving output has odd total parity, and
\begin{equation}\label{odd:survival-mass}
 q_c\le C\alpha_1^a(s,d).
\end{equation}
\end{lemma}
\begin{proof}
Opening sites joins existing open components or adds unmarked vertices.
An old component touching the outer cut still touches it. A new
component that does not touch that cut is a union of old components
that did not touch it, together with unmarked vertices. On
$\mathsf S_c$ each such old component was even, so the new component is
even. This proves monotonicity. The event therefore allows odd blocks to merge.

Erasing trapped even components leaves the odd total parity unchanged.
At least one odd component therefore reaches the outer cut. Its path
contains an ordinary open arm across the sampled annulus, proving
\eqref{odd:survival-mass}.
\end{proof}

\subsection{A sampled open cutset screens the full partition}

\begin{lemma}[Odd-parity screening]\label{odd:screening}
Let $\Gamma$ be a connected set of sampled open sites separating the
inner cut from the outer cut, with $\Gamma\subset B_{d/3}(z)$. Fix any
history on and inside $\Gamma$ that declares $\Gamma$ open and has
positive probability conditional on $\mathsf S_c$. The remaining
exterior law is product percolation conditioned on
$\Gamma\leftrightarrow\partial B_d(z)$. The outgoing record can be
computed by assigning one odd mark to $\Gamma$ and using only this
exterior configuration. It is independent of the interior input and
history.
\end{lemma}
\begin{proof}
On the event that $\Gamma$ is open, every inner component reaching the
exterior joins the same connected open set $\Gamma$. Let $H_c$ be the
event, determined on its inner side, that all components failing to
reach $\Gamma$ are even. On the event that $\Gamma$ is open,
\begin{equation}\label{odd:factorization}
 \mathsf S_c
 =H_c\cap\{\Gamma\leftrightarrow\partial B_d(z)\}.
\end{equation}
Indeed, on $H_c$ the total parity joining $\Gamma$ is odd; consequently
that component must reach the outer cut. Conversely these two
conditions leave no trapped odd component. The two factors in
\eqref{odd:factorization} involve disjoint unqueried interior and
exterior variables. Product independence cancels the interior factor
from every exterior conditional probability, including after a partial
interior history has been fixed.

Any connection between exterior sites that uses the interior can be
rerouted through $\Gamma$, since $\Gamma$ is connected. Thus the exterior and its one odd mark determine every outgoing
equivalence class. This proves the
record assertion as well as the conditional-law assertion.
\end{proof}

Figure~\ref{fig:odd-cutset} illustrates the replacement of the inner history by its surviving parity, while every exterior connection is kept.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 openpath/.style={blue!65!black,line width=1.1pt}]
 \def\commonexterior{%
  \draw[gray!70,line width=.8pt] (0,0) circle (2);
  \draw[blue!65!black,line width=2pt]
    plot[smooth cycle,tension=.8] coordinates
    {(1.1,0)(.88,.75)(.25,1.12)(-.66,.95)(-1.12,.25)
     (-.9,-.65)(-.15,-1.08)(.8,-.8)};
  \draw[openpath] (.25,1.12) .. controls (.15,1.6) and (.5,1.6) .. (.4,1.96);
  \draw[openpath] (.88,.75) .. controls (1.45,.72) and (1.4,1.18) .. (1.6,1.2);
  \draw[openpath] (-.9,-.65) .. controls (-1.2,-.8) and (-1.55,-.8) .. (-1.73,-1);
  \draw[openpath] (-1.83,.8) .. controls (-1.65,.35) and (-1.83,-.15) .. (-1.96,-.4);
  \foreach \x/\y in {.4/1.96,1.6/1.2,-1.73/-1,-1.83/.8,-1.96/-.4}
    \fill (\x,\y) circle (.04);
  \node[fill=white,inner sep=1pt] at (-.87,1.17) {$\Gamma$};
  \node at (0,-2.3) {outer cut $\partial B_d(z)$};}
 \begin{scope}[shift={(-3.05,0)}]
  \commonexterior
  \draw[dashed,gray!80] (0,0) circle (.58);
  \node[font=\scriptsize,fill=white,inner sep=1pt] at (.06,-.65) {inner cut};
  \draw[openpath] (-.24,.2)--(-.5,.42)--(-.66,.95);
  \draw[openpath] (.25,.05)--(.55,.38)--(.88,.75);
  \draw[openpath] (-.25,-.2)--(-.5,-.45)--(-.9,-.65);
  \draw[openpath] (-.15,.15)--(.25,.05);
  \draw[openpath] (.04,-.24) arc[start angle=10,end angle=290,radius=.12];
  \node[font=\scriptsize,fill=white,inner sep=1pt] at (.2,-.32) {even};
  \fill[purple!80!black] (-.24,.2) circle (.05);
  \node[font=\scriptsize,above left=1pt] at (-.24,.2) {odd};
  \node at (0,2.5) {(a) The interior history};
 \end{scope}
 \begin{scope}[shift={(3.05,0)}]
  \commonexterior
  \fill[purple!80!black] (-.15,-1.08) circle (.065);
  \node[font=\small,fill=white,inner sep=1pt] at (-.15,-.76) {odd};
  \node at (0,2.5) {(b) The screened record};
 \end{scope}
 \draw[->,>=Stealth,line width=.8pt] (-.65,0)--(.65,0);
\end{tikzpicture}
\caption{A sampled connected open cutset screens the complete marked
record. The cutset $\Gamma$ is shown here as a circuit. On the survival
event, all marked components trapped on its inner side are even, and
the total parity reaching $\Gamma$ is odd. Every exterior connection
that enters the interior can be rerouted along $\Gamma$. Keeping the
same exterior configuration and placing one odd mark on $\Gamma$
therefore preserves all outgoing connections, including the unmarked
component at the left of each panel.}
\label{fig:odd-cutset}
\end{figure}

The factorization extends the usual open-circuit screening identity to odd total parity. The connected cutset reroutes all surviving passages through the inner region, including passages between unmarked ports.

\begin{proposition}[Uniform conditional coupling]\label{odd:coupling}
For any two realizable odd inputs $c,c'$ with $q_c,q_{c'}>0$,
\begin{equation}\label{odd:conditional-bound}
 \left\|q_c^{-1}K_{s,d}^a(c,\cdot)
        -q_{c'}^{-1}K_{s,d}^a(c',\cdot)\right\|_{\var}
 \le C\Prob_a\bigl(B_{2s}(z)
            \mathrel{\stackrel{\rm closed}{\longleftrightarrow}}
                     \partial B_{d/4}(z)\bigr).
\end{equation}
The constant is independent of $q_c,q_{c'}$ and of the even input
connections.
\end{proposition}
\begin{proof}
Use fresh independent uniform variables when querying sites. A base
sample declares a queried site open when its uniform variable is at
most $1/2$. Two further samples use the same variable, with thresholds
equal to the correct single-site probabilities under
$\Prob_a(\cdot\mid\mathsf S_c)$ and
$\Prob_a(\cdot\mid\mathsf S_{c'})$, respectively, given each sample's
own previously exposed colors. By Lemma~\ref{odd:monotonicity}, the survival event remains increasing in the unexposed product variables after any history of positive conditional probability. The Harris--FKG inequality therefore makes
each conditional threshold at least $1/2$.

The query order may depend on all previously used uniforms. Backward
induction on the number of unqueried sites shows that this adaptive order
preserves each marginal law. At a fixed past history the next chosen site is
deterministic, and its new uniform is independent of that history.
Its specified threshold gives the target conditional probability at
that site. By the induction hypothesis the rest of the algorithm,
with whatever subsequent adaptive choices it makes, samples the target
law conditional on the enlarged color history. Summing over the next
color recovers the target law conditional on the current colors. The
same argument applies to the base product law. The thresholds always use the sample's own revealed colors, while the
past uniforms determine the query order.

Use an outward exploration, following the circuit coupling of \cite[Lemma~2.1]{Camia}. Explore, in the base sample, the closed cluster
attached to an artificial closed seed $B_{2s}(z)$. The seed belongs to the auxiliary exploration; both percolation samples
retain their inner records. Reveal neighboring sites until the cluster
is surrounded or reaches radius $d/4$. In the latter case declare
failure. Otherwise fill the bounded holes of the discovered cluster.
Its outer boundary is a connected open cutset $\Gamma$ around the
seed; all queried sites lie on or inside it. On the triangular lattice
the outer vertex boundary of a connected set with connected complement
is connected \cite[Lemma~2.3]{Hillairet}. With fixed lattice buffers, $\Gamma$ lies in
$B_{d/3}(z)$. Failure implies a base closed arm from $B_{2s}(z)$ to
$\partial B_{d/4}(z)$.

Every base-open site is open in both conditional samples. Hence, on
success, the same $\Gamma$ is open in both. Continue by querying the
exterior of $\Gamma$ in the same deterministic order in the two
samples. Lemma~\ref{odd:screening} makes their single-site conditional
probabilities equal, first with no exterior colors fixed and then
inductively after each common exterior color. The shared uniforms give
identical exterior configurations. Their complete outgoing marked
records therefore coincide. Query any remaining interior sites last,
using each sample's own conditional probabilities as before. Both
full marginal laws are preserved by the sequential construction.

The base sample has its unconditioned product marginal, so the failure
probability is the unconditioned closed-arm probability in
\eqref{odd:conditional-bound}. The full variation distance is at most
twice a coupling's failure probability. This proves the asserted bound uniformly in the two survival
probabilities.
\end{proof}

\subsection{Survival probabilities and signed projection}

Let $F_d^a$ be the positive row of a single density root at $z$,
including its canonical normalization $g_a=c_\Phi\pi_a^{-1}$. Kill the
row unless the root reaches the cut at radius $d$. Set
\begin{equation}\label{odd:reference}
 m_d^a=F_d^a(\one)
     =g_a\Prob_a(z^a\leftrightarrow\partial B_d(z)),
 \qquad \sigma_d^a=F_d^a/m_d^a.
\end{equation}
The one-arm ratio \cite[(11.3)]{StressPaper} gives $m_d^a\longrightarrow c_\Phi d^{-x}>0$.
Disintegrating the density experiment at the inner cut expresses
$\sigma_d^a$ as a mixture of the normalized laws
$q_c^{-1}K_{s,d}^a(c,\cdot)$ for one-odd-block inputs. Its mixture weights are the inner-input probabilities multiplied by the
survival masses $q_c$ and normalized by their sum. Proposition~\ref{odd:coupling} and convexity therefore allow $\sigma_d^a$ to replace one of the laws in \eqref{odd:conditional-bound}.

For a signed input row $\xi$, multiply that conditional estimate by
$|\xi(c)|q_c$ and sum. Inputs with $q_c=0$ contribute zero. Using
\eqref{odd:survival-mass} and color symmetry gives
\begin{align}
 \left\|\xi K_{s,d}^a-
       (\xi K_{s,d}^a\one)\sigma_d^a\right\|_{\var}
 &\le C\alpha_1^a(s,d)\alpha_1^a(2s,d/4)
                  \|\xi\|_{\var},\label{odd:signed-projection}\\
 \|\xi K_{s,d}^a\|_{\var}
 &\le C\alpha_1^a(s,d)\|\xi\|_{\var}.
 \label{odd:propagation}
\end{align}
Both estimates retain the survival masses and hold before the local
field limits. The second follows directly from the necessary arm event.

The first arm factor has the bound with exponent $x$
and a constant after the fixed-scale mesh limit. If
$p_a(t)=\Prob_a(z^a\leftrightarrow\partial B_t(z))$,
quasi-multiplicativity \cite[Sections~2.1 and 5.1]{GPS} and the one-arm ratio \cite[(11.3)]{StressPaper}, with $x=5/48$ \cite{LSW}, give
\begin{equation}\label{odd:arm-ratio}
 \alpha_1^a(s,d)\le C\frac{p_a(d)}{p_a(s)},
 \qquad
 \limsup_{a\downarrow0}\alpha_1^a(s,d)
       \le C(s/d)^x.
\end{equation}
For the second factor it suffices to use
$C_\gamma(s/d)^\gamma$ for any fixed $0<\gamma<x$.

Consequently a family with local variation bound $C s^{-x}$ satisfies
\begin{equation}\label{odd:physical-projection}
 \limsup_{\rm reg}
 \|\xi_s^aK_{s,d}^a-b_s^aF_d^a\|_{\var}
 \le C_\gamma d^{-x}(s/d)^\gamma,
 \qquad b_s^a=\frac{\xi_s^aK_{s,d}^a\one}{m_d^a}.
\end{equation}
Here $\limsup_{\rm reg}$ means the mesh upper limit first and then
the required local source-regulator upper limits, with $s,d$ fixed.
The coefficients $b_s^a$ are bounded in the same order of limits by
\eqref{odd:propagation} and \eqref{odd:reference}. We retain the coefficients at finite mesh in the comparisons below.

\subsection{The local scalar--density response}

Translate $z$ to $0$, put the density at $\rho u$ with $|u|=1$, and
use disjoint local disks of radius $\rho/8$ around these two points.
Take the scalar source radius $\epsilon<\rho/100$, and surround the
two local disks by the cut $s=3\rho$. Let $\xi_{\rho,\epsilon}^a$
be the signed row on that cut for
\begin{equation}\label{odd:packet}
 \rho^y\Eo_{a,\epsilon}(0)\Phi_a(\rho u).
\end{equation}
The exact forcing identity \eqref{eq:forcing} writes its scalar
factor as a difference of two genuine percolation experiments.
Every record in this signed expansion is therefore realizable. The
scalar introduces no density mark. Whenever the packet survives it
has one odd block, together with all the even blocks created by the
two fillings.

The scalar row at its own local cut has norm at most $C\rho^{-y}$
by Theorem~\ref{thm:scalarrow}. The normalized density row has mass
at most $C\rho^{-x}$, by extracting its independent root arm before
normalization. The remaining unmarked filling in $B_{3\rho}$ is a
substochastic gluing kernel. Hence
\begin{equation}\label{odd:packet-norm}
 \limsup_{\epsilon\downarrow0}\limsup_{a\downarrow0}
 \|\xi_{\rho,\epsilon}^a\|_{\var}
 \le C\rho^y\rho^{-y}\rho^{-x}=C\rho^{-x}.
\end{equation}
This estimate is uniform in $u$. With $\rho<cd$ small enough that
$3\rho<d/10$, \eqref{odd:physical-projection} applies to
$R_{\rho,\epsilon,d}^a=\xi_{\rho,\epsilon}^aK_{3\rho,d}^a$.
It makes this whole row close to a bounded multiple of $F_d^a$.
The multiple must now be calibrated at this same outgoing cut.
The mesh limit is taken before $\epsilon$ is removed, at fixed positive
collision distance $\rho$.

\subsection{Calibration at the fixed outgoing cut}

Place one additional density at $v=2d$, in a local disk disjoint from
$B_d(0)$. Its exterior completion, multiplied by $d^x$, defines a
test $\varphi_d^a$ on every outgoing odd record. Join the record to
the remote-root experiment and impose the final even-parity rule.
For a nonzero result the remote root must have an arm out of its own
disk, of radius comparable with $d$. Consequently
\begin{equation}\label{odd:detector-bound}
 \limsup_{a\downarrow0}\|\varphi_d^a\|_\infty\le C,
 \qquad
 F_d^a(\varphi_d^a)\longrightarrow
 d^x\langle\Phi(0)\Phi(2d)\rangle
 =2^{-2x}d^{-x}>0.
\end{equation}
Also $\|F_d^a\|_{\var}=m_d^a\asymp d^{-x}$ for sufficiently small
mesh at this fixed $d$. The two-density and scalar--two-density correlations have the pointwise
representatives established in Theorem~\ref{thm:scalarjoint}, so this
bounded completion can be evaluated at the fixed remote root.
Independent remote root-arm extraction, \eqref{eq:density} and the pointwise three-point conclusion of Theorem~\ref{thm:scalarjoint} give this detector. Its cut is the completion cut $d$, held fixed throughout the extraction.

The following finite-dimensional inequality compares the projected row
with its calibrated coefficient. For any signed row $R$, positive row $F$, bounded test
$\varphi$ with $F(\varphi)>0$, and scalars $b,c$,
\begin{align}\label{odd:calibration-inequality}
 \|R-cF\|_{\var}
 &\le
 \left(1+\frac{\|F\|_{\var}\|\varphi\|_\infty}
                  {F(\varphi)}\right)\|R-bF\|_{\var}
 +\frac{\|F\|_{\var}}{F(\varphi)}
          |(R-cF)(\varphi)|.
\end{align}
Indeed, test $R-bF$ by $\varphi$ to bound $|b-c|F(\varphi)$,
then apply the triangle inequality to $R-cF=(R-bF)+(b-c)F$.
The prefactors in \eqref{odd:calibration-inequality} are bounded
when $F=F_d^a$ and $\varphi=\varphi_d^a$, by
\eqref{odd:detector-bound} and \eqref{odd:reference}.

The proved three-point formula \eqref{eq:three-input} gives
the exact continuum identity
\begin{equation}\label{odd:detector-ratio}
 \frac{\rho^y\langle\Eo(0)\Phi(\rho u)\Phi(v)\rangle}
      {\langle\Phi(0)\Phi(v)\rangle}
 =\CC\left|1-\frac{\rho u}{v}\right|^{y-2x},
 \qquad y-2x=\frac{25}{24}.
\end{equation}
For $v=2d$ and $\rho<cd$, its right side differs from $\CC$ by
$O(\rho/d)$ uniformly in $u$. It follows, with precisely the
mesh-first and then scalar-regulator limits specified above, that
\begin{equation}\label{odd:detector-error}
 \limsup_{\epsilon\downarrow0}\limsup_{a\downarrow0}
 \bigl|(R_{\rho,\epsilon,d}^a-\CC F_d^a)
                 (\varphi_d^a)\bigr|
 \le C d^{-x}\rho/d.
\end{equation}
Substitution in \eqref{eq:three-input} and the bounded first derivative of $|1-w|^{25/24}$ on $|w|\le1/4$ give the estimate. The coefficient $\CC$ is fixed by the disk-source normalization in Theorem~\ref{thm:scalarjoint}.

Apply \eqref{odd:calibration-inequality} at finite mesh, with
$R=R_{\rho,\epsilon,d}^a$, $F=F_d^a$, $c=\CC$, and $b$ the
mass coefficient in \eqref{odd:physical-projection}. Use
\eqref{odd:packet-norm}, \eqref{odd:physical-projection}, and
\eqref{odd:detector-error}, and then take the stated regulator limits.
Since $0<\gamma<x<1$, the error $\rho/d$ is absorbed into
$(\rho/d)^\gamma$. This proves
\begin{equation}\label{odd:leading-conclusion}
 \|\rho^y\Eo(z)\Phi(z+\rho u)-\CC\Phi(z)\|_{d,*}
 \le C_\gamma d^{-x}(\rho/d)^\gamma,
 \qquad |u|=1,
\end{equation}
which is \eqref{eq:leading-input} and completes the proof of
Theorem~\ref{thm:leading-fusion}.

Every mesh-dependent test of norm at most one is included in
\eqref{odd:leading-conclusion}. Separated finite spectator words are
included after their local root normalizations and source-row bounds
are extracted as in Theorem~\ref{thm:scalarjoint}. Constants may
depend on that fixed word and its separation geometry. Section~\ref{nf:sec:fusion} uses the null identity to extract the
subleading coefficient.

\section{Identification of the six-tip signed response}\label{six:section}

With three open boundary arcs, closing a small disk can separate the
arcs in several ways. The five possible partitions record these changes
simultaneously.

We work in a simply connected domain with six cyclically ordered
alternating boundary tips.  The three open arcs are denoted by
$A=(12)$, $B=(34)$ and $C=(56)$.  The response $R_D(z)$ retains their
complete open-cluster partition, with coordinates indexed by
\begin{equation}\label{six:states}
 s_0=A|B|C,\qquad s_1=A|BC,\qquad s_3=AC|B,
 \qquad s_5=AB|C,\qquad s_*=ABC.
\end{equation}
Thus $R_D(z)$ is a signed row on five states and has total mass zero.
The source is the disk-deletion scalar $\Eo$, with dimension $y=5/4$.
All mesh limits in this section precede the removal of source regulators.
An exterior completion may retain arbitrarily many additional labels;
it acts on this row only after the five-state response has been computed.
The disk prescription and common-cut interpretation are those of Sections~\ref{sec:inputs} and~\ref{sec:scalar-construction}. Finite planar partition algebra gives the five-state description.

\subsection{Finite-tip covariance and stopped exploration}
\label{six:sec:transport}

An exploration reveals the outside of the experiment while leaving its
small central disk untouched.  The response in the remaining domain is
therefore a conditional expectation of the original response.  We first
justify this statement through the mesh and source limits; it will then
give the differential equations.

We use marked Carath\'eodory convergence in the following precise sense.
For a simply connected source domain $U$ containing $z$, normalize
$f_U:U\to\DD$ by $f_U(z)=0$ and $f_U'(z)>0$.  The inverse maps converge
locally uniformly in $\DD$, and the images of the finitely many labeled
boundary prime ends converge in their cyclic order.  A compact
class below has a common interior disk $B_d(z)$, a common upper bound on
the diameter, and a positive lower bound on the circular separations of
its marked images.  The source is translated to a fixed reference point
when comparing these maps.  These are the disk-coordinate conventions
of \cite[Sections~7.1--7.2 and Lemma~8.3]{StressPaper}.
Harmonic measure of a boundary arc from an interior point is its
Brownian exit probability; under the disk map normalized at that
point, it is the angular length of the image arc divided by $2\pi$
\cite[Section~8.3]{StressPaper}.

This compactness includes the normalized maps,
not just the Euclidean locations of the tips.  The inverse maps take
values in a fixed bounded disk, so they form a normal family.  Their
derivatives at zero are bounded below by the radius of the common
interior disk; thus every convergent subsequence has a nonconstant
univalent limit.  The marked images lie on the compact unit circle,
and their separation bound keeps their limiting prime ends distinct.
This proves sequential compactness in the stated topology.  Every
lattice domain used below is the simply connected source component of
an exploration, with the two banks of each slit retained separately.
Its unexplored colors have the unconditioned product law and its
boundary word is alternating.  It therefore belongs to the model
family verified in \cite[Lemma~7.3]{StressPaper}.  Together with the
map and mark convergence, these facts are precisely the checks in
\cite[Proposition~8.5, proof, Steps~1--3]{StressPaper} for applying
Theorem~7.2 there to remaining domains.

For positive holes, the compact classes also fix their number and use
common upper bounds on boundary lengths, positive analytic-chart and
tubular radii, chart derivatives bounded above and away from zero, and
positive lower bounds on their sizes and mutual separations. Their
boundaries converge in $C^2$ normal coordinates inside a common compact
interior set. These are the fixed-scale boundary bounds of
\cite[Section~12]{StressPaper}; they allow analytic Jordan holes,
including conformal images of the small convex source targets.

\begin{lemma}[Covariance for finite-tip partition responses]
\label{six:finite-covariance}
In a simply connected domain with any fixed finite alternating boundary
word, the bounded tests of the open boundary partition have conformally
invariant limits after any fixed finite family of separated analytic
Jordan holes has been forced closed at positive size. These limits are
continuous under marked Carath\'eodory convergence with the target
convergence and bounds stated above. On every compact class just
described, the mesh convergence is uniform and the scalar source limit
is uniform.  The resulting row satisfies
\begin{equation}\label{six:covariance}
 R_U(z)=|f'(z)|^{5/4}R_{f(U)}(f(z)),
\end{equation}
with all boundary labels transported by $f$, and
\begin{equation}\label{six:physical-bound}
 \|R_U(z)\|_{\var}
 \le C\,\operatorname{dist}(z,\partial U)^{-5/4}.
\end{equation}
The constant in the last bound is independent of the separations of the
boundary tips.
\end{lemma}

\begin{proof}
\emph{Boundary partitions and interior events.}
We first prove a joint convergence statement for the ordinary model,
with no closed interior targets.  Its boundary partition can be
recovered from finitely many ordinary crossing events.  For two open
boundary arcs $A_i,A_j$, let $E_{ij}^a$ require an open path between
them whose other cells are free interior cells; the path may not use
any other fixed boundary cell.  Regard all the other fixed boundary
arcs as closed when testing this event.  Thus $E_{ij}^a$ is a
four-mark crossing in the same underlying sample of free colors.
The original open-arc partition is the connected-component partition
of the finite graph with edges $\{i,j\}$ for which $E_{ij}^a$ occurs.
Indeed, an open path in the original model splits at its visits to
fixed open arcs into paths of this kind; conversely, paths for a
chain of graph edges concatenate through the fixed open arcs.

We claim that these finitely many edge indicators converge jointly
with any finite family of closed-circuit indicators in fixed smooth
annuli compactly contained in the domain.  This assertion also holds
along every marked Carath\'eodory convergent sequence of domains.
Only ordinary four-mark crossing convergence and positive-scale
interior events are needed.  The former follows from Cardy's formula
and \cite[Theorem~7.2 and Lemma~7.3]{StressPaper}; the latter use the
quad-crossing configuration of \cite[Section~1.3]{SS}.  Its fixed
quad and annular event limits are summarized in
\cite[Section~11.1]{StressPaper}, with the
precise joint-event input in \cite[Lemma~2.9 and Remarks~2.11--2.12]{GPS}.
We give the approximation linking these two inputs.

Consider one edge event along a sequence $U_n^{a_n}$, with
$a_n\downarrow0$.  Write $f_n:U_n^{a_n}\to\DD$ and $f:U\to\DD$
for the normalized maps.  In the limiting disk coordinate, its two
designated arcs are $(\alpha_1,\alpha_2)$ and
$(\alpha_3,\alpha_4)$, with the angles in cyclic order.  For small
$\epsilon>0$, put a shallow cap over each entire designated arc:
in polar coordinates its angular interval extends by $\epsilon$
beyond both endpoints and its radial interval is
$1-\epsilon\le r<1$.  The caps are disjoint; their inward boundaries
are piecewise analytic crosscuts.  Denote by $V_\epsilon$ the disk
with these two caps removed.  Its two crosscuts are the designated
sides of a four-mark quad.  The word \emph{quad} has the meaning of
\cite[Section~1.3]{SS}.  Its crossing probability $p_\epsilon^+$
satisfies
\[
 p_\epsilon^+\longrightarrow p\qquad(\epsilon\downarrow0),
\]
where $p$ is Cardy's probability for the original four disk marks:
the boundaries and the four corners of $V_\epsilon$ approach those
of the original marked disk.

Transport the caps by $f_n^{-1}$ and cut them off on the lattice.
Write $H_{1,n},H_{2,n}$ for the two filled sets of removed cells;
the filling convention and its convergence are specified below.
Let $E_n^+$ be the crossing between their two crosscuts in the
component containing the reference point.  For this auxiliary test,
the boundary faces on the two crosscuts are open and every other
fixed boundary face is closed.  Every cell still free in this
four-tip domain keeps its color from the original sample.  Thus the
original crossing and $E_n^+$ are defined on one probability space.

We verify the cell approximation and the four new marked coordinates. The
largest diameter in disk coordinates of a lattice cell whose
interior lies in the domain tends to zero, uniformly for the bounded
domains with a protected
reference disk used here.  For cells at distance at least
$\sqrt{a_n}$ from the boundary, Cauchy's estimate for the bounded
analytic function $f_n$ gives image diameter $O(\sqrt{a_n})$.
For a cell closer to the boundary, choose $p_n\in\partial U_n^{a_n}$
within $2\sqrt{a_n}$ of it and a fixed $R_0$ smaller than a quarter
of the protected disk radius.  The reference point lies outside
$B(p_n,R_0)$.  With $L_n(t)$ the total length of the images of the
arcs $U_n^{a_n}\cap\partial B(p_n,t)$, the conformal area formula
and Cauchy--Schwarz give
\[
 \int_{C\sqrt{a_n}}^{R_0} L_n(t)^2\,\frac{dt}{t}
 \le 2\pi\int_{U_n^{a_n}}|f_n'(w)|^2\,dA(w)=2\pi^2.
\]
There is therefore a regular circle with total image length
$O(|\log a_n|^{-1/2})$.  Its intersections with the simply connected
lattice domain are crosscuts: a whole circle would enclose the
exterior point $p_n$.  In the prime-end disk, with slit banks counted
separately, their complementary components form a tree.  The cell
interior is connected and disjoint from the circle, so it lies in
one such component; the reference point lies in another.  An edge
of the unique tree path between them is a crosscut separating the
whole cell from the reference point.  A disk crosscut of
length $\ell<1$ cuts off, on the side away from $0$, a component of
diameter at most $2\ell$.  This proves the claimed vanishing cell
size.  This is also the length--area argument of
\cite[Appendix~C, Lemma~C.1, proof, part~(d)]{StressPaper}.

For each $H_{k,n}$, take the cells meeting its transported cap,
follow their frontier facing the reference point, and fill the
pockets on the cap side of that frontier.  In disk coordinates the
filled set lies between arbitrarily small inward and outward
perturbations of the corresponding fixed cap, by the cell-size
estimate.  Indeed, the complement of an outward perturbation is
connected to the reference point, so the pockets being filled lie
inside that perturbation as well.  The two neighborhoods stay
disjoint and contain the entire corresponding designated boundary
arcs, with an angular buffer.  Their frontiers are the two
crosscuts of the reference component.  A component cut off on the
other side of either frontier is incident only to that cap; hence
every path in the complement joining the two frontiers lies in the
reference component.  One-cell choices of the crosscuts or incoming
marked edges change only the width of the vanishing neighborhoods.
Keep the two new boundary sides in their cyclic order, with the
boundary-face convention of \cite[Section~8.1]{StressPaper}.

These same inner and outer crosscut bounds give kernel convergence
to $f^{-1}(V_\epsilon)$.  They also give marked convergence.  In
disk coordinates, choose an anchor on the unchanged unit-circle
side adjacent to a corner, at distance $\rho$ from that corner.
A neighborhood of this anchor is untouched by the cap cuts for
all sufficiently fine meshes.  Let $g_n$ be the normalized map of the cap-cut domain in disk
coordinates onto $\DD$. Its inverse maps $\DD$ into $\DD$ and fixes
$0$, so Schwarz's lemma gives $|g_n(\zeta)|\ge|\zeta|$ in that
domain. Across the unchanged unit-circle arc the reflected map is
$1/\overline{g_n(1/\bar\zeta)}$, bounded by $|\zeta|$ on the
outside. Together with $|g_n|\le1$ on the inside, this supplies a
normal family across the arc. Kernel convergence therefore extends
to the anchor.  The connected ordered boundary interval
from the anchor to the new marked corner stays in a disk of radius
$C\rho$ about the limiting corner, by the cap bounds and the
vanishing image-cell size.  Its harmonic measure from the reference
point is $O(1/|\log\rho|)$, by comparison with the logarithmic
annular harmonic function.  Its image is therefore a circle arc
of vanishing angular length.  First taking the mesh limit and then
$\rho\downarrow0$ identifies each of the four marked corner
coordinates.  This argument uses the connected arc on its specified
side.  It takes place entirely in disk coordinates, without using
Euclidean landing points of the original prime ends.  Cardy's
marked-domain limit applies, and gives
$\Prob(E_n^+)\to p_\epsilon^+$.

There is a fixed interior quad with the same Cardy probability as
the original domain; see Figure~\ref{fig:boundary-interior-caps}. Take
\[
 Q_\epsilon=f^{-1}\bigl((1-\epsilon/2)\DD\bigr),
 \qquad\hbox{with marks }
 f^{-1}\bigl((1-\epsilon/2)e^{i\alpha_k}\bigr),\quad 1\le k\le4.
\]
Its boundary is analytic and its closure lies in $U$.  Its two
designated sides lie strictly inside the two limiting caps.  Local
uniform convergence of $f_n$ implies that, for all large $n$, this
fixed quad lies in $U_n^{a_n}$ and its designated sides lie inside
$H_{1,n}$ and $H_{2,n}$, respectively.  Let $F_\epsilon^{a_n}$ be
its usual quad-crossing event: the crossing path uses sampled open
cells throughout, including at its two endpoints.  The positive
buffers put the endpoint cells inside the respective removed
sets, regardless of the one-cell convention used to approximate
the analytic sides.  Scaling the concentric disk to $\DD$
preserves the four angles, so $\Prob(F_\epsilon^{a_n})\to p$.

Both event inclusions follow by the same pathwise restriction.
On either $E_{ij}^{a_n}$ or $F_\epsilon^{a_n}$, orient a crossing
$\gamma=(c_0,\ldots,c_\ell)$ from the first designated side to the
second.  Its first cell belongs to $H_{1,n}$ and its last to
$H_{2,n}$.  Let $j_2$ be its first index in $H_{2,n}$ and $j_1$
its last index in $H_{1,n}$ before $j_2$.  Then
\[
 (c_{j_1+1},\ldots,c_{j_2-1})
\]
is a path outside both removed sets, adjacent to the first crosscut
at one end and to the second at the other.  It lies in the reference
component by the preceding geometric construction.  Each of its
cells was sampled open and keeps that color if it remains free in
the auxiliary domain.  Cells on either new crosscut are open by the
auxiliary boundary condition.  The path uses no old fixed boundary
cell outside the two caps: this is part of the definition of
$E_{ij}^{a_n}$, while the quad defining $F_\epsilon^{a_n}$ is
compactly contained in the original domain.  Thus closing the other
boundary faces removes none of the cells of this subpath.
The separation of the two caps makes the subpath nonempty for all
large $n$.  Attaching its endpoint cells to the two open boundary
sides proves, for every color configuration,
\[
 E_{ij}^{a_n}\subseteq E_n^+,
 \qquad F_\epsilon^{a_n}\subseteq E_n^+.
\]
Consequently,
\begin{equation}\label{six:boundary-interior-squeeze}
 \begin{aligned}
 \Prob(E_{ij}^{a_n}\mathbin\triangle F_\epsilon^{a_n})
 &\le 2\Prob(E_n^+)-\Prob(E_{ij}^{a_n})
                   -\Prob(F_\epsilon^{a_n}),\\
 \limsup_{n\to\infty}
 \Prob(E_{ij}^{a_n}\mathbin\triangle F_\epsilon^{a_n})
 &\le 2(p_\epsilon^+-p)\longrightarrow0.
 \end{aligned}
\end{equation}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.05]
  \def\R{2.35}
  \def\Rc{1.88}
  \def\Rq{2.115}
  \fill[black!8]
    (-50:\R) arc[start angle=-50,end angle=50,radius=\R]
    -- (50:\Rc) arc[start angle=50,end angle=-50,radius=\Rc]
    -- cycle;
  \fill[black!8]
    (130:\R) arc[start angle=130,end angle=230,radius=\R]
    -- (230:\Rc) arc[start angle=230,end angle=130,radius=\Rc]
    -- cycle;
  \draw[thin] (0,0) circle[radius=\R];
  \draw[dashed,black!65] (0,0) circle[radius=\Rq];
  \draw[very thick]
    (-40:\R) arc[start angle=-40,end angle=40,radius=\R];
  \draw[very thick]
    (140:\R) arc[start angle=140,end angle=220,radius=\R];
  \draw[very thick,blue!55!black]
    (-40:\Rq) arc[start angle=-40,end angle=40,radius=\Rq];
  \draw[very thick,blue!55!black]
    (140:\Rq) arc[start angle=140,end angle=220,radius=\Rq];
  \draw[thick,red!70!black]
    (-50:\R) -- (-50:\Rc)
    arc[start angle=-50,end angle=50,radius=\Rc] -- (50:\R);
  \draw[thick,red!70!black]
    (130:\R) -- (130:\Rc)
    arc[start angle=130,end angle=230,radius=\Rc] -- (230:\R);
  \foreach \a in {-40,40,140,220} {
    \fill (\a:\R) circle[radius=0.035];
    \fill[blue!55!black] (\a:\Rq) circle[radius=0.035];
  }
  \fill (0,0) circle[radius=0.025];
  \node[below] at (0,0) {$0$};
  \node at (0,0.75) {$V_\epsilon$};
  \node[right] at (0:\R) {$A_i$};
  \node[left] at (180:\R) {$A_j$};
  \node[above] at (90:\R) {$\partial\DD$};
  \node[below,fill=white,inner sep=1pt] at (90:\Rq) {\small inner circle};
  \node[red!70!black] at (0.95,-0.35) {\small crosscut};
  \draw[red!70!black,thin] (1.45,-0.28) -- (-6:\Rc);
\end{tikzpicture}
\caption{The two caps and the common upper crossing event in disk
coordinates.  The designated sides of the inner circle lie strictly
inside the shaded caps.  A crossing between the original arcs, or
between the inner designated sides, contains a segment joining the
two cap crosscuts through $V_\epsilon$.  This gives the common upper
event $E^+$.  Radial scaling preserves the four marked angles, so
the inner quad has the original Cardy probability $p$.}
\label{fig:boundary-interior-caps}
\end{figure}

The finitely many fixed interior quad events
$F_\epsilon^{a_n}$ converge jointly with the fixed annular circuit
events.  They are all events of the same unmodified interior color
sample, which can be taken from full-plane percolation.  The
quad-crossing convergence and the annular indicator convergence in
\cite[Section~11.1]{StressPaper}, \cite[Corollary~5.2]{SS}, and
\cite[Lemma~2.9 and Remark~2.12]{GPS} apply in that common sample.
Apply \eqref{six:boundary-interior-squeeze} to every graph edge and
use a union bound.  First take the mesh limit at fixed
$\epsilon$, then let $\epsilon\downarrow0$.  The finite joint law
is Cauchy and its limit is unique.  This proves the claimed joint
convergence of the boundary partition and the interior circuit
events, including along moving marked domains.  Conformal covariance
follows as well: the interior quad and circuit laws are conformally
invariant, and the errors in
\eqref{six:boundary-interior-squeeze} depend only on the disk angles
and caps.

\emph{Closed targets from closed circuits.}
Let $K_1,\ldots,K_h$ be the fixed analytic targets.  Their normal
offsets and the common chart bounds are those of
\cite[Section~12]{StressPaper}.  Choose disjoint
analytic surrounding cuts at positive distance from them and from
the outer boundary.  For small $\delta>0$, require a closed circuit
in each annulus
\[
 \operatorname{int}(K_j^{+2\delta/3})
       \setminus K_j^{+\delta/3},
 \qquad 1\le j\le h,
\]
and denote the intersection by $C_\delta^a$.  At fixed $\delta$, the circuit
probability has a positive limit by RSW.  The joint convergence just
proved gives a limit for the ordinary boundary-partition law
conditioned on $C_\delta^a$.

The circuit exploration of \cite[Lemma~13.1]{StressPaper} applies
without change with the alternating outer boundary kept fixed.
Starting on the inner side of each collar, it selects an inner-facing
closed circuit and reveals no cell strictly outside it.  Conditional
on the successful transcripts, all cells outside the selected
circuits retain their independent fair colors and the original
outer boundary word.  Filling the selected circuits and their
interiors closed leaves the open boundary partition unchanged.
Each filled set $J_j^a$ lies between $K_j^a$ and
$(K_j^{+\delta})^a$.

For every fixed selected circuit collection, sample fresh fair
colors outside the filled sets and compare with the model having
the deterministic holes $K_j$.  On each surrounding cut,
\cite[Lemma~12.1]{StressPaper} bounds the probability of a difference
between the complete frontier records by $C\delta$, uniformly over
every intermediate cell set $J_j^a$.  If all records agree, the
same exterior sample gives the same boundary partition.  Summing
over the finitely many cuts and then averaging over the selected
circuits gives a comparison of the two partition laws.  Write
$\pi$ for the ordinary open boundary partition and
$\mu_{U;K_1,\ldots,K_h}^a$ for its row after the holes are forced
closed.  Then
\begin{equation}\label{six:circuit-hole-comparison}
 \limsup_{a\downarrow0}
 \left\|\mu_{U;K_1,\ldots,K_h}^a
      -\operatorname{Law}_U^a(\pi\mid C_\delta^a)\right\|_{\var}
 \le C\delta.
\end{equation}
The estimate is uniform over the exterior boundary
completion because that completion is a contraction.  In particular,
the constant has no factor $\Prob(C_\delta^a)^{-1}$: the comparison
was made for each circuit collection before averaging.

At fixed $\delta$ the conditional law has a limit; then
\eqref{six:circuit-hole-comparison} makes the family of such limits
Cauchy as $\delta\downarrow0$ and identifies the unique mesh limit
of $\mu_{U;K_1,\ldots,K_h}^a$.  The same construction along every
marked convergent sequence proves sequential convergence for the
lattice rows.  For moving targets, take the collars around their
limiting analytic boundaries.  For all large indices the moving
targets and the selected filled circuits lie between common inward
and outward offsets of width $O(\delta)$; \cite[Lemma~12.1]{StressPaper} gives the same
uniform comparison.  This uses their common positive chart,
tubular-radius, separation and size bounds.  Conformal images of
these collars lie between shrinking normal collars of the image
targets, so the joint conformal covariance of the unforced events
also proves conformal invariance of the forced-hole rows.

The uniformity follows from two continuity statements.
First, every deterministic sequence of lattice domains
and analytic targets converging in the stated marked topology has
rows converging to the row of the limiting geometry; this is the
sequential conclusion just proved.  Second, the continuum rows
are continuous in that geometry.  To prove the second assertion,
approximate the $n$th continuum domain and its targets by a mesh
smaller than $1/n$, with geometry error and row error smaller than
$1/n$.  The first assertion applied to this diagonal sequence gives
the second.  If convergence of the lattice rows were not uniform
on a compact geometric class, a sequence with variation error
bounded below would have a convergent subsequence.  Both its
lattice rows and its continuum rows converge to the same limiting
row by these two assertions, a contradiction.  The partition
space is finite, so coordinate convergence is convergence in
variation norm.  Composing with any exterior completion preserves
all these error bounds.

\emph{Removing the source disk.}
Place a round completion cut inside $B_d(z)$.  The scalar Cauchy estimate
of Theorem~\ref{thm:scalarrow}, followed by the contraction of exterior
completion, gives
\[
 \sup_U\|R_{U,r}(z)-R_U(z)\|_{\var}
 \le C_d r^{11/15}.
\]
Here $R_{U,r}$ is the fixed-radius mesh limit, and the supremum is over
the compact class.  Exterior completion preserves the same bound.
For a marked sequence $U_n\to U$, the fixed-radius responses are
continuous by the positive-hole assertion.  Consequently
\[
 \|R_{U_n}(z)-R_U(z)\|_{\var}
 \le 2C_d r^{11/15}
      +\|R_{U_n,r}(z)-R_{U,r}(z)\|_{\var}.
\]
First let $n\to\infty$ at fixed $r$, and then let $r\downarrow0$.
This proves continuity of the scalar row and shows why the common
Cauchy estimate makes the source limit uniform.  The norm of the row
on the round cut is $Cd^{-5/4}$.  Completion has norm at most one, so
choosing $d$ to be a fixed fraction of
$\operatorname{dist}(z,\partial U)$ proves
\eqref{six:physical-bound}, with a constant independent of the tip gaps.

\emph{The conformal factor.}
For a conformal map regular near $z$, the image of $B_r(z)$ differs
from $B_{|f'(z)|r}(f(z))$ by normal displacement $O(r^2)$.  On a fixed
separated completion cut, the strip estimate gives
\begin{equation}\label{six:affine-error}
 C r^{-5/4}\alpha_4(Cr,d)r=o(1).
\end{equation}
Indeed, the bound $\alpha_4(Cr,d)\le C_{p,d}r^p$ is sufficient for
any $1/4<p<5/4$.  On compact classes the constants in the Taylor and
strip estimates are uniform, by local uniform convergence of the maps
and their derivatives.  The radius normalization supplies
$|f'(z)|^{5/4}$, and the uniform Cauchy estimate removes the regulators.
This proves \eqref{six:covariance}.
\end{proof}

An ordinary exploration can be stopped as it approaches a protected
source by using a slightly displaced target boundary.  The displacement
can be chosen before sampling the curve.

\begin{lemma}[Regular offsets for first contact]\label{six:regular-offsets}
Fix finitely many separated analytic targets in a compact interior
region and a finite tuple of ordinary exploration curves.  For
Lebesgue-almost every sufficiently small vector of normal offsets,
the first-contact time, contacted target, and stopped prefix of each
curve are almost surely continuous under uniform convergence of
parametrized curve representatives.  The same assertion holds along
a marked convergent sequence of domains and targets after transport
to disk coordinates.  The offsets may be chosen deterministically
for the law of the limiting ordinary tuple.
\end{lemma}

\begin{proof}
For one target, let $\rho$ be signed distance from its boundary,
negative inside.  For small $s$, its normal offset is
$K^{(s)}=\{\rho\le s\}$.  Truncate $\rho$ to constants outside a
fixed normal neighborhood.  After mapping the domain to the disk,
use this transported defining function, so that its sublevel sets
are the images of the same targets.  Parametrize one curve
continuously on $[0,1]$ and define
\[
 \tau_s=\inf\bigl(\{t\in[0,1]:\rho(\gamma(t))\le s\}\cup\{2\}\bigr),
 \qquad
 \tau_s^{<}=\inf\bigl(\{t\in[0,1]:\rho(\gamma(t))<s\}\cup\{2\}\bigr).
\]
The value $2$ records avoidance.  These are respectively the first
weak and strict entrance times.  Continuity and compactness give
\[
 \lim_{\epsilon\downarrow0}\tau_{s+\epsilon}=\tau_s,
 \qquad
 \lim_{\epsilon\downarrow0}\tau_{s-\epsilon}=\tau_s^{<}.
\]
For the first equality, a limit of entrance points into the larger
targets belongs to $K^{(s)}$; if the curve avoids this target, its
minimum value of $\rho$ is strictly larger than $s$.  For the second,
every strict entrance point belongs to a sufficiently small inward
offset, and an entrance into an inward offset is a strict entrance
into $K^{(s)}$.

If $s<t$, an entrance into $\{\rho\le s\}$ is a strict entrance
into $\{\rho<t\}$, so $\tau_t^{<}\le\tau_s$. The nonempty intervals
$(\tau_s,\tau_s^{<})$ are therefore disjoint for distinct levels.
Each contains a rational number, so there are at most countably
many exceptional levels with
$\tau_s<\tau_s^{<}$.  In particular, the minimum of
$\rho\circ\gamma$ is exceptional: weak contact occurs there and
strict contact never occurs. These entrance times are jointly
measurable in the path and the level. For $0\le t\le1$,
$\{\tau_s\le t\}$ is the event
$\{\min_{0\le u\le t}\rho(\gamma(u))\le s\}$, and this minimum is
a continuous path functional. Strict entrance is tested by a
countable union over rational curve times. Fubini's theorem therefore
gives a full Lebesgue-measure set of deterministic $s$ for which
$\tau_s=\tau_s^{<}$ almost surely.  Intersect these full-measure
sets over the finitely many curve--target pairs.  This gives
arbitrarily small inward and outward regular offset vectors without
conditioning on a realized curve.

Choose representatives with $\gamma_n\to\gamma$ uniformly.  If the
domains or targets vary, their transported truncated defining
functions converge uniformly as well: the nonconstant parts lie
in a common compact interior set, where the normalized maps and
their inverses converge uniformly.  Choose $\epsilon_n\downarrow0$ with
\[
 \epsilon_n\ge
 \|\rho_n\circ\gamma_n-\rho\circ\gamma\|_\infty,
\]
enlarged to absorb the cell-contact error in the normal coordinate
when a lattice query defines contact.  The
sublevel-set inclusions give
\begin{equation}\label{six:contact-sandwich}
 \tau_{s+\epsilon_n}(\gamma)
 \le \tau_s(\gamma_n;\rho_n)
 \le \tau_{s-\epsilon_n}(\gamma).
\end{equation}
At a regular offset, both bounds converge to $\tau_s$.  If contact
occurs, uniform continuity of $\gamma$ gives convergence of its
location and its stopped prefix.  If contact does not occur, the
regularity of $s$ excludes equality with the path minimum; hence
there is a positive gap and avoidance is eventually unchanged.
Disjoint targets cannot first be reached at the same time by one
continuous curve.  The contacted target is therefore stable, too.
The contacted target and stopped-prefix conclusions are invariant
under increasing reparametrization and therefore hold in the curve
metric used in \cite[Theorem~7.2]{StressPaper}; entrance-time
convergence uses the chosen converging representatives.  The
conclusions also hold after taking the minimum with a continuous
local stopping rule.  For a moving
sequence, select the offsets for its limiting ordinary law and
keep them fixed along that sequence.
\end{proof}

We now make the exploration limit, including its residual response,
explicit.  Map the source to $0$ in $\DD$ and explore from tip $i$.
The radial Loewner maps $g_t$ are normalized by
$g_t(0)=0$ and $g_t'(0)=e^t$; this equality defines the radial time.
Write $e^{i\theta_j(t)}$ for the images of the surviving marked prime
ends, with $e^{i\theta_i(t)}$ the driving point.  A compact stopping rule
below is a bounded continuous modification of the exit from a local
neighborhood of the starting tip, as defined in
\cite[Section~2.1.5 and Appendix~B]{Karrila} and used in
\cite[Theorem~7.2, hypothesis (K4)]{StressPaper}.  Such a neighborhood
contains a neighborhood of that tip, avoids the other marks and a
fixed source disk, and has simply connected complement in $\DD$.
We restrict to stopped intervals on which the normalized marked
images remain in a compact separated configuration.  This is the
localization used in the driving convergence theorem, so the joint
limit below concerns precisely its admissible stopping rules. First contact with a regular offset of a protected target may be included using Lemma~\ref{six:regular-offsets}, while the same marked separation and time bounds are imposed.

\begin{lemma}[Joint stopped exploration and response limit]
\label{six:joint-stopped}
Fix a compact stopping rule and finitely many times in its bounded time
interval.  The lattice exploration, its normalized remaining domains,
and the conditional disk-deletion responses at these times converge
jointly as the mesh tends to zero at fixed disk radius.  The exploration
limit is radial SLE$_6$ up to that rule, with
\begin{equation}\label{six:local-sde}
 d\theta_i=\sqrt6\,dB_t,\qquad
 d\theta_j=\cot\frac{\theta_j-\theta_i}{2}\,dt\quad(j\ne i).
\end{equation}
The source radius may then tend to zero, uniformly over these stopped
domains.  In that second limit the conditional response becomes
\[
 e^{yt}R_{\DD}(0;\theta(t)),\qquad y=5/4,
\]
on the original boundary-partition coordinates.  This stopped process
is a bounded martingale.  The joint convergence also holds with any
bounded continuous function of the exploration up to an earlier time.
\end{lemma}

\begin{proof}
\emph{The exploration law and the remaining domain.}
The local driving convergence in
\cite[Theorem~7.2, hypothesis (K4), and Lemma~7.3]{StressPaper} is for
the unconditioned alternating-boundary law.  Its local multiple-SLE
partition function is $1$, and its half-plane driver has drift zero.
Schramm--Wilson's coordinate-change theorem
\cite[Theorem~3]{SWilson} changes the additional force coefficient to
$\kappa-6$ on passing between chordal and radial coordinates.  At
$\kappa=6$ this coefficient vanishes.  The radial driver is therefore
$\sqrt6 B_t$, and the radial Loewner equation at each other boundary
mark gives the second equation in \eqref{six:local-sde}.

On the stopped interval, convergence of the driving functions is
uniform in time.  The Loewner equations then give local uniform
convergence of the normalized maps and their derivatives on the fixed
protected source disk; the images of the other marks converge before
their first collision.  The curve topology is the disk-coordinate
uniform topology modulo increasing reparametrizations from
\cite[Theorem~7.2]{StressPaper}.  These statements identify the joint
limit of the path, maps, and marked remaining domains.  If a local
boundary return swallows a component without the source and without
another active mark, its colors and connections are simply retained in
the exterior completion.  Up to the stated stopping rule the component
containing the source still has the same six labeled active tips.

\emph{The conditional response kernel.}
At mesh $a$ and fixed source radius $r$, write $\mathcal F_t^a$ for the
revealed colors and let $\pi$ be the partition of the original open
arcs.  Closing $B_r(0)$ changes no revealed color, since this disk is
protected.  Thus the exact conditional row is
\[
 M_t^{a,r}=r^{-5/4}\mathbb E\!\left[
 e_{\pi(\omega)}-e_{\pi(\omega^{B_r})}\mid\mathcal F_t^a\right].
\]
It is the disk-response kernel in the remaining domain, followed by
the deterministic completion that restores the original arc labels.
The remaining colors have their product law conditional on the entire
transcript.  In particular, this kernel is evaluated without
conditioning on a future connection or on a final link
pattern.

The stopped marked domains lie in the compact classes of
Lemma~\ref{six:finite-covariance}: they contain the protected disk,
remain bounded, and their normalized marks remain separated.
For fixed $r$, that lemma provides both uniform mesh convergence of
the response kernel and continuity of its continuum value as a
function of the marked remaining domain.  Joint convergence of the
path, maps, and marks therefore implies joint convergence of the
conditional response and the path.  Indeed, subtract first the
continuum kernel evaluated at the lattice remaining domain; the
uniform mesh error tends to zero.  The continuum kernel at these
domains then converges by continuity and the joint domain limit.
This applies simultaneously at any finite set of stopped times, and
with any bounded continuous function of the earlier exploration.
Before a marked collision, each surviving open arc has its original
label, and a swallowed component contains no other active mark.
Its completion is therefore the same cyclic label-identification map
throughout this local exploration. This fixed linear map has norm at
most one and preserves the joint convergence.

\emph{The scalar limit and the martingale identity.}
The completion contraction and the Cauchy estimate give, uniformly on
the stopped interval, a source-radius error bounded by $C_dr^{11/15}$
after the mesh limit.  They also bound the limiting conditional rows
by $C_dd^{-5/4}$, independently of $r$ small enough.  The image of the
source circle under $g_t$ may be replaced by a round circle using
\eqref{six:affine-error}, uniformly in $t$.  Formula
\eqref{six:covariance} then identifies the limiting row as
$e^{yt}R_{\DD}(0;\theta(t))$.

For $s<t$ and a bounded continuous function $H$ of the exploration up
to time $s$, the finite-mesh conditional expectation gives
\[
 \mathbb E[H(M_t^{a,r}-M_s^{a,r})]=0.
\]
First take the mesh limit at fixed $r$, using the joint kernel
convergence.  Then take $r\downarrow0$, using the uniform bound and
the uniform Cauchy error.  The same identity holds for the displayed
limiting process.  Bounded continuous path functions generate the
stopped path sigma-field, so a monotone-class argument extends the
identity to every bounded past-measurable $H$.  This proves the
martingale assertion.  The identical argument applies to four tips.
\end{proof}

\subsection{The finite surgery quotient}\label{six:sec:quotient}

Let $e_s$ be the unit row at state $s$ and define six cap vectors by
\begin{equation}\label{six:cap-vectors}
\begin{aligned}
 v_1&=e_{s_1}-e_{s_0},&v_2&=e_{s_*}-e_{s_5},&
 v_3&=e_{s_3}-e_{s_0},\\
 v_4&=e_{s_*}-e_{s_1},&v_5&=e_{s_5}-e_{s_0},&
 v_6&=e_{s_*}-e_{s_3}.
\end{aligned}
\end{equation}
Let $e_i$ be the standard basis of $\mathbb R^6$. Write $Ve_i=v_i$ and let $M$ be the symmetric circulant matrix
\begin{equation}\label{six:M}
 (Mw)_i=w_{i-1}+w_i+w_{i+1},\qquad i\pmod6.
\end{equation}
Since $M$ is real symmetric, define $M^+$ to be its inverse on $(\ker M)^\perp$ and zero on $\ker M$; this is its Moore--Penrose pseudoinverse. After complexifying the maps, their kernels satisfy, with $\omega=e^{2\pi i/3}$,
\begin{equation}\label{six:kernels}
 \ker M=\ker V
 =\operatorname{span}_{\mathbb C}\{(\omega^i)_{i=1}^6,
                                  (\omega^{-i})_{i=1}^6\}.
\end{equation}
Indeed, $\operatorname{rank}V=4$ and
$v_1+v_4=v_2+v_5=v_3+v_6=e_{s_*}-e_{s_0}$.
Consequently the quotient $VW$ is determined by $MW$ even
when $W$ itself has a two-dimensional ambiguity. Figure~\ref{fig:six-tip-states} shows these partitions and the six cap vectors.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
 openarc/.style={blue!65!black,line width=2pt},
 stateconnection/.style={blue!65!black,line width=.9pt},
 transition/.style={->,black!70,line width=.7pt}]
 \begin{scope}[shift={(-4.7,-.1)}]
  \draw[gray!65,line width=1pt] (0,0) circle (1.25);
  \foreach \a in {30,150,270}{
   \draw[openarc] (\a:1.25) arc[start angle=\a,end angle=\a+60,radius=1.25];}
  \foreach \a/\j in {30/1,90/2,150/3,210/4,270/5,330/6}{
   \fill (\a:1.25) circle (.035);
   \node at (\a:1.5) {$\j$};}
  \node at (60:1.02) {$A$};
  \node at (180:1.02) {$B$};
  \node at (300:1.02) {$C$};
  \draw[orange!75!black,fill=orange!15] (0,0) circle (.14);
  \node[below=4pt] at (0,-.14) {$\Eo(z)$};
  \node at (0,3.1) {(a) Six tips and three open arcs};
 \end{scope}
 \begin{scope}[shift={(2.1,0)}]
  \node at (0,3.1) {(b) The five boundary partitions};
  \draw[transition] (-.65,1.95) -- (-2.06,.45)
       node[midway,above left,inner sep=1pt] {$v_1$};
  \draw[transition] (0,1.26) -- (0,.66)
       node[midway,right,inner sep=2pt] {$v_3$};
  \draw[transition] (.65,1.95) -- (2.06,.45)
       node[midway,above right,inner sep=1pt] {$v_5$};
  \draw[transition] (-2.06,-.56) -- (-.65,-2.15)
       node[midway,below left,inner sep=1pt] {$v_4$};
  \draw[transition] (0,-1.02) -- (0,-1.96)
       node[midway,right,inner sep=2pt] {$v_6$};
  \draw[transition] (2.06,-.56) -- (.65,-2.15)
       node[midway,below right,inner sep=1pt] {$v_2$};
  \def\stateglyph#1#2#3{%
   \begin{scope}[shift={(#1,#2)}]
    \fill[white] (0,0) circle (.62);
    \draw[gray!55] (0,0) circle (.52);
    \foreach \a in {60,180,300}{
     \draw[openarc] (\a-20:.52)
       arc[start angle=\a-20,end angle=\a+20,radius=.52];}
    \node[font=\scriptsize,fill=white,inner sep=.5pt] at (60:.72) {$A$};
    \node[font=\scriptsize,fill=white,inner sep=.5pt] at (180:.72) {$B$};
    \node[font=\scriptsize,fill=white,inner sep=.5pt] at (300:.72) {$C$};
    #3
   \end{scope}}
  \stateglyph{0}{2.25}{}
  \node[fill=white,inner sep=1pt] at (0,1.34) {$s_0=A|B|C$};
  \stateglyph{-2.5}{0}{\draw[stateconnection] (180:.48)--(300:.48);}
  \node[fill=white,inner sep=1pt] at (-2.5,-.9) {$s_1=A|BC$};
  \stateglyph{0}{0}{\draw[stateconnection] (60:.48)--(300:.48);}
  \node[fill=white,inner sep=1pt] at (0,-.9) {$s_3=AC|B$};
  \stateglyph{2.5}{0}{\draw[stateconnection] (60:.48)--(180:.48);}
  \node[fill=white,inner sep=1pt] at (2.5,-.9) {$s_5=AB|C$};
  \stateglyph{0}{-2.65}{
    \draw[stateconnection] (60:.48)--(0,0)--(180:.48);
    \draw[stateconnection] (0,0)--(300:.48);}
  \node[fill=white,inner sep=1pt] at (0,-3.55) {$s_*=ABC$};
 \end{scope}
\end{tikzpicture}
\caption{The six-tip partition and cap vectors. Thick boundary arcs are
open. Interior blue segments indicate which of the three arcs belong
to the same open component; the drawings represent partitions, rather
than particular cluster geometries. An arrow points from the negative
to the positive state in the corresponding vector $v_i$ of
\eqref{six:cap-vectors}. Closing the source follows the reverse
transition, consistently with the unforced-minus-closed response.
The three paths from $s_0$ to $s_*$ give
$v_1+v_4=v_3+v_6=v_5+v_2$.}
\label{fig:six-tip-states}
\end{figure}

\subsection{Screening integrals and their differential identities}

For $x_1<\cdots<x_6$ in the upper half-plane boundary, write $b=\bar z$. Euler's beta function is denoted by $B$ \cite[5.12.1]{DLMF}. Set
\begin{align}
 F_0(\mathbf x;z,b)
 &=(-i(z-b))^{3/4}
   \prod_{j<k}(x_k-x_j)^{1/3}
   \prod_j[(z-x_j)(b-x_j)]^{-1/2},\label{six:F0}\\
 K_i(\mathbf x;z)
 &=\frac{F_0(\mathbf x;z,\bar z)}{B(1/3,1/3)}
   \int_{x_i}^{x_{i+1}} |z-u|^2
                \prod_{j=1}^6|x_j-u|^{-2/3}\,du,
       \qquad 1\le i\le5.\label{six:Khalf}
\end{align}
The branch of $F_0$ is positive when $b=\bar z$ and the boundary tips are real and ordered.  For $K_6$
use the sum of the integrals over $(x_6,\infty)$ and $(-\infty,x_1)$.
The integrand is $O(u^{-2})$ at infinity.  With the source at the center
of the disk, these functions become
\begin{equation}\label{six:Kdisk}
 K_i(\theta)=\frac{\Delta(\theta)^{1/3}}{B(1/3,1/3)}
      \int_{I_i}\prod_{j=1}^6 d(t,\theta_j)^{-2/3}\,dt,
 \qquad
 d(s,t)=|e^{is}-e^{it}|,\quad
 \Delta=\prod_{j<k}d(\theta_j,\theta_k),
\end{equation}
where $I_i=(\theta_i,\theta_{i+1})$ and
$\theta_7=\theta_1+2\pi$.  The measure in \eqref{six:Kdisk} is the ordinary angle measure $dt$.  For example, at $z=i$ the substitution
$x=-\cot(\theta/2)$ gives
\begin{equation}\label{six:normalization}
 K_{\mathbb H}(i;\mathbf x)=2^{-5/4}K_{\mathbb D}(0;\theta),
\end{equation}
in agreement with the derivative modulus $1/2$ of
$(\zeta-i)/(\zeta+i)$ at $i$.
The half-plane integral $K_i$ in \eqref{six:Khalf} is precisely
$L\mathcal K_{i+1}$ of \cite[(53), (55)]{FKZ} at $\kappa=6$, with
cyclic indices and all normalization factors included.
Their prefactor $L$ becomes $F_0$, and \eqref{six:Kdisk} is the
conformal transport of this product to the disk.

\begin{lemma}[Algebraic differential identities]\label{six:identities}
Define
\[
 g(u)=F_0(z-u)(b-u)\prod_j(x_j-u)^{-2/3},
\]
and treat $z,b$ as independent variables for differentiation.
The operator $\mathcal N_z$ below is the differential realization of
\eqref{nf:eq:N}; Proposition~\ref{prop:physical-null} derives this
realization from the boundary Ward identity. Here $\mathcal N_b$ is
obtained by interchanging $z$ and $b$, before setting $b=\bar z$.
Then
\begin{align}
 \mathcal B_i g&=-\partial_u\!\left(\frac{2g}{u-x_i}\right),
                                                    \label{six:Bexact}\\
 \mathcal N_z g&=-\partial_u\!\left(\frac{g}{z-u}\right),
                                                    \label{six:Nexact}
\end{align}
where
\begin{align}
 \mathcal B_i={}&3\partial_{x_i}^2+
 \sum_{j\ne i}\frac{2}{x_j-x_i}\partial_{x_j}
 +\frac{2}{z-x_i}\partial_z-\frac{5/4}{(z-x_i)^2}
 +\frac{2}{b-x_i}\partial_b-\frac{5/4}{(b-x_i)^2},
                                                    \label{six:Bop}\\
 \mathcal N_z={}&
 \sum_j\frac{1}{z-x_j}\partial_{x_j}
 +\frac{5/8}{(z-b)^2}+\frac{1}{z-b}\partial_b
 -\frac23\partial_z^2.                              \label{six:Nop}
\end{align}
In particular,
\begin{equation}\label{six:Kpdes}
 \mathcal B_iK_j=0,\qquad
 \mathcal N_zK_j=\mathcal N_bK_j=0
 \quad(1\le i,j\le6).
\end{equation}
\end{lemma}

\begin{proof}
Put $\ell=\log g$.  The derivatives needed for
\eqref{six:Bexact}--\eqref{six:Nexact} are
\begin{align*}
 \ell_z&=\frac{3}{4(z-b)}-\frac12\sum_j\frac1{z-x_j}
                       +\frac1{z-u},\\
 \ell_b&=-\frac{3}{4(z-b)}-\frac12\sum_j\frac1{b-x_j}
                       +\frac1{b-u},\\
 \ell_{x_i}&=\frac13\sum_{j\ne i}\frac1{x_i-x_j}
             +\frac1{2(z-x_i)}+\frac1{2(b-x_i)}
             -\frac2{3(x_i-u)},\\
 \ell_u&=-\frac1{z-u}-\frac1{b-u}
                       +\frac23\sum_j\frac1{x_j-u}.
\end{align*}
Substitute $g_{vv}/g=\ell_{vv}+\ell_v^2$ in the two operators.
Pairing the terms with denominators $x_i-x_j$ cancels their
two-index sums.  The remaining expressions are respectively
$-2\ell_u/(u-x_i)+2/(u-x_i)^2$ and
$-\ell_u/(z-u)-1/(z-u)^2$, which prove the identities.

Integrate on a boundary Pochhammer cycle around the two endpoints of
the selected interval.  Both endpoint exponents are $-2/3$, so the
monodromy reduction factor is nonzero.  Since $-2/3>-1$, shrinking
the cycle gives a constant nonzero multiple of the real interval
integral.  The total monodromy of the cycle is one; the exact
derivatives in \eqref{six:Bexact}--\eqref{six:Nexact} therefore
integrate to zero.  On compact parameter sets one may keep a common
cycle away from all singularities, which also justifies
differentiation.  The same argument on the real projective line
handles the interval through infinity.  Interchanging $z$ and $b$
gives the conjugate identity.
\end{proof}
The boundary BPZ system is the Coulomb-gas system of \cite{FKZ}; the
calculation above also gives the required bulk identities.

There is also an elementary range relation.  On the upper half-plane
in the screening variable, choose $\arg(x_j-u)\in(-\pi,0)$ and consider
\[
 g_+(u)=(z-u)(\bar z-u)\prod_j(x_j-u)^{-2/3}.
\]
Its boundary value on interval $I_i$ is $\omega^i$ times the positive
integrand in \eqref{six:Khalf}; both tails through infinity have phase
one.  It has no interior pole, and is $O(u^{-2})$ at infinity.
Closing the contour above the real line and then conjugating yields
\begin{equation}\label{six:range}
 \sum_i\omega^iK_i=\sum_i\omega^{-i}K_i=0,
 \qquad K_1+K_4=K_2+K_5=K_3+K_6.
\end{equation}
In particular $K\in\operatorname{ran}M$.  Define
\begin{equation}\label{six:candidate}
 R_{\mathrm{an}}=VM^+K,
\end{equation}
where $M^+$ is the Moore--Penrose inverse.  Its first circulant row is
\[
 (1/18,\ 11/36,\ -7/36,\ 1/18,\ -7/36,\ 11/36).
\]
If
$S_o=K_1+K_3+K_5$ and $S_e=K_2+K_4+K_6$, then
\begin{equation}\label{six:coordinates}
\begin{aligned}
 R_{\mathrm{an}}(s_0)&=(S_o-2S_e)/3,&
 R_{\mathrm{an}}(s_*)&=(2S_o-S_e)/3,\\
 R_{\mathrm{an}}(s_1)&=(K_2+K_6-K_3-K_5)/2,\\
 R_{\mathrm{an}}(s_3)&=(K_2+K_4-K_1-K_5)/2,\\
 R_{\mathrm{an}}(s_5)&=(K_4+K_6-K_1-K_3)/2.
\end{aligned}
\end{equation}
\begin{remark}[The percolation value of the loop parameter]
The loop parameter of \cite[(9)]{FKZ} is
$n=-2\cos(4\pi/\kappa)$, hence $n=1$ at $\kappa=6$.
Their adjacent-triple relation (56), with its five cyclic translates,
is $MW=K$ in our indexing. Their solved formula (57) divides by
$(n^2-4)(n^2-1)$, which vanishes at $n=1$. We do not use (57).
The relation $K\in\Ran M$ in \eqref{six:range} gives a solution,
and any two solutions $W,W'\in\mathbb R^6$ satisfy
\[
 W-W'\in\ker M=\ker V,\qquad VW=VW'.
\]
Thus the signed partition row is uniquely determined even though its
six coefficients have a two-dimensional ambiguity. Choosing $W=M^+K$
gives \eqref{six:candidate}.
\end{remark}

\subsection{A uniform estimate and the collision boundary data}
\label{six:sec:cascade}

When two neighboring tips meet, the short boundary arc between them
disappears.  The remaining experiment has four tips.  For the uniqueness
argument we need this reduction uniformly as the other tips move in a
separated configuration, including the probability that the small arc
continues to influence the interior.

\begin{lemma}[Uniform angular estimate]\label{six:uniform}
There is a numerical constant $C$ such that
\begin{equation}\label{six:uniform-K}
 \sum_{i=1}^6K_i(\theta)\le C
\end{equation}
uniformly over all strictly ordered circular configurations.
\end{lemma}

\begin{proof}
The sum is a single integral over the full circle.  At an integration
point $t$, choose the two nearest marks $i,j$, and order the remaining
distances as $r_3\le r_4\le r_5\le r_6$.  The triangle inequality
bounds each distance to a later mark by twice that mark's distance
from $t$.  Retaining the distance between $i,j$ gives
\[
 \Delta^{1/3}\le C\,d(\theta_i,\theta_j)^{1/3}
                  \prod_{m=3}^6r_m^{(m-1)/3}.
\]
After multiplication by the screening factors, the integrand is at most
\[
 C\,d(\theta_i,\theta_j)^{1/3}
 d(t,\theta_i)^{-2/3}d(t,\theta_j)^{-2/3}
 r_3^0r_4^{1/3}r_5^{2/3}r_6.
\]
The last four factors are bounded, since every chord distance is at
most $2$.  If $\ell=d(a,b)$, integrate
$d(t,a)^{-2/3}d(t,b)^{-2/3}$ first in neighborhoods of size comparable
to $\ell$ around the two marks.  Rescaling these neighborhoods gives
$C\ell^{-1/3}$.  On a remaining dyadic shell of radius $2^k\ell$,
both factors are bounded by $C(2^k\ell)^{-2/3}$ and the shell has
length at most $C2^k\ell$.  Summing gives
\[
 \int_0^{2\pi}d(t,a)^{-2/3}d(t,b)^{-2/3}\,dt
 \le C\ell^{-1/3}.
\]
The factor $d(\theta_i,\theta_j)^{1/3}$ cancels this power.  Partition
the integration circle according to its nearest pair and sum over the
fifteen possible pairs to obtain \eqref{six:uniform-K}.
\end{proof}

\begin{lemma}[Simple-pair cascade]\label{six:cascade}
Suppose that only the adjacent tips $i,i+1$ coalesce.  The common
limiting tip and the four remaining tips are assumed to range in a
compact set of distinct circular points.  Then
\begin{equation}\label{six:cascade-eq}
 K\longrightarrow Me_iG_4,\qquad
 R_{\mathrm{an}}\longrightarrow v_iG_4,\qquad
 R_{\DD}\longrightarrow c_Ev_iG_4,
\end{equation}
locally uniformly on that simple collision face.  Here $G_4$ is the
product of the six chord distances between the four remaining tips,
each raised to the power $1/3$, and $c_E$ is the calibration constant
in \eqref{sc:quad-calibration}.
\end{lemma}

\begin{proof}
\emph{The screening integrals.}
Write $\delta=\theta_{i+1}-\theta_i$ in a local angular chart, and
let $\xi$ be their limiting point.  On the short interval, put
$t=\theta_i+\delta v$.  The factor from the distance between the
colliding tips is $\delta^{1/3}(1+o(1))$.  The two singular factors
and the integration element contribute
$\delta^{-4/3}\delta[v(1-v)]^{-2/3}dv$.  The two distances from
the colliding tips to any surviving tip contribute its chord
distance from $\xi$ to the power $2/3$ in $\Delta^{1/3}$; the
corresponding screening factor contributes its inverse.  These
factors cancel.  The remaining factor is precisely $G_4$.

On the interval immediately before the pair, put
$t=\theta_i-\delta v$; the interval immediately after the pair is
treated by $t=\theta_{i+1}+\delta v$.  The limiting integrands on
these two half-lines are $[v(1+v)]^{-2/3}$.  Their integrals agree
with the integral over the short interval:
\[
 \int_0^1[v(1-v)]^{-2/3}\,dv
 =\int_0^\infty[v(1+v)]^{-2/3}\,dv
 =B(1/3,1/3).
\]
The second equality follows from $v=u/(1-u)$.

For uniformity, choose a fixed small angular neighborhood of $\xi$
disjoint from the four surviving tips, uniformly over the specified
compact face.  Inside it the nonsingular factors converge uniformly.
After rescaling, the integrable functions just displayed dominate the
two endpoint singularities and the half-line tail.  Outside it the
three neighboring integrals retain the factor $\delta^{1/3}$ and
have bounded remaining integrals.  The other three intervals also
have bounded integrals after their integrable endpoint singularities
are included, and therefore tend to zero with this same factor.
It follows that exactly the coordinates $i-1,i,i+1$ tend to $G_4$,
uniformly on the compact face.  This proves $K\to Me_iG_4$.
The equality $VM^+M=V$ then gives the analytic-row limit.  The
argument takes place on the circle and also covers the pair $6,1$.

\emph{A boundary exploration with a quantitative exceptional event.}
Fix a compact subset of the simple face, and for each nearby
configuration let $\xi$ be the midpoint of its short boundary arc.
Choose $R>0$ so small that a boundary neighborhood $B(\xi,R)$ is disjoint from the four
surviving tips and from $B_{1/2}(0)$.  Initially take $a\ll\delta\ll R$.
Explore the interface starting at tip $i$ until it terminates at
$i+1$ inside this neighborhood or first reaches its outer edge.
All revealed cells then lie in $B(\xi,R+O(a))$.  In the first case
call the exploration successful; its hull closes a cap on the short
boundary arc.  In the second case call it exceptional.

An exceptional exploration has a bank of the boundary color on
the short arc connecting that arc to distance comparable with $R$.
The opposite color has a uniformly positive probability of making
a blocking crosscut in each fixed-ratio boundary semiannulus between
scales $C\delta$ and $cR$.  The two outer boundary segments in those
semiannuli have this opposite color.  RSW and color
independence on separated layers therefore give constants
$C,\gamma>0$ for which
\begin{equation}\label{six:cap-exception}
 \mathbb P_a\{\text{exceptional exploration}\}
 \le C\left(\frac{\delta+a}{R}\right)^\gamma.
\end{equation}
The constants are uniform on the compact face.  This is also the
boundary-arm estimate used in \cite{SW}; only its positive power is
needed here.  The event is measured under the original color law.

\emph{Averaging the conditional response.}
Keep the source radius $r<1/4$ fixed while taking the mesh limit.
The cap exploration is identical before and after closing $B_r(0)$.
Conditional on its transcript, all cells in the protected disk remain
independent fair cells, and the record in its complement acts by a
partition-completion map of norm at most one.  The scalar row on a
fixed cut inside $B_{1/2}(0)$ has norm bounded by a constant and has
source-radius error at most $Cr^{11/15}$.  Both bounds are uniform
over every possible cap transcript, including exceptional ones.
They follow by applying Theorem~\ref{thm:scalarrow} before exterior
completion.

It follows that the scalar limit may be taken inside the averaged
conditional response. Its total source-radius
error is at most $Cr^{11/15}$, because the transcript masses sum to
one.  The part on exceptional transcripts has variation norm at
most
\begin{equation}\label{six:cap-bad-response}
 C\left(\frac\delta R\right)^\gamma
\end{equation}
after the mesh limit. The factor in \eqref{six:cap-bad-response} is the original probability of an exceptional transcript, multiplied by the uniform bound on its conditional scalar row.

On a successful transcript the source component has four active tips.
The explored cap specifies its completion into the original
five partition coordinates.  If the disappearing arc is open
($i=1,3,5$), that arc is separated from the other two open arcs; its
label remains as an isolated class.  If the disappearing arc is
closed ($i=2,4,6$), the open bank of the cap joins the two neighboring
open labels.  Applying these six completion maps to the four-tip
join-minus-separate row gives, respectively, the six vectors
$v_i$ in \eqref{six:cap-vectors}.

Let $U$ be the source component on a successful transcript and
$f_U:U\to\DD$ its map normalized at zero.  The four-tip calibration
\eqref{sc:quad-calibration} and Lemma~\ref{six:finite-covariance}
identify the completed scalar response as
\[
 c_Ev_i|f_U'(0)|^{5/4}
 \prod_{j<k\,;\,j,k\notin\{i,i+1\}}
 |f_U(e^{i\theta_j})-f_U(e^{i\theta_k})|^{1/3}.
\]
It is integrated with the original probability of the transcript.

\emph{Convergence of the remaining quad.}
Every successful hull lies inside $B(\xi,R)$, so its source component
$U$ contains $\DD\setminus\overline{B(\xi,R)}$ and is contained in
$\DD$.  Consider any sequence $R_n\downarrow0$, of successful hulls,
and of configurations on the chosen compact face.  Pass to a limit of
the boundary configurations.  Every compact subset of $\DD$ belongs
to all sufficiently large $U_n$, so their kernel limit is $\DD$.
Their maps $f_n:U_n\to\DD$, normalized by $f_n(0)=0$ and
$f_n'(0)>0$, converge to the identity, together with their derivatives,
on compact interior sets.

The four surviving tips stay a positive distance from the collapsing
pair.  Around each limiting surviving tip, a fixed neighborhood meets
$U_n$ in the unit disk for all large $n$.  Schwarz reflection extends
$f_n$ through that circular boundary arc.  These extensions are locally
bounded uniformly in $n$: inside the disk $|f_n|\le1$, while outside it
\[
 f_n(\zeta)=\frac{1}{\overline{f_n(1/\bar\zeta)}},
 \qquad |f_n(\zeta)|\le|\zeta|.
\]
For the inequality, the inverse map sends $\DD$ into $\DD$ and fixes
zero, so Schwarz's lemma gives $|f_n(u)|\ge|u|$ on $U_n$.
Normal-family compactness and the known interior limit now force the
reflected extensions to converge to the identity on these fixed
neighborhoods.  In particular, the images of the moving surviving
tips converge to their original positions.

The derivative at zero and the six pairwise distances between the
four surviving image tips therefore converge to those of the disk.
The product in the preceding display is a continuous function of
these quantities, with all four tips distinct.  Its difference from
$c_Ev_iG_4$ tends to zero along every sequence just considered.
If its supremum over successful transcripts did not tend to zero,
choosing a sequence with a fixed positive discrepancy would contradict
this conclusion.  Hence that supremum is bounded by a modulus
$\omega(R)\to0$, uniformly on the compact simple face.

Combining successful and exceptional transcripts, and including the
missing exceptional mass of the comparison row, gives
\begin{equation}\label{six:physical-cascade-bound}
 \|R_{\DD}-c_Ev_iG_4\|_{\var}
 \le C\left(\frac\delta R\right)^\gamma+\omega(R).
\end{equation}
The mesh and source limits have been taken in this inequality.
First send $\delta\downarrow0$ at fixed $R$, and then send
$R\downarrow0$.  Every bound is uniform on the compact simple face,
which proves the required locally uniform cascade.
\end{proof}

\begin{remark}\label{six:multiple-faces}
Simple collision faces provide the boundary values used below.  At a
simultaneous triple collision, neighboring screening integrals may
retain the ratios of the shrinking gaps.  Lemma~\ref{six:survival}
shows that the stopped diffusion reaches a simple face almost surely.
\end{remark}

\subsection{The differential equation for the response}
\label{six:sec:pde}

The stopped exploration gives a martingale for the percolation
response.  Testing that identity first produces the differential
equation in distributions.  Ellipticity then supplies the smoothness
needed for its classical interpretation.

Define $\partial_i=\partial/\partial\theta_i$ and
\begin{align}
 L_i&=3\partial_i^2+
        \sum_{j\ne i}\cot\frac{\theta_j-\theta_i}{2}\partial_j,
                                                    \label{six:Li}\\
 G&=\sum_{i=1}^6L_i
   =3\sum_i\partial_i^2+
        \sum_j\sum_{i\ne j}
           \cot\frac{\theta_j-\theta_i}{2}\partial_j.
                                                    \label{six:G}
\end{align}
The boundary identities of Lemma~\ref{six:identities}, transformed to the disk with its source at zero, give
\begin{equation}\label{six:analytic-angular}
 (L_i+y)R_{\mathrm{an}}=0,\qquad
 (G+6y)R_{\mathrm{an}}=0.
\end{equation}

\begin{lemma}[Angular equation for the response]\label{six:physical-pde}
The row is smooth in the interior of the ordered angular
chamber and satisfies
\begin{equation}\label{six:physical-angular}
 (L_i+y)R_{\DD}=0,\qquad
 (G+6y)R_{\DD}=0.
\end{equation}
\end{lemma}

\begin{proof}
Lemma~\ref{six:finite-covariance} gives continuity of the 
row on every compact interior set, as a uniform limit of continuous
fixed-radius responses.  Lemma~\ref{six:joint-stopped} identifies,
jointly with the exploration, its conditional residual value as
$e^{yt}R_{\DD}(0;\theta(t))$.  In particular, for each $i$ this
is a bounded martingale under the diffusion with generator $L_i$
until a compact stopping rule is reached.  These rules may be
restarted by the domain Markov property.  On a compact angular set
the coefficients of the displayed stochastic equation are smooth,
so uniqueness of its local solutions identifies the successive
restarts with the same angular diffusion.  Boundedness of the row
allows increasing localizations to be removed up to exit from that
compact angular set.  Thus the stopped martingale identity applies
to its ordinary compact-set exit time as well.

Fix one coordinate $F$ of the row and a test function
$\varphi\in C_c^\infty$ supported in the interior chamber.
Choose open sets with compact closure in that chamber so that
$\operatorname{supp}\varphi$ lies a positive distance inside the
smaller set $U$.  Extend the drift coefficients of $L_i$ smoothly
outside the larger set, with bounded derivatives, while keeping its
constant diffusion matrix.  Write
$P_t^if(\theta)=\mathbb E_\theta[f(X_t)]$ for the transition
operator of this extended equation, and extend $F$ boundedly outside
$U$.  Up to the exit time $\tau_U$, the extended equation agrees
with the local angular equation.

The distance from $\operatorname{supp}\varphi$ to $\partial U$ is
positive.  Its drift is bounded, so for sufficiently small $t$ an
exit before $t$ requires a fixed positive Brownian displacement.
The Brownian maximal inequality gives
\[
 \sup_{\theta\in\operatorname{supp}\varphi}
 \mathbb P_\theta(\tau_U\le t)\le Ce^{-c/t}.
\]
The stopped martingale identity, followed by the bound on $F$,
therefore implies
\begin{equation}\label{six:martingale-smalltime}
 e^{yt}P_t^iF-F=O(e^{-c/t})
\end{equation}
uniformly on $\operatorname{supp}\varphi$.

Let $(P_t^i)^*$ be the adjoint on densities with respect to angular
Lebesgue measure, and let $L_i^*$ be the formal differential adjoint.
For these smooth extended coefficients,
\begin{equation}\label{six:adjoint-smalltime}
 e^{yt}(P_t^i)^*\varphi
 =\varphi+t(L_i^*+y)\varphi+o_{L^1}(t).
\end{equation}
One may verify this directly from the stochastic flow.  The noise is
additive, and the derivatives of the drift are bounded, so the flow
is a smooth change of the initial point.  Changing variables by its
inverse expresses $(P_t^i)^*\varphi$ as the expected transported
test function multiplied by the inverse Jacobian.  Taylor expansion
uses Brownian mean zero and covariance $t$; the first drift term and
the first Jacobian term together give the adjoint of the first-order part
of $L_i$.  The second
noise term gives $3\partial_i^2\varphi$.  The remaining terms are
$o(t)$ in $L^1$, since the test has compact support and the flow
derivatives have bounded moments on a short time interval.  This
proves \eqref{six:adjoint-smalltime}.

Multiply \eqref{six:martingale-smalltime} by $\varphi$, integrate,
and use \eqref{six:adjoint-smalltime}.  After division by $t$ and
letting $t\downarrow0$, boundedness of $F$ gives
\[
 \langle F,(L_i^*+y)\varphi\rangle=0.
\]
Thus $(L_i+y)F=0$ distributionally for every $i$.  Their sum is
$(G+6y)F=0$.  On every interior compact set, $G$ has smooth
coefficients and principal part $3\sum_i\partial_i^2$, so interior
elliptic regularity gives a smooth representative
\cite[Theorem~15.2]{Dyatlov}.  The continuity established
identifies it with $F$ at every interior point.  Each individual
$L_i$ identity consequently holds classically as well.
\end{proof}

\subsection{Killed uniqueness on the circular chamber}
\label{six:sec:uniqueness}

The boundary values determine the bounded solution because the
diffusion reaches a collision sufficiently quickly.  The rate of this
exit is stronger than the exponential factor in the martingale.  We compute both rates and prove the simple-face exit asserted in Remark~\ref{six:multiple-faces}.

For $n$ ordered circular angles, the angular chamber is
$\theta_1<\cdots<\theta_n<\theta_1+2\pi$, with configurations
identified after simultaneous addition of $2\pi$.  Thus the common
rotation variable is periodic and the chamber has finite volume.
Use the same chord-distance product $\Delta$ with $n$ marks, and set
\[
 u=\log\Delta,\qquad d\mu=\Delta^{2/3}\,d\theta,
 \qquad h=\Delta^{1/3}.
\]
The $n$-tip version of $G$ satisfies
\begin{align}
 G&=3\mu^{-1}\operatorname{div}(\mu\nabla),
                                                    \label{six:divergence}\\
 \Delta_\theta u&=-\frac12\sum_{i<j}
                      \csc^2\frac{\theta_j-\theta_i}{2},\nonumber\\
 |\nabla u|^2&=\frac12\sum_{i<j}
                      \csc^2\frac{\theta_j-\theta_i}{2}
                  -\frac{n(n^2-1)}{12}.
                                                    \label{six:trig}
\end{align}
Indeed, $\partial_i u=\frac12\sum_{j\ne i}
\cot((\theta_i-\theta_j)/2)$.  In the squared gradient the diagonal
terms use $\cot^2=\csc^2-1$.  The three products associated with
each unordered triple have sum $-1$, by the cotangent addition
formula.  Their sum gives the constant in \eqref{six:trig}.
Since $\nabla\log\mu=(2/3)\nabla u$, direct substitution gives
\begin{equation}\label{six:ground}
 Gh=-\lambda_n h,\qquad
 \lambda_n=\frac{n(n^2-1)}{12}.
\end{equation}

\begin{lemma}[Survival and exit face]\label{six:survival}
Let $\tau$ be the first collision time of the six-tip diffusion
with generator $G$.  For every interior starting configuration,
\begin{equation}\label{six:survival-bound}
 \mathbb P_\theta\{\tau>t\}\le C_\theta e^{-35t/2},
 \qquad t\ge1.
\end{equation}
At time $\tau$, exactly one adjacent pair collides almost surely.
\end{lemma}

\begin{proof}
\emph{The killed process.}
The stochastic equation in the chamber is
\[
 d\theta_j=\sqrt6\,dB_j+
 \sum_{k\ne j}\cot\frac{\theta_j-\theta_k}{2}\,dt,
\]
with independent Brownian motions.  On every compact interior set its
coefficients are smooth, so it has a unique solution up to exit from
that set.  Exhaust the chamber by smooth subdomains compactly
contained in it and stop at their exit times.  Their increasing
limit is the diffusion killed at its first collision.  The circular
repelling-particle construction in \cite[Section~4]{CL} supplies its
continuous boundary paths; equivalently, the successive stopped
solutions define the same process up to that first exit.

Write $P_tf(\theta)=\mathbb E_\theta[f(\theta(t));t<\tau]$
for its killed transition operator.  This definition fixes the boundary
realization directly from the stopped process.

\emph{The survival exponent.}
The positive function $h$ in \eqref{six:ground} gives the exact
identity
\begin{equation}\label{six:ground-form}
 3\int|\nabla f|^2\,d\mu-\lambda_6\int |f|^2\,d\mu
 =3\int h^2|\nabla(f/h)|^2\,d\mu
\end{equation}
for compactly supported smooth $f$: expand the right-hand side and
integrate the cross term by parts, using $Gh=-\lambda_6h$.
For the required pointwise probability bound, use the associated
positive transform
\[
 P_t^h f=e^{\lambda_6t}h^{-1}P_t(hf).
\]
Its interior generator is, by the product rule,
\[
 G^hf=h^{-1}G(hf)+\lambda_6f
 =3\sum_j\partial_j^2f+
 2\sum_j\sum_{k\ne j}\cot\frac{\theta_j-\theta_k}{2}\partial_jf.
\]

Here the transition results in \cite[Section~5]{HL} apply with an
explicit change of variables.  That paper uses half-angles
$x_j=\theta_j/2$ and equation (43), whose Brownian coefficient is
one.  Set its time to $s=3t/2$.  Our original diffusion then has
parameter $\alpha=1/3$, and $G^h$ has parameter $2\alpha=2/3$.
In \cite[Proposition~5.6]{HL}, $b_\alpha=(3\alpha-1)/2=0$ at
$\alpha=1/3$.  Its martingale is
$e^{\lambda_6t}h(\theta(t))/h(\theta(0))$ up to killing.
Proposition~5.6 of \cite{HL} therefore identifies $P_t^h$ as a conservative
Markov transition operator.  Its transformed process never collides,
by \cite[Proposition~5.4]{HL}, since $2/3\ge1/2$.

Proposition~5.7 of \cite{HL} bounds the time-one transition density
of that transformed process by a constant times its invariant
density.  Proposition~5.5 there and the semigroup property give the same
upper bound at every later time.  In our variables, for $t\ge1$
and angular Lebesgue measure this says
\[
 p_t^h(\theta,\theta')\le C\Delta(\theta')^{4/3}.
\]
The fixed factor between chord distances and the sine differences
used in \cite{HL}, and the Jacobian of the half-angle change, are
absorbed into $C$.  Since $h^{-1}=\Delta^{-1/3}$, we obtain
\[
 \mathbb E_\theta^h[h(\theta(t))^{-1}]
 \le C\int\Delta(\theta')\,d\theta'<\infty.
\]
The integral is finite because the circular chamber has finite
volume and all chord distances are at most $2$.  Finally the
transform identity gives
\[
 \mathbb P_\theta\{\tau>t\}
 =e^{-\lambda_6t}h(\theta)
   \mathbb E_\theta^h[h(\theta(t))^{-1}]
 \le C h(\theta)e^{-\lambda_6t}.
\]
As $\lambda_6=35/2$, this proves
\eqref{six:survival-bound}.

\emph{Excluding several particles at one collision point.}
Localize near a proposed collision of $m$ consecutive particles,
with their angular distances from all other particles bounded below.
Choose a circular chart in which this group has diameter less than
$\pi$, let $\bar\theta$ be its mean, and put
$Q=\frac16\sum_{j=1}^m(\theta_j-\bar\theta)^2$.
Its martingale part has quadratic variation $4Q\,dt$.
For each pair inside the group, the singular drifts
$2/(\theta_j-\theta_k)$ give a total contribution $2/3$ to the
drift of $Q$.  The centered Brownian variances contribute $m-1$.
Using $\cot(s/2)=2/s+O(s)$ therefore gives
\begin{equation}\label{six:bessel}
 dQ=2\sqrt Q\,dB+
 \left[(m-1)(1+m/3)+O(Q)\right]dt.
\end{equation}
The external drift is a smooth function of a particle's position in
this chart.  Its constant part disappears after centering, and its
remaining contribution is bounded by $CQ$.  The same bound holds
for the nonsingular part of the internal cotangents.

For $m\ge3$, the constant drift in \eqref{six:bessel} is at least
$4$.  Up to the localization exit, comparison bounds $Q$ below by
the solution of
$dZ=2\sqrt Z\,dB+(4-CZ)dt$ starting at the same positive value.
After multiplication by $e^{Ct}$ and the time change
$(e^{Ct}-1)/C$, this is a squared Bessel process of dimension $4$.
It cannot hit zero.  The Bessel comparison and its collision
interpretation are the mechanism in \cite[Theorems~1--3]{CL}.

\emph{Excluding simultaneous collisions at different points.}
If two separated pairs were to collide at the first exit, form $Q$
as the sum of their two centered squared radii, each divided by $6$.
The Brownian parts for the two pairs are orthogonal.  Their sum
therefore again has quadratic variation $4Q\,dt$.  Each pair
contributes $5/3$ to the drift, while the interaction between the
separated pairs contributes $O(Q)$.  The constant drift is now
$10/3>2$, so the same comparison excludes zero.  Three separated
pairs are excluded by selecting any two of them.  A cluster of three
or more particles is covered by the preceding paragraph.

There are finitely many possible groups of particle labels.  Choose
local charts and positive separation bounds from countable families
and start the comparisons at rational times before a proposed first
collision.  Every multiple-collision configuration belongs to one
of these localizations.  Their exclusion leaves precisely one
simple adjacent pair.  Its squared-radius dimension is $5/3$;
the survival estimate also shows that the first collision time is
finite almost surely.
\end{proof}

\begin{proposition}[Bounded six-tip uniqueness]\label{six:uniqueness}
Two bounded smooth interior solutions of $(G+15/2)F=0$ with equal
limits on every simple-pair face, locally uniformly along that
face, agree throughout the chamber.
\end{proposition}

\begin{proof}
Let $U$ be their difference and let $\tau_\varepsilon$ be the first
time that an adjacent circular gap becomes at most $\varepsilon$.
For a fixed $t$, It\^o's formula and the differential equation give
\[
 U(\theta)=\mathbb E_\theta\!\left[
 e^{(15/2)(t\wedge\tau_\varepsilon)}
 U(\theta(t\wedge\tau_\varepsilon))\right].
\]
The integrand is bounded by $e^{15t/2}\|U\|_\infty$.
As $\varepsilon\downarrow0$, the stopping times increase to the
first collision time.  Lemma~\ref{six:survival} says that the
collision point lies on a simple face almost surely.  At such a
point all the other gaps are positive, so the sample path eventually
lies in a compact subset of that face together with its adjacent
interior.  The locally uniform boundary hypothesis gives
$U(\theta(\tau_\varepsilon))\to0$ on $\{\tau\le t\}$.
Dominated convergence consequently yields
\[
 U(\theta)=\mathbb E_\theta
 [e^{15t/2}U(\theta(t));\tau>t].
\]
The survival bound now gives
$|U(\theta)|\le C_\theta\|U\|_\infty e^{-10t}$.
Letting $t\to\infty$ proves uniqueness.
\end{proof}

We apply Proposition~\ref{six:uniqueness} coordinatewise. The row is
bounded by Lemma~\ref{six:finite-covariance}, and the analytic row
is bounded by Lemma~\ref{six:uniform}.  Equation~\eqref{six:analytic-angular} and Lemma~\ref{six:physical-pde} give their differential equations; their locally uniform simple-face values agree by Lemma~\ref{six:cascade}.  Thus
\begin{equation}\label{six:physical-identification}
 \ R_D(z)=c_E\,VM^+K_D(z).\
\end{equation}
Conformal covariance transports the disk equality to the original
domain.  Applying a common bounded exterior completion preserves it
on every original boundary label.  The analytic identity
\eqref{six:Kpdes} now gives, coordinatewise,
\begin{equation}\label{six:physical-analytic-null}
 \mathcal N_zR_D=\mathcal N_{\bar z}R_D=0.
\end{equation}
Section~\ref{sec:ward-geometry} identifies these differential
operators with the stress descendants of the constructed scalar.

\begin{remark}\label{six:four-tip-resonance}
For four tips, $\lambda_4=5=4y$, and $G_4$ is a nonzero homogeneous
solution.  Its amplitude is the constant $c_E$ fixed by the disk
calibration \eqref{sc:quad-calibration}.
\end{remark}

\addtocontents{toc}{\protect\newpage}
\section{The Ward identity in a marked domain}\label{sec:ward-geometry}

A rotating ellipse measures a directional change in the connections around
the scalar source.  The boundary tips also move when the ellipse is
straightened.  Keeping these motions in the calculation produces the
boundary terms in the Ward identity.

We first construct the two local sources with the boundary partition still
retained.  The construction uses the complete-record estimates of Paper~I;
the boundary Ward identity is then obtained from the corresponding
percolation experiment.

\subsection{Joint sources in a marked domain}

For a finite-tip domain \(D\), let \(\pi_D\) be the partition of its labeled
open boundary arcs in a percolation configuration.  As in
Section~\ref{six:section}, \(e_{\pi_D}\) is the unit row at that partition.
At positive scalar radius \(r\) and stress radius \(s\), define the row
\[
 F_{D;r,s}(w,z)
 =\lim_{a\downarrow0}
   \E_D^a\!\left[\tau_{a,s,e}(w)\Eo_{a,r}(z)e_{\pi_D}\right],
\]
where \(\Eo_{a,r}\) is the scalar regulator in \eqref{eq:source} and
\(\tau_{a,s,e}\) is the angular regulator of
Section~\ref{subsec:formal-stress}.  The expectation is coordinatewise in
the finite boundary-partition space.  A bounded function of this partition
is attached after the row has been formed.

\begin{lemma}[Joint source limits with boundary labels]\label{ward:local-joint}
Suppose the scalar and stress centers have disjoint source cuts of scale
\(d>0\) contained in \(D\).  Then \(F_{D;r,s}(w,z)\) has a limit
\(\langle T(w)\Eo(z)\rangle_D\) as \(r,s\downarrow0\), independently of their
relative rates.  For sufficiently small \(r,s\),
\begin{align}
 \|\langle T(w)\Eo(z)\rangle_D\|_{\var}
 &\le C d^{-13/4},\label{ward:eq:joint-bound}\\
 \|F_{D;r,s}(w,z)-\langle T(w)\Eo(z)\rangle_D\|_{\var}
 &\le C d^{-13/4}
       \left\{(r/d)^{11/15}+(s/d)^{1/4}\right\}.
 \label{ward:eq:joint-cauchy}
\end{align}
The constants are independent of the number and separation of the
boundary tips and of fixed exterior identifications of their labels.
Fixed positive-radius limits, followed by these source limits, are
continuous on compact classes of marked Carath\'eodory convergent domains
whose source cuts remain in a common interior region.  The same assertions
hold with \(\bar T\).
\end{lemma}

\begin{proof}
\emph{Fixed positive radii.}
The forcing identity \eqref{eq:forcing} writes each coordinate of the
regulated expectation as a linear combination, followed by an angular
integral, of boundary-partition probabilities with two specified closed
holes.  The coefficients depend only on the fixed radii \(r,s>0\). Thus the required
mesh limit concerns bounded connection events at positive scales.

Let $F^a_{D;r,s}$ denote the expectation before the mesh limit.
Write $K_\phi=K_{s,e,\phi}(w)$, and use the boundary-partition
rows of Lemma~\ref{six:finite-covariance}. At every mesh the forcing
identity gives
\begin{equation}\label{ward:eq:two-hole-expansion}
 F^a_{D;r,s}(w,z)
 =\frac{1}{2\pi e s^2r^y}\int_0^{2\pi}e^{-2i\phi}
 \left(\mu^a_{D;K_\phi}
       -\mu^a_{D;K_\phi,B_r(z)}\right)\,d\phi.
\end{equation}
Each term is a probability row on the same labeled boundary
partitions, with one or two analytic holes. The finite-hole assertion
of Lemma~\ref{six:finite-covariance} therefore supplies its mesh limit,
its conformal invariance, and its continuity along marked domain
sequences. Its proof includes joint boundary connections and interior
circuit events, followed by the complete-record collar comparison of
\cite[Lemmas~12.1 and 13.1]{StressPaper}.

At fixed $r,s>0$, the hole boundaries have common analytic chart and
separation bounds as $\phi$ varies. The normalized maps and their
derivatives converge on the protected interior, so their images also
converge in $C^2$ normal coordinates. The integrand in
\eqref{ward:eq:two-hole-expansion} has variation norm at most two.
Thus the angular expression has the mesh-independent bound
$2r^{-5/4}/(es^2)$, and bounded convergence passes the orientation
integral to the limit. The same argument applies when the source
centers and orientation vary in compact separated sets, and to the
analytic image holes used below. A one-cell boundary adjustment is
absorbed by the fixed-scale collar estimate. This proves existence
of $F_{D;r,s}$ in both smooth and slit domains before either source
radius is removed.

\emph{Removal of the local source radii.}
Inside the two disjoint cuts, form the scalar row and the angular row
before completing them through the rest of \(D\).  The latter completion
has norm at most one: for each pair of local records it samples the
remaining colors, joins the partitions, and returns one boundary
partition.  Its definition is independent of \(r,s\).  Thus
Theorem~\ref{thm:scalarrow} and
\cite[Theorem~9.1]{StressPaper} give, respectively, row norms
\(Cd^{-5/4}\) and \(Cd^{-2}\), and normalized Cauchy errors
\((r/d)^{11/15}\) and \((s/d)^{1/4}\).
For two regulator pairs, change one row at a time.  Multilinearity and
the completion contraction bound the difference by the changed-row error
times the norm of the unchanged row.  Comparison through the
coordinatewise smaller pair proves a unique joint limit and
\eqref{ward:eq:joint-bound}--\eqref{ward:eq:joint-cauchy}.
The argument is unchanged when the exterior completion retains further
labels or imposes a deterministic wiring.

\emph{Continuity and uniformity in the domain.}
Fix positive $r,s$ and a compact class of marked domains with the two
source cuts in a common interior region.  For a convergent sequence
$D_n\to D$, identify the finite partition spaces by the cyclic labels
of the open arcs.  The fixed-hole argument above gives convergence of
each partition probability, both for continuum domains $D_n$ and for
lattice domains at meshes $a_n\downarrow0$ converging to $D$.
This also permits the centers and ellipse orientations to vary in
compact parameter sets: on the protected interior the disk maps and
all their derivatives converge, so the transported targets converge
smoothly and are bracketed by vanishing offsets.
After \eqref{eq:forcing}, the row is a linear combination of partition
probabilities with coefficients bounded by $r^{-5/4}/(es^2)$, uniformly
in the mesh. The probabilities lie between zero and one. Bounded convergence
therefore passes the orientation integral to the limit.  There are
finitely many partition coordinates, so
\[
 \|F_{D_n;r,s}-F_{D;r,s}\|_{\var}\longrightarrow0.
\]
The same conclusion holds for the lattice rows in place of the first
term, with their meshes tending to zero.

These two sequential statements give compact uniformity of the
fixed-radius mesh limit.  Otherwise choose meshes and marked domains
for which the lattice row and its continuum row differ by a fixed
positive amount.  Compactness supplies a marked-convergent subsequence.
The lattice rows converge to the kernel of its limiting domain by the
second statement, and the continuum rows converge to that same kernel
by the first, contradicting the discrepancy.

Write $F_D$ for the joint source limit.  The local Cauchy bound gives
\[
 \|F_{D_n}-F_D\|_{\var}
 \le \|F_{D_n;r,s}-F_{D;r,s}\|_{\var}
 +2Cd^{-13/4}\{(r/d)^{11/15}+(s/d)^{1/4}\}.
\]
First let $n\to\infty$ at fixed $r,s$, then let $r,s\downarrow0$.
This proves continuity of $F_D$.  The same Cauchy bound is uniform
over the domain class and over the allowed centers, so it also proves
locally uniform removal of the source radii.  Source derivatives are
taken by duality after smooth testing, and fixed separated contour
integrals pass to these limits by the uniform row bounds.
The scalar-only assertion follows by omitting the angular slot.
Conjugating that slot proves the assertions for $\bar T$.
\end{proof}

This lemma constructs the boundary-domain stress--scalar correlation from
its regulators.  In particular, it supplies uniform convergence on a
fixed stress contour separated from the scalar source.
The local shape comparison also gives, for a conformal map \(f\),
\begin{equation}\label{ward:eq:local-covariance}
 \langle T(w)\Eo(z)\rangle_D
 =f'(w)^2|f'(z)|^{5/4}
   \langle T(f(w))\Eo(f(z))\rangle_{f(D)},
\end{equation}
with all boundary labels transported.  To verify this, apply fixed-hole
covariance first.  A radius-\(r\) scalar disk differs from its affine image
by normal displacement \(O(r^2)\), and a radius-\(s\) ellipse has displacement
\(O(s^2)\).  After normalization, the strip bound gives errors
\(O(r^{p-1/4})\) and \(O(s^{p-1})\), for \(1<p<5/4\).
The other local row is bounded.  The affine changes give
\(|f'(z)|^{5/4}\) and \(f'(w)^2\); both errors vanish.
This argument requires regularity of \(f\) near the source cuts, which
holds for the Riemann maps of the stopped domains.

\subsection{The angular source and an exact reflected map}

We compute the new correlation in \(\Hh\), with ordered real tips
\(\mathbf x=(x_1,\ldots,x_k)\), where \(k=4\) or \(6\).
For \(e\) in a fixed compact subinterval of \((0,1)\), the stress
prescription is
\begin{equation}\label{eq:stress-source}
 T(w)=\lim_{s\downarrow0}\lim_{a\downarrow0}
 \frac1{2\pi es^2}\int_0^{2\pi}
 e^{-2i\phi}H^a_{K_{s,e,\phi}(w)}\,d\phi
\end{equation}
inside the boundary-partition correlations constructed above.
An angularly constant term has zero contribution.
The normalization is \cite[(4.8)]{StressPaper}.

Fix \(w\in\Hh\), separated from the scalar source \(z\), the boundary,
and the tips, and put
\begin{equation}\label{eq:reflected-map}
 t=es^2e^{2i\phi},\qquad
 f_t(\zeta)=\zeta+\frac{t}{\zeta-w}
                     +\frac{\bar t}{\zeta-\bar w}.
\end{equation}
For small \(s\), this map is injective on
\(\Hh\setminus\overline{B_s(w)}\).  Indeed,
\begin{align}
 f_t(\zeta_1)-f_t(\zeta_2)
 ={}&(\zeta_1-\zeta_2)
 \left[1-\frac{t}{(\zeta_1-w)(\zeta_2-w)}
          -\frac{\bar t}{(\zeta_1-\bar w)(\zeta_2-\bar w)}\right],
 \label{eq:injective-map}
\end{align}
and the modulus of the perturbation of \(1\) is at most
\(e+es^2/(\operatorname{Im}w)^2<1\).
On the real axis \(f_t\) is real, strictly increasing, and fixes infinity.
It maps the punctured half-plane onto the half-plane minus the analytic
body \(\widehat K_{s,t}\) bounded by \(f_t(\partial B_s(w))\).

Without the reflected term, the circle image is
\(K_{s,e,\phi}(w)\).  The reflected term changes its boundary by normal
distance at most \(C|t|=O(s^2)\), in a controlled analytic target class.
The local strip estimate gives
\begin{equation}\label{eq:mirror-strip}
 \frac1{es^2}\|\nu_{\widehat K_{s,t}}-
                       \nu_{K_{s,e,\phi}}\|_{d,*}
 \le C\frac{\alpha_4(Cs,d)}s
 =O(s^{p-1}),\qquad 1<p<\frac54.
\end{equation}
Attaching the separated scalar row multiplies this error by at most its
fixed-cut norm.  Thus \(\widehat K_{s,t}\) has the same limiting angular
response as the specified ellipse.

On compact subsets separated from \(w,\bar w\), the inverse map
\(g_t=f_t^{-1}\) satisfies
\begin{align}
 g_t(\zeta)&=\zeta+\frac{t}{w-\zeta}
                       +\frac{\bar t}{\bar w-\zeta}+O(|t|^2),\notag\\
 g_t'(\zeta)&=1+\frac{t}{(w-\zeta)^2}
                       +\frac{\bar t}{(\bar w-\zeta)^2}+O(|t|^2).
 \label{eq:inverse-reflected}
\end{align}
The remainders and every fixed number of their spatial derivatives are
uniform on these compact sets.

\subsection{Transport of the scalar response}

Let \(R_s(\mathbf x;z,\bar z)\) denote the scalar boundary-partition row
in \(\Hh\setminus\overline{B_s(w)}\), with the circle forced closed, and
write \(R=R_0\) for the row in \(\Hh\).  The center \(w\) and radius \(s\)
of this ordinary circle remain fixed while the other coordinates move.
Both rows are obtained by removing the scalar regulator using its
uniform Cauchy estimate.

Apply fixed-hole covariance to \(g_t\).  The nonaffine image of the scalar
disk has normal displacement \(O(|t|r^2)\) from its affine image.
Before removing the scalar radius, its normalized error is bounded by
\begin{equation}\label{eq:scalar-transport-error}
 C|t|r^{-5/4}\alpha_4(Cr,d)r
 \le C_p|t|r^{p-1/4},\qquad 1<p<5/4.
\end{equation}
At each fixed \(s>0\), this tends to zero as \(r\downarrow0\), including
after division by \(es^2=|t|\).
Consequently the scalar row with \(\widehat K_{s,t}\) closed is
\[
 |g_t'(z)|^{5/4}
 R_s\bigl(g_t(x_1),\ldots,g_t(x_k);
               g_t(z),\overline{g_t(z)}\bigr).
\]
Denote this transport of a row \(F\) by \(\mathcal A_tF\).
This notation includes the scalar multiplier and the motion of all the
real and complex coordinates in the displayed expression.

The extra circle has a small unnormalized effect.  Choose its own local
cut, disjoint from the scalar cut.  The hole-influence estimate
\cite[(4.6)]{StressPaper} and the scalar-row bound give
\[
 \sup_{\mathbf x,z}\|R_s(\mathbf x;z)-R(\mathbf x;z)\|_{\var}
 \le C\alpha_4(Cs,d)\le C_p s^p
\]
on any fixed separated compact set.  This estimate is uniform in the
scalar regulator before its removal.

We need its angular coefficient, rather than its value divided by
\(s^2\).  Take a smooth test \(\psi(\mathbf x,z)\) supported in the
ordered tip chamber and away from the source and boundary collisions.
A change of variables in the real tip coordinates and the two real
coordinates of \(z\) gives
\[
 \langle\mathcal A_tF,\psi\rangle=\langle F,\psi_t\rangle.
\]
The transported test \(\psi_t\) includes the inverse Jacobian and the
scalar multiplier.  Formula \eqref{eq:inverse-reflected} and Taylor's
formula give, on one enlarged compact support,
\[
 \|\psi_t-\psi\|_{L^1}\le C_\psi|t|,\qquad
 \|\psi_t-\psi-t\psi_+-\bar t\psi_-\|_{L^1}
       \le C_\psi|t|^2
\]
for fixed smooth tests \(\psi_+,\psi_-\).
This is the test-transport calculation of
\cite[Lemma~17.2]{StressPaper}, with the real boundary-tip coordinates
included.
In particular,
\begin{equation}\label{eq:weak-transport}
 \left|\left\langle
   (\mathcal A_t-I)(R_s-R),\psi\right\rangle\right|
 \le C_{\psi,p}|t|s^p.
\end{equation}
The untransported row \(R_s-R\) is independent of \(\phi\), so its second
angular coefficient is zero.  Dividing \eqref{eq:weak-transport} by
\(es^2\) bounds its remaining coefficient by \(C_{\psi,p}s^p\), which
tends to zero.

The transport of \(R\) itself has a second-order tested remainder
\(O(|t|^2)\).  Its normalized angular integral is \(O(s^2)\).
Together with \eqref{eq:mirror-strip}, these estimates leave the
first-order transport of \(R\).
The calculation takes \(a\downarrow0\), then \(r\downarrow0\), and then \(s\downarrow0\). The uniform Cauchy estimate in Lemma~\ref{ward:local-joint} gives the same limit at arbitrary relative source radii.

\subsection{The doubled boundary Ward operator}

The coefficient of \(t\) in the motion of the tips is
\(\sum_j(w-x_j)^{-1}\partial_{x_j}\).
The tips have weight zero: their boundary-partition probabilities are
conformally invariant.
The motions of \(z\) and \(\bar z\), together with the scalar multiplier,
produce the remaining terms.  The elementary Fourier identities
\[
 \frac1{2\pi es^2}\int_0^{2\pi}e^{-2i\phi}t\,d\phi=1,
 \qquad
 \frac1{2\pi es^2}\int_0^{2\pi}e^{-2i\phi}\bar t\,d\phi=0
\]
fix the sign and coefficient of this variation.

\begin{proposition}[Finite-tip Ward identity]\label{prop:finite-tip-ward}
For the four-tip or six-tip scalar response in \(\Hh\), coordinatewise
in its boundary partition,
\begin{align}
 \langle T(w)\Eo(z)\rangle_{\mathbf x}
 =\bigg[&\sum_j\frac1{w-x_j}\partial_{x_j}
 +\frac{5/8}{(w-z)^2}+\frac1{w-z}\partial_z\notag\\
 &+\frac{5/8}{(w-\bar z)^2}
 +\frac1{w-\bar z}\partial_{\bar z}\bigg]
             R(\mathbf x;z,\bar z).
 \label{eq:physical-boundary-ward}
\end{align}
The identity holds weakly in the tip and scalar coordinates.  On separated
configurations it has the smooth representative obtained by differentiating
the response identified in Section~\ref{six:section}.
\end{proposition}
\begin{proof}
The preceding subsection reduces the angular insertion to the coefficient
of \(t\) in \(\mathcal A_tR\).  By
\eqref{eq:inverse-reflected}, the velocities of \(x_j,z,\bar z\) in
that coefficient are \(1/(w-x_j),1/(w-z),1/(w-\bar z)\), respectively.
The coefficient from \(|g_t'(z)|^{5/4}\) is
\[
 \frac{5/8}{(w-z)^2}+\frac{5/8}{(w-\bar z)^2}.
\]
Pairing with a smooth test gives precisely the distributional operator in
\eqref{eq:physical-boundary-ward}.  The two Fourier integrals above
select this coefficient and discard the conjugate one.  The bounds
\eqref{eq:mirror-strip}, \eqref{eq:scalar-transport-error}, and
\eqref{eq:weak-transport} justify each limiting step for the 
regulators.  The identified four-tip and six-tip rows are smooth
away from collisions, so the displayed differential expression is their
representative.  In particular, it is holomorphic in \(w\) away from
\(z,\bar z\) and the real tips.
\end{proof}

\begin{proposition}[Four-tip and six-tip null identity]\label{prop:physical-null}
In a simply connected source domain with at most six alternating active
boundary tips, the scalar response obeys both level-two null
identities, coordinatewise in the boundary partition.
\end{proposition}
\begin{proof}
First work in \(\Hh\).
For a positively oriented contour \(\Gamma\) surrounding \(z\) and no
other insertion, the contour operation is
\begin{equation}\label{eq:physical-descendant-contour}
 \langle(L_{-2}\Eo)(z)Y\rangle
 =\frac1{2\pi i}\oint_\Gamma
       \frac{\langle T(w)\Eo(z)Y\rangle}{w-z}\,dw.
\end{equation}
Here \(Y\) may be any fixed bounded completion of the boundary partition.
Lemma~\ref{ward:local-joint} passes the regulator limits through this
fixed contour.  Holomorphy from
Proposition~\ref{prop:finite-tip-ward} makes the value independent of the
contour within the source neighborhood.

The integral extracts the coefficient regular at \(w=z\) from
\eqref{eq:physical-boundary-ward}.  Its terms with poles at \(w=z\)
give no regular coefficient, while the remaining terms give
\begin{equation}\label{eq:Lminus2}
 \langle(L_{-2}\Eo)(z)\rangle_{\mathbf x}
 =\left[\sum_j\frac1{z-x_j}\partial_{x_j}
 +\frac{5/8}{(z-\bar z)^2}
 +\frac1{z-\bar z}\partial_{\bar z}\right]R.
\end{equation}
Subtracting \((2/3)\partial_z^2R\) yields
\(\mathcal N_zR\) from \eqref{six:Nop}.
For six tips, this is zero by \eqref{six:physical-analytic-null}.
For four tips, the calibrated row of Remark~\ref{six:four-tip-resonance} is the fixed join-minus-separate vector times the factor
\begin{equation}\label{eq:fourtip-null-factor}
 G_{4,\Hh}(\mathbf x;z)
 =(2\operatorname{Im}z)^{3/4}
 \frac{\prod_{j<k\le4}(x_k-x_j)^{1/3}}
      {\prod_{j=1}^4|z-x_j|}.
\end{equation}
The logarithmic derivatives of this factor are
\begin{align*}
 \partial_z\log G_{4,\Hh}
 &=\frac{3}{4(z-\bar z)}-\frac12\sum_{j=1}^4\frac1{z-x_j},\\
 \partial_{\bar z}\log G_{4,\Hh}
 &=-\frac{3}{4(z-\bar z)}-\frac12\sum_{j=1}^4\frac1{\bar z-x_j},\\
 \partial_{x_j}\log G_{4,\Hh}
 &=\frac13\sum_{\ell\ne j}\frac1{x_j-x_\ell}
   +\frac12\left(\frac1{z-x_j}+\frac1{\bar z-x_j}\right).
\end{align*}
Use
\begin{align*}
 \sum_j\frac1{z-x_j}\sum_{\ell\ne j}\frac1{x_j-x_\ell}
 &=\sum_{j<\ell}\frac1{(z-x_j)(z-x_\ell)},\\
 \frac1{(z-x_j)(\bar z-x_j)}
 &=\frac{1}{z-\bar z}
      \left(\frac1{\bar z-x_j}-\frac1{z-x_j}\right).
\end{align*}
Substitution in \eqref{eq:Lminus2}, followed by
\(\partial_z^2G/G=(\partial_z\log G)^2+
\partial_z^2\log G\), gives \((2/3)\partial_z^2G_{4,\Hh}\).
This proves the four-tip identity.
With zero or two tips, the boundary-partition space has one state:
there is at most one open boundary arc.  Its law is a unit mass for
every source hole, so its scalar response and both descendants vanish.

The null combination transforms covariantly, as the following calculation shows.
Choose a conformal map \(f:D\to\Hh\) independently of the moving source
point on its test patch.  All fields on the right of the next two
formulas are evaluated at \(f(z)\), with the other labels transported.
The tensor law \eqref{ward:eq:local-covariance} and the regular
coefficient of the \(T\Eo\) expansion give
\begin{align*}
 (L_{-2}\Eo)_D(z)
 ={}&|f'(z)|^{5/4}\left[
   f'(z)^2L_{-2}\Eo+\frac32 f''(z)\partial\Eo\right]\\
 &+|f'(z)|^{5/4}\left[
       \frac5{12}\frac{f'''(z)}{f'(z)}
       -\frac5{32}\left(\frac{f''(z)}{f'(z)}\right)^2\right]\Eo.
\end{align*}
Indeed, the regular coefficients of
\(f'(w)^2/(f(w)-f(z))\) and
\(f'(w)^2/(f(w)-f(z))^2\) are respectively
\(3f''(z)/2\) and
\(2f'''(z)/(3f'(z))-(f''(z)/f'(z))^2/4\).
Direct differentiation of scalar covariance gives
\begin{align*}
 \partial_z^2\!\left[|f'(z)|^{5/4}\Eo(f(z))\right]
 ={}&|f'(z)|^{5/4}\left[
   f'(z)^2\partial^2\Eo+\frac94 f''(z)\partial\Eo\right]\\
 &+|f'(z)|^{5/4}\left[
       \frac58\frac{f'''(z)}{f'(z)}
       -\frac{15}{64}\left(\frac{f''(z)}{f'(z)}\right)^2\right]\Eo.
\end{align*}
Subtracting two thirds of the second expression from the first leaves
\[
 |f'(z)|^{5/4}f'(z)^2
       \left(L_{-2}-\frac23\partial^2\right)\Eo(f(z)).
\]
The extra terms cancel because \(h_E=5/8\) and the stress tensor has
zero central charge.  Hence the zero identity transports to \(D\).
Complex conjugation proves the antiholomorphic identity.
\end{proof}

\section{Localization of the null identity}\label{sec:null-localization}
\label{nf:sec:localization}

A distant observation can distinguish local source experiments only through
the connections that leave the source neighborhood.  We expose those
connections while keeping a disk untouched.  Up to six remaining tips,
the preceding section gives an exact null identity.  Eight or more tips
require an eight-arm event, whose decay is stronger than the cost of the
two derivatives.

The disk and the exploration rule will stay fixed while the source point
moves inside a smaller patch.  This makes the transcript law independent
of that point and allows source derivatives to pass through the
conditional expectation.
We use the null operation \eqref{nf:eq:N}. Its contour is
\eqref{eq:physical-descendant-contour}; source derivatives have the
distributional meaning of Section~\ref{subsec:formal-stress}.

\begin{theorem}[Common-spectator null identity]\label{nf:thm:null}
For every fixed finite separated spectator word \(Y\) in the field and
completion class of Section~\ref{sec:inputs},
\begin{equation}\label{nf:eq:common-null}
 \langle\mathcal N_z\Eo(z)Y\rangle=0,\qquad
 \langle\mathcal N_{\bar z}\Eo(z)Y\rangle=0
\end{equation}
as source-coordinate distributions away from the spectator supports.
\end{theorem}

\begin{proof}
\emph{A fixed local experiment on each source patch.}
Let \(\psi\) be a smooth source test whose compact support stays a distance
\(d>0\) from the spectator cuts.  Take \(R>0\) sufficiently small compared
with \(d\), and choose a smooth partition of unity \(\{\chi_j\}\) on
\(\supp\psi\), subordinate to disks \(B_R(c_j)\), with bounded overlap and
\[
 |\nabla^m\chi_j|\le C_mR^{-m},\qquad m=0,1,2.
\]
For each patch choose an outer source cut of radius comparable with \(d\),
containing \(B_{8R}(c_j)\) and disjoint from all spectator cuts.
Apply the exploration of \cite[Section~8.1]{StressPaper} inside this
outer cut, protecting \(B_{4R}(c_j)\).
The stress contour is the fixed circle
\(\Gamma_j=\partial B_{2R}(c_j)\), and the scalar point lies in
\(B_R(c_j)\).  Small enough regulators about every such scalar point
and every point of \(\Gamma_j\) lie inside the protecting disk.

The common-transcript statement in Lemma~\ref{lem:protected-sources}
therefore applies simultaneously to all these interventions.
At finite mesh, conditional on a transcript \(\tau\), the remaining cells
are independent fair cells.  The source component \(U_a(\tau)\) is simply
connected, contains \(B_{4R-Ca}(c_j)\), and has an even number \(N(\tau)\)
of active alternating tips.  Joining its arc partition to the stored
outside connections gives a completion map \(C_a(\tau)\) of norm at most
one.  These assertions, including the retained-edge convention and the
short access paths at the tips, are
\cite[Lemma~8.1 and Theorem~8.4(i)]{StressPaper}.
In particular both the law \(\Pi_a\) of the transcript and \(C_a(\tau)\)
are independent of \(z\) and of all the local regulator radii.

The spectator word gives a bounded exterior functional on the record at
the outer cut.  To see the bound before integration, first retain the
rows in its own disjoint source cuts.  Their scalar and angular row norms
are bounded by Theorem~\ref{thm:scalarrow} and
\cite[Theorem~9.1]{StressPaper}; the normalized density-root bounds are
Lemma~\ref{lem:parity-completion}.  The final parity and connectivity
completion is a contraction.  Thus the exterior functional has norm at
most a constant \(C_Y\), uniform in its remaining source regulators.
The cut scales here are fixed independently of \(R\).
It is enough to prove estimates for the local row after integrating
against \(\Pi_a\); exterior completion then multiplies them by \(C_Y\).

\emph{The regularized conditional identity.}
For a scalar radius \(r\), an angular radius \(s\), and a smooth test
\(\varphi\) supported in \(B_R(c_j)\), the regulated and tested row for \(\mathcal N_z\Eo\) is
\begin{align}
 \mathcal N^a_{r,s}[U_a;\varphi]
 ={}&\frac1{2\pi i}\oint_{\Gamma_j}
       \int \frac{\varphi(z)}{w-z}
        \E_{U_a}^a[
          \tau_{a,s,e}(w)\Eo_{a,r}(z)e_{\pi_{U_a}}]
                    \,d^2z\,dw\notag\\
 &-\frac23\int(\partial_z^2\varphi)(z)
        \E_{U_a}^a[\Eo_{a,r}(z)e_{\pi_{U_a}}]\,d^2z .
 \label{nf:eq:conditional-null}
\end{align}
The second line is integration by parts in the source coordinate.
The finite-mesh completion identity is exact for each expectation in
this formula.  Since the transcript and its completion map do not depend
on \(z\), it remains exact after testing, differentiation by duality,
and integration over the fixed contour:
the local tested row is
\[
 \int \mathcal N^a_{r,s}[U_a(\tau);\varphi]
                       C_a(\tau)\,\Pi_a(d\tau).
\]

\emph{Uniform passage to the finite-tip null identity.}
Call a transcript good when \(N(\tau)\le6\).
For \(0<\delta<R\), restrict first to good transcripts whose distinct
retained-edge marks are at Euclidean distance at least \(\delta\).
Write \(\operatorname{sep}_a\) for the minimum of these distances, with
value \(+\infty\) when fewer than two marks remain.
At fixed \(R,\delta\), every deterministic sequence of these domains
has a marked Carath\'eodory convergent subsequence, with a fixed number
and cyclic order of tips and distinct limiting prime ends.  The limiting
domain contains \(B_{4R}(c_j)\).
This is \cite[Lemma~8.3 and Theorem~8.4(iii)]{StressPaper}.

Keep $r,s>0$ fixed and consider a deterministic sequence of these
domains at meshes $a_n\downarrow0$.  Choose the marked-convergent
subsequence just described, with limit $U$, and identify its partition
coordinates by their cyclic labels.  For each $z$ in the support of
$\varphi$ and $w\in\Gamma_j$, Lemma~\ref{ward:local-joint} gives
convergence of the regulated stress--scalar row to its row in $U$;
the scalar-only statement gives the other term of
\eqref{nf:eq:conditional-null}.  The centers and every target remain
in the common protected interior.  At fixed radii the elementary
bounds $2r^{-5/4}/(es^2)$ and $2r^{-5/4}$ dominate the two regulated
rows.  Moreover $|w-z|\ge R$ on the contour and test support.
Bounded convergence therefore passes both the source integral and
the contour integral to the limit.  Since the partition space is
finite, this is convergence of the tested row in variation norm.

In the limiting domain, compare that fixed-radius tested row with
its source limit.  The contour kernel has uniformly bounded absolute
integral, so the scalar and joint Cauchy estimates give a difference
at most
\[
 C\left\{R^{-13/4}\|\varphi\|_{L^1}
            +R^{-5/4}\|\partial_z^2\varphi\|_{L^1}\right\}
 \left\{(r/R)^{11/15}+(s/R)^{1/4}\right\}.
\]
The source limit is zero by Proposition~\ref{prop:physical-null},
including the cases $k=0,2$; its conformal transport to $U$ follows
from the cancellation proved there.  The constant in the last bound
uses only the protected interior, so it is independent of $U$.

It follows that
\begin{align}
 \limsup_{a\downarrow0}
 \sup_{\substack{\tau:\ N(\tau)\le6\\
                         \operatorname{sep}_a(\tau)\ge\delta}}
 \|\mathcal N^a_{r,s}[U_a(\tau);\varphi]\|_{\var}
 \le C_{R,\varphi}
       \left\{(r/R)^{11/15}+(s/R)^{1/4}\right\}.
 \label{nf:eq:compact-null}
\end{align}
Indeed, if the left side exceeded this bound by a fixed amount,
choose meshes and transcript values attaining that excess up to a
smaller fixed error.  Their marked-convergent subsequence has tested
rows converging in variation norm to the fixed-radius row in $U$.
The preceding estimate for that row contradicts the excess.
This argument proves uniformity of the conditional row before its
exterior completion.  The maps $C_a(\tau)$ may vary arbitrarily:
$\|mC_a(\tau)\|_{\var}\le\|m\|_{\var}$ transfers the same estimate
without any assumption on their convergence.

It remains in this step to remove the separation restriction.
The local scalar and joint row bounds, using cuts of scale \(R\) inside
the protected disk, give
\begin{equation}\label{nf:eq:bad-norms}
 \|\langle\Eo(z)\rangle_U\|_{\var}\le CR^{-5/4},\qquad
 \|\langle T(w)\Eo(z)\rangle_{U}\|_{\var}
              \le CR^{-13/4},
 \quad z\in B_R(c_j),\ w\in\Gamma_j .
\end{equation}
Their upper-limit versions hold uniformly before the source radii are
removed.  A finite cover by disjoint scalar and stress cuts supplies
the same constants for all \(z,w\) in these sets.
No tip separation enters these bounds.
Since
\(\sup_z\oint_{\Gamma_j}|dw/(w-z)|\le C\), they imply
\[
 \limsup_{r,s\downarrow0}\limsup_{a\downarrow0}\sup_{U_a}
 \|\mathcal N^a_{r,s}[U_a;\varphi]\|_{\var}
 \le C\left\{
       R^{-13/4}\|\varphi\|_{L^1}
       +R^{-5/4}\|\partial_z^2\varphi\|_{L^1}\right\}
\]
uniformly over all residual domains.
The separation estimate
\cite[Theorem~8.4(ii)]{StressPaper} gives
\(\limsup_{a\downarrow0}\Pi_a(\operatorname{sep}_a<\delta)
\le C\delta/R\).
Multiply the last two bounds.  For fixed \(R\), their product tends to
zero as \(\delta\downarrow0\).
Equation \eqref{nf:eq:compact-null}, followed by this separation
exhaustion, proves that all good transcripts have zero total contribution.
The order is the mesh limit, removal of \(r,s\), and then
\(\delta\downarrow0\), with \(R\) fixed throughout.

\emph{Eight arms on the remaining transcripts.}
A bad transcript has \(N(\tau)\ge8\).
For this probability estimate only, fill the unexplored component with
its unconditioned colors.
Every surviving prefix is part of an original boundary-to-boundary
interface chord entering \(B_{4R+Ca}(c_j)\), and each original chord
has at most two endpoint prefixes.  At least four original chords
therefore enter that disk.

Retain the first incoming and last outgoing portions of each of four
such chords across the annulus between radii \(8R\) and a fixed fraction
of \(d\).  Orient a full chord with its open bank on the left.
After both retained portions are oriented from the inner circle to the
outer one, their left banks have opposite colors.  The banks chosen
from successive portions lie in distinct regions between the disjoint
interfaces.  They therefore give eight disjoint sampled arms, including
both colors; one-cell displacements are absorbed by fixed changes of
the annular radii.  This is the bank extraction of
\cite[Section~7.3]{StressPaper}, with four chords in place of three.
The polychromatic eight-arm exponent
\cite[Theorem~4, (9), and Remark~6]{SW} gives
\begin{equation}\label{nf:eq:bad}
 \limsup_{a\downarrow0}\Pi_a(N(\tau)\ge8)
 \le C_\zeta(R/d)^{21/4-\zeta},\qquad \zeta>0.
\end{equation}
These probabilities are taken in the original product law, with the
original transcript probabilities.  The bound is uniform over boundary colors
at the outer cut, since the annulus used here lies strictly inside that
cut and all its cells are sampled independently.

\emph{Summation over the source patches.}
Use \eqref{nf:eq:bad-norms} on a bad transcript, multiply by
\eqref{nf:eq:bad}, and take \(\varphi=\psi\chi_j\).
The contour contribution is bounded by
\[
 C_YC_\zeta(R/d)^{21/4-\zeta}R^{-13/4}
                       \|\psi\chi_j\|_{L^1}.
\]
For the derivative contribution, integration by parts in
\eqref{nf:eq:conditional-null} gives the bound
\[
 C_YC_\zeta(R/d)^{21/4-\zeta}R^{-5/4}
                 \|\partial_z^2(\psi\chi_j)\|_{L^1}.
\]

The bounded overlap and the derivative bounds for the partition of
unity give
\begin{equation}\label{nf:eq:partition}
 \sum_j\|\partial_z^2(\psi\chi_j)\|_{L^1}
 \le C\left(
   \|\nabla^2\psi\|_{L^1}
   +R^{-1}\|\nabla\psi\|_{L^1}
   +R^{-2}\|\psi\|_{L^1}\right),
\end{equation}
and \(\sum_j\|\psi\chi_j\|_{L^1}\le C\|\psi\|_{L^1}\).
Thus no additional power arises from the number of patches.
After taking the fixed-\(R\) limits and the compact exhaustion 
specified, only the bad-transcript contribution remains, and
\begin{equation}\label{nf:eq:residual}
 |\langle\mathcal N_z\Eo,Y;\psi\rangle|
 \le C_{\psi,Y,\zeta}R^{21/4-13/4-\zeta}
 =C_{\psi,Y,\zeta}R^{2-\zeta}.
\end{equation}
Choose \(0<\zeta<2\) and let \(R\downarrow0\).
This proves the holomorphic identity in \eqref{nf:eq:common-null}.
Complex conjugation proves the antiholomorphic identity with the same
estimates.
\end{proof}

\section{The disk response and the energy field}
\label{sec:energy-identification}

A nearby pair of density marks can first join at any of many annular
scales. Each scale changes the same local connection choice seen by a
small obstacle. The logarithm in the normalization of the microscopic energy \eqref{cf:eq:source} counts these contributions. Using a four-arm coupling, we compare the annular responses with the disk row \eqref{eq:scalar-row-definition} on the entire outgoing record. Testing at the three points in \eqref{cf:eq:three} determines their common coefficient up to a vanishing error.

\subsection{Local response and pivotality}\label{cf:subsec:pivotal}
Closing a region measures the dependence of connections on its colors.
For a single site this has a direct differential interpretation.
Let $\omega_v$ be the open indicator at a site $v$, and let
$\E_{\mathbf p}$ denote expectation for independent percolation with
site-open probabilities $\mathbf p=(p_w)_w$. At criticality the
one-site forcing source is $2\omega_v-1$. For an integrable observable
$Y$ whose rule is independent of $\mathbf p$,
\begin{equation}\label{cf:eq:single-site}
 \E[(2\omega_v-1)Y]
 =\frac12\{\E[Y\mid\omega_v=1]-\E[Y\mid\omega_v=0]\}
 =\frac12\left.
      \frac{\partial}{\partial p_v}\E_{\mathbf p}Y
   \right|_{\mathbf p\equiv1/2}.
\end{equation}
Indeed, conditioning on $\omega_v$ makes the expectation affine in
$p_v$, and differentiating gives the displayed difference. For a
connection event, the derivative is the probability that $v$ is
pivotal, meaning that changing only its color changes the event.
The shrinking-disk response is the corresponding geometric local
experiment. Integrating a field of dimension $y=5/4$ against area gives the
scaling exponent $2-y=3/4$, consistent with the pivotal-measure scaling and
its role in near-critical percolation \cite{GPS,NearCritical}.

For the comparison, fix an outgoing cut $D=B_d(z)$ and lattice centers
$z^a\to z$, with $0<a<1$. We use the marked pair row $\sigma_a^D$
and normalized energy row $\mathsf L_a^D$ from \eqref{cf:eq:row}.
All row differences are formed on the common finite-mesh record space
of Section~\ref{subsec:formal-records}. Lemma~\ref{lem:parity-completion}
gives the contraction under exterior completion, and
Theorem~\ref{thm:scalarrow} gives the disk-row bounds
\eqref{eq:scalar-input}.

The sharp four-arm estimate needed here is
\begin{equation}\label{cf:eq:arms}
 \alpha_4^a(s,t)\asymp(s/t)^{5/4},
 \qquad Ca\le s<t/C.
\end{equation}
In unit lattice coordinates let $P_4(n)$ be the alternating four-arm
probability from a fixed microscopic neighborhood to radius $n$.
Theorem~1.3 of \cite{DGLZ} gives $P_4(n)\asymp n^{-5/4}$, with
fixed changes of the endpoints absorbed by separation. By
quasi-multiplicativity, $\alpha_4^a(s,t)\asymp
P_4(t/a)/P_4(s/a)$, which proves both bounds in \eqref{cf:eq:arms}.
When $s$ is a fixed multiple of $a$ the denominator is of constant
order. This includes the innermost shell for the microscopic energy. We also use the bound
$C(s/t)^2$ for the probability of any of the finitely many
polychromatic six-arm patterns. The exponent $2$ is below the six-arm
exponent $35/12$ \cite[Theorem~4]{SW}. Fixed-factor changes of the
annular radii are absorbed into the constants. Arm separation and RSW
extensions are used as in \cite[Section~2.1 and Appendix~A.1]{GPS}.

\subsection{Annular contributions to the microscopic energy}\label{cf:subsec:localization}
The two marks either join before reaching the cut, or they leave it as
two odd components. Only the latter case can remember their separate
signs outside the source region.

For example, with two further marks $u,v$ outside $D$, the sign
average includes configurations in which $z^a-a$ and $u$ belong to
one open cluster and $z^a+a$ and $v$ to another, together with the
interchanged pairing. These contributions survive centering because
$u$ and $v$ are then in different clusters. For the disk regulator,
the sign average is
\[
 \E[\Eo_{a,r}(z)S_a(u)S_a(v)\mid\text{colors}]
 =\Eo_{a,r}(z)\one_{\{u\leftrightarrow v\}}.
\]
The marked row keeps all these possibilities until the surrounding
cut. The estimate below shows that the additional outgoing odd
components disappear under the energy normalization.

Choose dyadic radii $r_m=2^m(4a)$ up to a last radius in $[d/8,d/4]$.
Let $A_1$ be the event that $z^a-a$ and $z^a+a$ are connected inside
$B_{r_1}(z^a)$. For $m\ge2$, let $A_m$ be their connection inside
$B_{r_m}(z^a)$ but not inside
$B_{r_{m-1}}(z^a)$. Put $p_m=\Prob(A_m)$ and
\begin{equation}\label{cf:eq:shellrow}
 \rho_m^{a,D}
 =\E\big[(\one_{A_m}-p_m)\delta_{\mathcal R_D}\big],
\end{equation}
where $\mathcal R_D$ is the unmarked outgoing record and $\delta_s$
denotes unit mass at a record $s$.

\begin{lemma}[Localization and uniform shell bound]\label{cf:lem:localization}
There is a remainder $W_a^D$ such that
\begin{equation}\label{cf:eq:localization}
 \sigma_a^D-p_\infty\nu_0^{a,D}
 =\sum_m\rho_m^{a,D}+W_a^D,
 \qquad \|W_a^D\|_{\var}\le C(a/d)^y.
\end{equation}
Every shell satisfies
\begin{equation}\label{cf:eq:shellbound}
 \|\rho_m^{a,D}\|_{\var}\le Ca^yd^{-y}.
\end{equation}
The bounds hold uniformly under bounded exterior completion and under
fixed frontier occupations at the outgoing cut.
\end{lemma}
\begin{proof}
First cut at the last dyadic radius, which is comparable with $d$ and
lies strictly inside $D$. If the marks join there, their two parity
labels cancel and the row is the unmarked row weighted by
$\sum_m\one_{A_m}$. If they remain in different components and one
component dies before this cut, parity kills the contribution. The
remaining positive marked row has two distinct open components
reaching the cut. The two open paths and a closed separator on each
side give four alternating arms from a fixed multiple of $a$ to a
fixed fraction of $d$. Its total mass is at most $C\alpha_4^a(a,d)$.

The centering difference
$p_\infty-\sum_mp_m$ requires the same two distinct internal
components to reach this cut. It has the same bound. Completing the
inner cut to $D$ contracts both errors, proving
\eqref{cf:eq:localization} by \eqref{cf:eq:arms}.

For a shell of radius $r=r_m$, let $X=\one_{A_m}-p_m$.
Close a slightly larger disk, say $B_{2r}$, while keeping every
outside color fixed. Since $X$ is centered and supported in $B_r$,
\[
 \rho_m^{a,D}
 =\E\big[X(\delta_{\mathcal R_D}
            -\delta_{\mathcal R_D^{\mathrm{closed}\ B_{2r}}})\big].
\]
If the all-open and all-closed fillings of $B_{2r}$ give the same
frontier partition, every filling gives that partition. Otherwise
there are four alternating arms from scale $2r$ to a fixed fraction
of $d$. This exterior event is independent of $X$. The difference of
two delta records has norm at most two, and
$\E|X|=2p_m(1-p_m)\le2p_m$. Moreover $A_m$ requires four arms from
scale $a$ to $r/2$, so $p_m\le C\alpha_4^a(a,r)$.
Quasi-multiplicativity, with fixed annular gaps, gives
\[
 \|\rho_m^{a,D}\|_{\var}
 \le Cp_m\alpha_4^a(r,d)
 \le C\alpha_4^a(a,d)\le Ca^yd^{-y}.
\]
For the last few shells, use an interior cut at a fixed fraction of
$d$ and completion, or the direct bound $2p_m$; the radii are then
comparable with $d$. The first fixed number of lattice shells is
handled by $p_m\le1$ and the same exterior four-arm bound.
\end{proof}

There are $O(1+\log(d/a))$ shells. Lemma~\ref{cf:lem:localization}
therefore implies
\begin{equation}\label{cf:eq:energybound}
 \|\mathsf L_a^D\|_{\var}
 \le Cd^{-y}\frac{1+\log(d/a)}{|\log a|}.
\end{equation}
In particular, the normalized marked remainder in
\eqref{cf:eq:localization} has norm $O(d^{-y}/|\log a|)$.

\subsection{Comparison in a quad}\label{cf:subsec:quad}
Four alternating boundary faces leave one unresolved question: whether
the two open faces are joined. Centering makes every local source act
on this same binary choice.

Let $Q$ be a simply connected lattice domain with four alternating
boundary faces, in the convention of \cite[Section 3]{GPS},
containing $B_b(z^a)$. Let $U_Q$ be the indicator of
the connection of its two open faces. For $s<b/100$, define
$A_Q(s)$ to be the event, measurable from the colors outside $B_s$,
that the all-open filling of
$B_s$ gives $U_Q=1$ and the all-closed filling gives $U_Q=0$.
Planar duality identifies $A_Q(s)$ with the four alternating face
connections to the target. Define the lost-crossing probability
\begin{equation}\label{cf:eq:qdefinition}
 q_Q^a(s)=\E U_Q-\E U_Q^{\mathrm{closed}\ B_s}
          =\Prob(A_Q(s),U_Q=1).
\end{equation}
Take $Q_0$ to be the square of radius one about the origin with
left and right open sides. Translate the reference experiment by
the lattice center $z^a$, preserving its orientation. We take $0<b\le1$.
All comparisons below use the same mesh and target shape in $Q$ and
$Q_0$.

\begin{lemma}[Buffered source comparison]\label{cf:lem:quadsource}
There are constants $C,\kappa>0$ such that the following holds for
$Ca<r<b/C$. If $A$ depends only on the colors in $B_r$, $p=\Prob(A)$,
and
\[
 b_{a,r}=\Prob(A\mid A_{Q_0}(2r),U_{Q_0}=1)-p,
\]
then $|b_{a,r}|\le Cp$ and
\begin{equation}\label{cf:eq:quadsource}
 \left|\E[(\one_A-p)U_Q]-b_{a,r}q_Q^a(2r)\right|
 \le Cp(r/b)^\kappa q_Q^a(2r).
\end{equation}
The constants are independent of the separation of the four outer tips.
\end{lemma}
\begin{proof}
Closing $B_{2r}$ leaves an observable measurable outside the support
of $A$. Centering and \eqref{cf:eq:qdefinition} give the exact identity
\begin{equation}\label{cf:eq:quadexact}
 \E[(\one_A-p)U_Q]
 =q_Q^a(2r)
   \big[\Prob(A\mid A_Q(2r),U_Q=1)-p\big].
\end{equation}
We compare the conditional probabilities with an error proportional to $p$.

Let $g$ be four stopped faces surrounding the square of radius $64r$ about the source, and let $U_g$ be the open-face crossing of the remaining quad. Write $A_g(2r)$ for extension of the four prescribed colors to the round target $B_{2r}$. Under the ordinary interior product law consider first the event of extension to the enclosing square of radius $2r$. Conditional on this event, the strong separation lemma \cite[Lemma~3.3]{GPS} gives a fixed positive probability that the four interfaces first hit the square of radius $12r$ at points separated by a fixed fraction of $r$. From such a stopped configuration, RSW crossings in disjoint corridors bring all four colors to the round target, and an open crossing inside the target joins the two open arms. The ratios of the radii are fixed, so this prescription costs at most a constant factor. It implies the original extension to the square of radius $2r$, hence its probability conditional on that extension is at least its ordinary probability given the stopped faces. Extension to the round target implies extension to the enclosing square. Dividing by the round-target probability therefore gives, uniformly even for initially crowded $g$,
\begin{equation}\label{cf:eq:lowercrossing}
 \Prob(U_g=1\mid A_g(2r),g)\ge c>0.
\end{equation}
The four-arm event $A_g(2r)$ is measurable outside
$B_{2r}$, whereas $A$ is supported in $B_r$. Before conditioning on
$U_g$, independence therefore gives $\Prob(A\mid A_g(2r),g)=p$.
By \eqref{cf:eq:lowercrossing},
\begin{equation}\label{cf:eq:raredomination}
 \Prob(A\mid A_g(2r),U_g=1,g)\le c^{-1}p.
\end{equation}

Write \(S_t\) for the square of radius \(t\) about the lattice center (in the maximum norm), and put \(L=64r\), \(R=b/4\). Increase the absolute buffer constant so that \(100a<10L<12L<R\) and there is room for the fixed-ratio annuli used below. We first stop at a square to use the coupling theorem, then continue to the round target \(B_{2r}\).

Here is the form of the coupling that we use. For four alternating faces \(\Theta\) around \(S_R\), let \(F_\Theta(L)\) require that each face has an arm of its own color to \(S_L\), and let \(U_\Theta\) indicate that the two open faces are connected. In the reference square $Q_0$ write $F_0(L)$ for the corresponding arm event and keep $U_{Q_0}$ for its crossing. Under the two laws
\[
 \Prob_\Theta(\,\cdot\mid F_\Theta(L),U_\Theta=1),
 \qquad \Prob_0(\,\cdot\mid F_0(L),U_{Q_0}=1),
\]
Garban, Pete and Schramm \cite[Proposition~3.1 and Remark~3.2]{GPS} give a coupling for which
\[
 \Prob_{\rm coup}\{\text{the induced four faces at }S_L
              \text{ agree, with their colors}\}
 \ge 1-(L/R)^\kappa .
\]
Both squares have the same lattice center, and the open-face crossing is selected in both laws. In a general \(Q\), expose the four boundary interfaces to their first hits of \(S_R\). On the event of extension to \(S_L\) all four reach this cut. Their banks give the alternating faces around \(S_R\). Given this stopped exploration, the unexplored cells have product law before extension and the crossing are imposed. Thus the conditional law in \(Q\) is a mixture of the first laws in the display, with the face distribution under that conditioning. The coupling bound is uniform in \(\Theta\), so integrating it against this distribution preserves the bound.

To continue from \(S_L\) to \(B_{2r}\), let \(g\) record the four stopped interfaces at \(S_L\) through their induced colored boundary and the remaining quad. Under the ordinary interior law \(\Prob_g\), write \(U_g\) for the open-face crossing. Let \(\mu_Q\) and \(\mu_0\) be the laws of these records under the preceding square-target conditionings. The unexplored filling given \(g\) has law \(\Prob_g(\,\cdot\mid U_g=1)\). This follows by revealing the interfaces from the outside: their banks carry the four prescribed connections to the cut, and the remaining crossing is decided inside. The same stopping construction underlies the coupling in \cite[proof of Proposition~3.1]{GPS}. Consequently, with
\[
 w(g)=\Prob_g(A_g(2r)\mid U_g=1),\qquad
 Z_j=\int w(g)\,\mu_j(dg)\quad (j=Q,0),
\]
Bayes' rule gives the law of the record conditional on reaching the round target and on the crossing:
\[
 \mu_j^{\rm round}(dg)=\frac{w(g)}{Z_j}\,\mu_j(dg).
\]
Given this record, the inner filling has law \(\Prob_g(\,\cdot\mid A_g(2r),U_g=1)\). In particular the weight and the conditional filling agree whenever the colored faces agree.

Both \(Z_j\) are bounded below by an absolute constant. To see this, expose the interfaces to \(S_{6L}\) under the conditioning that they reach \(S_L\) and that the crossing occurs. With radii \(L,6L,R\), the crossing-conditioned form of strong separation \cite[Lemma~3.3]{GPS} gives a fixed positive chance that the four endpoints there are separated by a fixed fraction of \(L\). From these landings, separated crossings of fixed-aspect rectangles carry the four colors to \(B_{2r}\) and join the two open arms inside it with probability bounded below under the ordinary remaining law. These prescriptions imply the conditioning at \(S_L\), so dividing by its conditional probability, which is at most one, preserves that lower bound. The argument uses only the fixed ratio \(L/(2r)\).

Let \(\xi\) be the subprobability law of the common record on the matching event of the square coupling, and let \(\delta\le (L/R)^\kappa\) be the failure probability. Each \(\mu_j-\xi\) is positive with mass \(\delta\). Since \(0\le w\le1\), a common submeasure of the two round-target laws and a bound on its missing mass are
\[
 \frac{w\,\xi}{\max(Z_Q,Z_0)},\qquad
 1-\frac{\int w\,d\xi}{\max(Z_Q,Z_0)}
 \le \frac{\delta}{\max(Z_Q,Z_0)}\le C(r/b)^\kappa .
\]
Couple this common part identically, and couple the residual record laws before drawing either inner filling. On the common part use the same filling. On the residual part each conditional probability of \(A\) is at most \(c^{-1}p\) by \eqref{cf:eq:raredomination}, uniformly in the record. Thus the two probabilities of \(A\), conditional on extension and the crossing, differ by at most \(Cp(r/b)^\kappa\). The same domination in the reference square gives \(|b_{a,r}|\le Cp\). Substitution in \eqref{cf:eq:quadexact} proves \eqref{cf:eq:quadsource}.
\end{proof}

\begin{lemma}[A ratio comparison at a fixed radius]\label{cf:lem:ratio}
For $Ca<s<\rho/C$ and $C\rho<b$, uniformly in the quad $Q$,
\begin{equation}\label{cf:eq:ratio}
 \frac{q_Q^a(s)}{q_{Q_0}^a(s)}
 =\frac{q_Q^a(\rho)}{q_{Q_0}^a(\rho)}
       \big[1+O((\rho/b)^\kappa)\big].
\end{equation}
If the numerator vanishes, the corresponding comparison is read in
its undivided form.
\end{lemma}
\begin{proof}
Write \(d_j(t)=q_j^a(t)\) for \(j=Q,Q_0\), and suppose first that \(d_Q(\rho)>0\). Extension to the smaller target entails extension to the larger one. Equation~\eqref{cf:eq:qdefinition} therefore gives
\[
 d_j(s)=d_j(\rho)h_j,\qquad
 h_j=\Prob\bigl(A_j(s)\mid A_j(\rho),U_j=1\bigr).
\]
Apply the stopped-face comparison in the proof of Lemma~\ref{cf:lem:quadsource} with its target radius \(2r\) replaced by \(\rho\). In particular one can stop at \(S_{32\rho}\). The two record laws conditional on \(A_j(\rho),U_j=1\) then share a common part of mass at least \(1-C(\rho/b)^\kappa\). On that part the colored faces specify the same continuation law, and identical inner fillings give the same indicator of extension to \(s\).

On the remaining part, any such extension requires four alternating arms between \(B_s\) and \(\partial B_{\rho/2}\). Given a stopped record \(g\), this latter event uses only cells inside \(B_{\rho/2}\), whereas \(A_g(\rho)\) uses only the exterior of \(B_\rho\). Under the ordinary filling their probabilities factor. Conditioning also on \(U_g=1\) costs at most the reciprocal of the constant in \eqref{cf:eq:lowercrossing}. Fixed changes of radius cost a bounded factor by arm separation. Multiplication by the residual mass gives
\[
 |h_Q-h_{Q_0}|\le C\alpha_4^a(s,\rho)(\rho/b)^\kappa .
\]
In the reference square, separation and RSW give \(d_{Q_0}(t)\asymp\alpha_4^a(t,1)\): the separated arms can be connected to the four prescribed sides and the open pair joined inside the target at a bounded cost. The reverse bound follows from the necessary four arms. Quasi-multiplicativity now gives \(h_{Q_0}=d_{Q_0}(s)/d_{Q_0}(\rho)\ge c\alpha_4^a(s,\rho)\). Dividing the preceding difference estimate by \(h_{Q_0}\) and substituting in the two factorizations proves \eqref{cf:eq:ratio}, uniformly over the indicated meshes and radii. If \(d_Q(\rho)=0\), nesting also gives \(d_Q(s)=0\), which proves the undivided comparison. A related relative arm estimate is given in \cite[Proposition~3.9]{DGLZ}.
\end{proof}

\subsection{The complete outgoing record}\label{cf:subsec:records}
The outer boundary may carry many different connections. Revealing
the configuration toward a protected inner disk leaves a single local
connection choice whenever four tips reach that disk. The cases with
more tips require extra long arms and have a smaller contribution.

\begin{proposition}[Uniform projection of a shell]\label{cf:prop:projection}
Fix $\rho\ll b\ll d$, with $b\le1$. For every shell with $Ca<r_m<\rho/C$ there
is a number $c_{a,m,\rho}$, independent of the exterior record, with
$|c_{a,m,\rho}|\le C$, such that
\begin{align}\label{cf:eq:projection}
 \|a^{-y}\rho_m^{a,D}-c_{a,m,\rho}R_\rho^{a,D}\|_{\var}
 \le Cd^{-y}\big[(\rho/b)^\kappa+(b/d)^{3/4}\big].
\end{align}
The bound holds for all sufficiently fine meshes, with fixed-factor
changes of the protective radii. In particular it holds in mesh upper limits uniformly over
frontier occupations.
\end{proposition}
\begin{proof}
Protect $B_b(z^a)$ and use the exploration of
Lemma~\ref{lem:protected-sources} and
Section~\ref{sec:null-localization}, completing every component
separated from this disk. The transcript queries only outside colors. Its law is the same
for $X_m=\one_{A_m}-p_m$ and for either disk intervention. The
remaining target component contains the protected disk, has independent
fair colors, and has an even number $N$ of active alternating tips.
All original labels and exterior identifications are restored by the
same completion map of norm at most one. In particular $X_m$ remains
centered under every conditional interior law.

For $N=0$ or $2$ there is at most one open boundary face. Its frontier
labels are connected through its revealed boundary path. The outgoing
partition is independent of the inner filling, so both centered rows
vanish. For $N=4$ the remaining component is an ordinary quad $Q$,
and its completed record is
\[
 \delta_{s_0}+U_Q(\delta_{s_1}-\delta_{s_0}),
 \qquad \|\delta_{s_1}-\delta_{s_0}\|_{\var}\le2.
\]
If the outside wiring identifies $s_0$ with $s_1$, both responses
vanish on this transcript. The exploration leaves the final connection choice unconditioned.

Apply Lemmas~\ref{cf:lem:quadsource} and~\ref{cf:lem:ratio}, with
$s=2r_m$. They compare the shell row with the radius-$\rho$ disk row
using the same scalar coefficient for every quad:
\begin{equation}\label{cf:eq:coefficient}
 c_{a,m,\rho}
 =a^{-y}\rho^y
   \frac{\E_{Q_0}[(\one_{A_m}-p_m)U_{Q_0}]}
        {q_{Q_0}^a(\rho)}.
\end{equation}
The uniform shell bound in the unit reference quad and
$q_{Q_0}^a(\rho)\ge c\rho^y$ imply $|c_{a,m,\rho}|\le C$.
The latter lower bound follows from separation, RSW, and the sharp
four-arm bound \eqref{cf:eq:arms}.

Keep the original transcript probabilities when summing the errors,
and sum only over transcripts with $s_1\ne s_0$. For these transcripts,
loss of the residual crossing on deleting $B_s$ changes the original
outgoing record. If $\Pi$ denotes the transcript law, then
\[
 \int_{\{N=4,\ s_1\ne s_0\}}q_Q^a(s)\,d\Pi
 \le\Prob(\mathcal R_D\ne
             \mathcal R_D^{\mathrm{closed}\ B_s})
 \le C\alpha_4^a(s,d).
\]
The last event requires four arms from $s$ to a fixed fraction of
$d$. Transcripts with $s_1=s_0$ contribute zero before taking norms.
Using $\|\delta_{s_1}-\delta_{s_0}\|_{\var}\le2$, the error from
the four-tip transcripts is at most
\[
 Cp_m\alpha_4^a(r_m,d)(\rho/b)^\kappa
 \le Ca^yd^{-y}(\rho/b)^\kappa.
\]

If $N\ge6$, at least three original boundary chords enter the
protecting disk. The bank extraction in Section~\ref{sec:null-localization}
gives six polychromatic arms in an annulus between scale $b$ and a
fixed fraction of $d$. Thus its transcript probability is at most
$C(b/d)^2$, by the six-arm bound stated above. In an inner cut of scale $b$, the shell bound
is $Ca^yb^{-y}$, uniformly in the residual domain and its boundary
colors. Completion contracts it. The contribution from these transcripts is at most
\[
 Ca^yb^{-y}(b/d)^2
 \le Ca^yd^{-y}(b/d)^{2-y}
 =Ca^yd^{-y}(b/d)^{3/4}.
\]
The normalized disk row has the corresponding conditional bound
$Cb^{-y}$, from the four-arm influence estimate. Since
$|c_{a,m,\rho}|\le C$, its contribution from these transcripts has the same
bound after normalization.

All bounds hold at the common mesh and are preserved by exterior
completion. The constants are uniform in the number and separation of the
original frontier labels.
Combining the two estimates proves \eqref{cf:eq:projection}.
\end{proof}

\subsection{Logarithmic averaging and normalization}
\label{cf:subsec:calibration}
Each annular response has now been reduced to the same disk experiment.
The remaining scalar coefficient is determined by the correlation with
two distant density marks.

\begin{proof}[Proof of Theorem~\ref{thm:energy-identification}]
Fix $\rho\ll b\ll d$, with $b\le1$. In
\eqref{cf:eq:localization}, omit the fixed number of first lattice
shells and all shells with $r_m\ge\rho/C$. Their number is
$O(1+\log(d/\rho))$, independently of $a$. By
\eqref{cf:eq:shellbound}, their contribution after division by
$a^y|\log a|$ tends to zero. The marked remainder in
\eqref{cf:eq:localization} has the same vanishing normalized bound.

Sum Proposition~\ref{cf:prop:projection} over the remaining shells.
Their number divided by $|\log a|$ is bounded. Thus the real numbers
\[
 c_{a,\rho}=\frac1{|\log a|}
       \sum_{m:\,Ca<r_m<\rho/C}c_{a,m,\rho}
\]
are bounded, and
\begin{equation}\label{cf:eq:averaged}
 \limsup_{a\downarrow0}
 \|\mathsf L_a^D-c_{a,\rho}R_\rho^{a,D}\|_{\var}
 \le Cd^{-y}\big[(\rho/b)^\kappa+(b/d)^{3/4}\big].
\end{equation}
Set $b=\sqrt{\rho d}$. For sufficiently small $\rho$, this choice
satisfies the separation conditions, and the right-hand side tends to
zero as $\rho\downarrow0$.

The reference quad, its orientation, the radii
$r_m=2^m(4a)$ and the constants in the summation range are common
to every cut. In particular the numbers $c_{a,\rho}$ above are the
same for $D$ and the reference cut $D_*=B_{1/2}(0)$.
Let $F_a$ complete the reference cut with those two density roots.
Independent root disks and Lemma~\ref{lem:parity-completion} give
$\sup_a\|F_a\|_\infty<\infty$ for all sufficiently small meshes.
The fixed-hole theorem of Paper~I gives the mesh limit of
$R_\rho^{a,D_*}(F_a)$ at fixed $\rho$. The scalar estimate
\eqref{eq:scalar-input} and the positive plane calibration then give
\[
 \lim_{\rho\downarrow0}\lim_{a\downarrow0}
 R_\rho^{a,D_*}(F_a)=D_{\rm pair}>0.
\]
At the common mesh, $\mathsf L_a^{D_*}(F_a)=k_aD_{\rm pair}$ by
definition. Thus
\begin{align*}
 D_{\rm pair}|k_a-c_{a,\rho}|
 &\le |(\mathsf L_a^{D_*}-c_{a,\rho}R_\rho^{a,D_*})(F_a)|\\
 &\quad+|c_{a,\rho}|\,|R_\rho^{a,D_*}(F_a)-D_{\rm pair}|.
\end{align*}
Taking the mesh upper limit and then letting $\rho\downarrow0$ gives
\begin{equation}\label{cf:eq:coefficient-limit}
 \lim_{\rho\downarrow0}\limsup_{a\downarrow0}|k_a-c_{a,\rho}|=0 .
\end{equation}
Equations~\eqref{cf:eq:averaged} and \eqref{eq:scalar-input} now give
\eqref{cf:eq:identification} on the original cut. Boundedness of
$k_a$ follows directly from \eqref{cf:eq:energybound} on the reference
cut. To see its sign, number the two microscopic sites $1,2$ and the
remote roots $3,4$. Write $A=\{1\leftrightarrow2\}$,
$B=\{3\leftrightarrow4\}$, and $P_{ij|kl}$ for the probability of
the indicated exact partition of four open marks. Sign averaging gives
\[
 \E[S_1S_2S_3S_4]-\Prob(A)\Prob(B)
 =\operatorname{Cov}(\one_A,\one_B)+P_{13|24}+P_{14|23}.
\]
The common-cluster and $12|34$ events together constitute $A\cap B$.
The covariance is nonnegative by Harris--FKG, and all normalization
factors are positive. This proves $k_a\ge0$.

For finitely many disjoint source cuts, the local rows form a tensor
product before their common exterior completion. Expand the difference
of two such products by replacing one factor at a time. The variation
norm of each term is bounded by the norm of its differing factor times
the norms of the other factors. These are uniformly bounded by
\eqref{cf:eq:energybound}, \eqref{eq:scalar-input}, and the density
and stress bounds of Lemma~\ref{lem:parity-completion} and
Section~\ref{subsec:formal-stress}. Completion contracts the product.
Fix the spectator regulators first. By \eqref{cf:eq:identification},
replace each microscopic energy row by $k_a R_\rho^{a,D}$ with vanishing
error in the mesh upper limit followed by $\rho\downarrow0$.
The resulting product has the single scalar factor $k_a^m$. At fixed
$\rho$ the remaining disk correlation has its fixed-hole mesh limit,
so the error made by taking that limit is bounded by
$(\sup_a k_a)^m$ times the disk approximation error. The scalar Cauchy
bound removes $\rho$. Removing the spectator regulators by the same
bounds proves the comparison with the coefficient $k_a^m$ through the
whole mesh sequence. Taking $k_{a_j}\to k$ gives
\eqref{cf:eq:joint-identification}. The local estimates
are uniform on compact separated configuration sets, so integration
against smooth source tests gives the same identification in the
source-distribution convention of Section~\ref{subsec:formal-stress}.
\end{proof}

\paragraph{The annular sum in the reference square.}
To measure the same coefficient with a crossing, define
\[
 t_{a,m}=a^{-y}\E_{Q_0}[(\one_{A_m}-p_m)U_{Q_0}],\qquad
 H_0=\lim_{\rho\downarrow0}\lim_{a\downarrow0}
              \rho^{-y}q_{Q_0}^a(\rho).
\]
The fixed four-tip calibration \eqref{sc:quad-calibration} gives
$0<H_0<\infty$. Applying the shell bound to an interior cut of fixed
radius and then completing to the crossing gives $|t_{a,m}|\le C$
for $r_m<r_0$, with $r_0$ any sufficiently small fixed radius.
In particular
\begin{equation}\label{cf:eq:cesaro}
 k_a-\frac{1}{H_0|\log a|}
           \sum_{m:\,r_m<r_0}t_{a,m}\longrightarrow0 .
\end{equation}
Indeed, by \eqref{cf:eq:coefficient} the truncated sum over
$Ca<r_m<\rho/C$, divided by $|\log a|$, equals
$c_{a,\rho}\rho^{-y}q_{Q_0}^a(\rho)$. For fixed $\rho$ the
additional shells at both ends contribute at most
$C(1+|\log(\rho/r_0)|)/|\log a|$. Take the mesh upper limit
first and use \eqref{cf:eq:coefficient-limit} as $\rho\downarrow0$.
This proves \eqref{cf:eq:cesaro} in the stated order of limits.

There is also a nonnegative decomposition of the \emph{sum} in
\eqref{cf:eq:cesaro}. Let $M$ be the last index with $r_M<r_0$.
The union of $A_1,\ldots,A_M$ is the increasing event $A^{(M)}$ that
the two sites join in $B_{r_M}$. Thus $a^y\sum_{m\le M}t_{a,m}=
\operatorname{Cov}(\one_{A^{(M)}},U_{Q_0})$. Reveal the colors in
$B_{r_1}$ and then in the successive disjoint dyadic shells; write
$\mathcal F_j$ for the colors revealed through shell $j$, with
$\mathcal F_0$ trivial. Set
$P_j=\E[\one_{A^{(M)}}\mid\mathcal F_j]$ and
$Q_j=\E[U_{Q_0}\mid\mathcal F_j]$. Since $P_M=\one_{A^{(M)}}$,
martingale orthogonality gives
\[
 a^y\sum_{m\le M}t_{a,m}
 =\sum_{j=1}^M \E\!\left[
        \operatorname{Cov}(P_j,Q_j\mid\mathcal F_{j-1})\right].
\]
Given $\mathcal F_{j-1}$, both functions increase in the fresh
colors. Harris--FKG makes each term nonnegative. For $j\ge2$ the
oscillation of $P_j$ in those colors vanishes unless the two
microscopic components are distinct and both reach the preceding
cut, an event of probability at most $C(a/r_{j-1})^y$ by the
four-arm argument of Lemma~\ref{cf:lem:localization}. For $j=1$
use the bound one. The oscillation of $Q_j$ is at most $C r_j^y$:
couple the same unrevealed exterior in the two fillings. A change
in the crossing requires four alternating arms outside $B_{r_j}$
to a fixed macroscopic distance. The product of the two oscillations
bounds the conditional covariance, so the expectation of each term
is at most $Ca^y$. This gives nonnegativity and an upper bound on the
scale contributions under the original product measure.

\paragraph{Correlations containing only microscopic energies.}
Let $V_i=S_a(z_i^a-a)S_a(z_i^a+a)-p_\infty$ at fixed distinct
centers in the plane. For each fixed $m\ge2$ one has
\begin{equation}\label{cf:eq:pure}
 \left|\E\prod_{i=1}^m V_i\right|
 \le C a^{my}(1+|\log a|)^{m-1}.
\end{equation}
To see this, choose disjoint fixed source cuts and write the raw row
in slot $i$ as $U_i+W_i$ by \eqref{cf:eq:localization}, where
$U_i=\sum_n\rho_n^{a,D_i}$. Each $U_i$ has zero total mass and
carries only zero parities. Its norm is at most
$C a^y(1+|\log a|)$, and $\|W_i\|_{\var}\le C a^y$.
Expand the tensor product over all subsets $J\subseteq\{1,\ldots,m\}$,
placing $W_i$ in slots $i\in J$. With no spectators the exterior
functional equals one on every entirely unmarked tuple, for every
exterior coloring. The $J=\varnothing$ term is therefore zero.
By contraction each remaining term has absolute value at most
$C a^{my}(1+|\log a|)^{m-|J|}$, which proves \eqref{cf:eq:pure}.
For two centers this is $O(a^{5/2}(1+|\log a|))$. Dividing by
$a^{my}|\log a|^m$ proves vanishing along the full mesh sequence.
For one center the expectation is zero by definition. These are the
pure-energy limits in Camia and Feng \cite[(1.10), (1.12)]{CFEnergy}.

\subsection{Signed connection events}
\label{subsec:energy-comparison}

Two source regions can form successive bottlenecks, or they can lie on
alternative routes between the same marks. Centering records these two
possibilities with opposite signs. Lemma~\ref{cf:lem:localization}
reduces products of microscopic energies to centered internal-connection
indicators in the complete-record norm, including their joint action
on separated spectators. The following identity describes the exterior
completion of two such local sources.

\begin{proposition}[Two-region centering]
\label{prop:two-region-centering}
Consider independent site percolation at a fixed mesh, two disjoint
sets of sites $D_1,D_2$, and two marked sites outside them. Let $C$ be
the event that the marked sites are connected, let $C_i$ be the event
that a connection exists avoiding $D_i$, and let $C_{12}$ be the event
that a connection exists avoiding $D_1\cup D_2$.
For $i=1,2$, let $X_i$ be a bounded function of the colors in $D_i$
with $\E X_i=0$. Then
\begin{equation}\label{eq:two-region-centering}
 \E[X_1X_2\one_C]
 =\E\!\left[X_1X_2
   \left(\one_{C\setminus(C_1\cup C_2)}
        -\one_{(C_1\cap C_2)\setminus C_{12}}\right)\right].
\end{equation}
\end{proposition}

\begin{proof}
The inclusions $C_{12}\subseteq C_1\cap C_2\subseteq C$ give
\[
 \one_C-\one_{C_1}-\one_{C_2}+\one_{C_{12}}
 =\one_{C\setminus(C_1\cup C_2)}
  -\one_{(C_1\cap C_2)\setminus C_{12}}.
\]
The product $X_2\one_{C_1}$ depends only on colors outside $D_1$.
Independence and $\E X_1=0$ therefore give
$\E[X_1X_2\one_{C_1}]=0$. Interchanging the indices gives
$\E[X_1X_2\one_{C_2}]=0$. The same argument applies to $C_{12}$.
Multiply the indicator identity by $X_1X_2$ and take expectations.
\end{proof}

The event $(C_1\cap C_2)\setminus C_{12}$ occurs when one path avoids
the first disk and another avoids the second, while every path meets
their union. Counting paths that avoid the two disks separately
therefore requires the subtraction in \eqref{eq:two-region-centering}.

Camia and Feng state that the normalized correlations of $\ell\ge1$ energies and $2k\ge2$ densities converge to strictly positive limits at all distinct points \cite[Theorem~1.4, (1.9), (1.11)]{CFEnergy}. Our comparison is independent of those assertions. For $\ell=k=1$, our normalization multiplies their two density factors by the fixed positive constant $c_\Phi^2$. Since the reference disk amplitude $D_{\rm pair}$ in \eqref{cf:eq:three} is positive, their (1.9) at the reference triple amounts to convergence of $k_a$ to a strictly positive limit. Conversely, such convergence would give the three-point formula at every separated triple by Theorem~\ref{thm:energy-identification} and \eqref{eq:three-input}.

For $\ell=2$, $k=1$, Theorem~\ref{thm:energy-identification} gives $k_a^2\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle+o(1)$. At a fixed configuration where the disk correlation is negative, the upper limit of this expression is at most zero, whether or not $k_a$ converges. Section~\ref{cf:subsec:sign} exhibits such configurations. This excludes the strictly positive limit asserted in \cite[(1.11), (3.37)]{CFEnergy} in this case. The difference arises at their (3.32): the successive-bottleneck calculation omits the alternative-route term in \eqref{eq:two-region-centering}.

For $m$ disjoint disk targets with radii $r_i$, let $C_J$ mean
that a path between the two roots avoids every target indexed by
$J\subseteq\{1,\ldots,m\}$, with $C_\varnothing=C$. Expanding the
forcing weights of \eqref{eq:source} on the common configuration gives
the full finite-mesh formula
\[
 \frac{\E[\prod_{i=1}^m\Eo_{a,r_i}(z_i)\,\Phi_a(u)\Phi_a(v)]}
      {\E[\Phi_a(u)\Phi_a(v)]}
 =\left(\prod_{i=1}^m r_i^{-y}\right)
       \sum_{J\subseteq\{1,\ldots,m\}}(-1)^{|J|}\Prob_a(C_J\mid C).
\]
Indeed, forcing precisely the disks in $J$ closed gives $C_J$.
At fixed radii each term has a density mesh limit by Paper~I.
The joint scalar row bounds and multilinear completion then give
the limit of the signed sum after radius normalization. For centered
internal functions $X_i$, the corresponding centered expectation is
$\E[(\prod_i X_i)\sum_J(-1)^{|J|}\one_{C_J}]$ because every
nonempty $J$ leaves at least one of the centered factors independent
of the other factors and of $\one_{C_J}$.

The sign can also be read directly from the two local binary choices.
Let $(X_1,B_1)$ and $(X_2,B_2)$ be independent, with $\E X_i=0$
and $B_i\in\{0,1\}$. For any completion function
$F:\{0,1\}^2\to\mathbb R$, expansion in the basis
$1,B_1,B_2,B_1B_2$ gives
\begin{equation}\label{cf:eq:binary-centering}
 \begin{split}
 \E[X_1X_2F(B_1,B_2)]
  ={}&\E[X_1B_1]\E[X_2B_2]\\
  &\quad\times\{F(1,1)-F(1,0)-F(0,1)+F(0,0)\}.
 \end{split}
\end{equation}
The constant and linear terms vanish by centering and independence.
The final coefficient is $1$ for the serial connection
$F(B_1,B_2)=B_1B_2$ and $-1$ for the parallel connection
$F(B_1,B_2)=B_1+B_2-B_1B_2$.

Consider, for example, two parallel routes, each controlled by one
of two independent Bernoulli variables $B_1,B_2$ of parameter $1/2$.
Put $X_i=B_i-1/2$. The connection event is
$C=\{B_1=1\}\cup\{B_2=1\}$, whereas
$C_1=\{B_2=1\}$, $C_2=\{B_1=1\}$ and $C_{12}=\varnothing$.
The successive-bottleneck event is empty and the alternative-route
event is $\{B_1=B_2=1\}$. Equation~\eqref{cf:eq:binary-centering} gives
\begin{equation}\label{eq:parallel-centering-example}
 \E[X_1X_2\one_C]=-\frac1{16},\qquad
 \E[X_1X_2\one_{(C_1\cap C_2)\setminus C_{12}}]=\frac1{16}.
\end{equation}
Figure~\ref{fig:two-obstacles} in Section~\ref{sec:probabilities}
shows the corresponding percolation geometries. That section applies
the signed identity to the two-obstacle observable.

\subsection{The sign of the disk response and microscopic energy limits} \label{cf:subsec:sign}

The two-disk forcing identity \eqref{prob:forcing} and the fixed-hole
mesh limit give the signed difference in \eqref{prob:inclusionexclusion}.
The joint disk limit gives its normalized value
$\mathcal I=|z-w|^{-5/2}F(\eta,\bar\eta)$ by
\eqref{prob:fieldratio} and \eqref{prob:Iformula}. In
\eqref{eq:scalar-infinity-asymptotic} the coefficient of
$\operatorname{Re}(\eta^{-2})$ is strictly positive since $\CC>0$.
For $\eta=-R$ the leading term is positive and for $\eta=iR$ it is
negative. For sufficiently large finite $R$ the $O(R^{-3})$ error
preserves both signs. Both cross-ratios occur at distinct finite
points: with three points fixed, \eqref{prob:crossratio} is a
fractional linear map of the fourth, and the triple may be chosen
to keep its inverse finite. This proves the change of sign for disk
responses, including the positive normalization by the unforced
density pair.

For two microscopic energy insertions and two density marks at fixed separated
points, Theorem~\ref{thm:energy-identification} gives
\[
 \E[\phi_a(z^a)\phi_a(w^a)\Phi_a(u^a)\Phi_a(v^a)]
 = k_a^2\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle+o(1).
\]
Thus every subsequential limit with $k>0$ takes both signs as the configuration varies. On a sequence
$k_{a_j}\to k$ the stress contour can be kept a positive distance from
the sources. The bounds of Section~\ref{subsec:formal-stress} allow
the comparison under its integral and after distributional
differentiation, giving both null identities for $k\Eo$.

Camia and Feng obtain their logarithmic partner in the energy channel of a centered density pair \cite[(1.23)--(1.26)]{CFEnergy}. That pair is even under reversal of all cluster signs. Our field $\Psi$ comes from the relative power $3/2$ in the collision of $\Eo$ with a single density. It is odd under the same reversal and has weights $(77/96,77/96)$. The two constructions therefore select different fields.

\subsection{Calibration by a square crossing}\label{cf:subsec:square}
We use the crossing indicator $U_{Q_0}$ of Section~\ref{cf:subsec:quad} with the four sides of $Q_0=[-1,1]^2$ as its prescribed landing arcs. The crossing is read in the square and the cluster signs are sampled in the full plane on the same site configuration. Write $X_a=S_a(-a)S_a(a)-p_\infty$ for the numerator of \eqref{cf:eq:source}. Conditional on the colors, the mean of $S_a(-a)S_a(a)$ is the indicator that $-a$ and $a$ belong to the same
open cluster in the plane.

\begin{lemma}[The microscopic energy tested on a square crossing]\label{cf:lem:square-pair}
For any fixed $0<d<1/2$, let $A_d$ denote connection of the two sites
inside $B_d(0)$. Then
\[
 \E[X_aU_{Q_0}]=\operatorname{Cov}(\one_{A_d},U_{Q_0})+O_d(a^y),
 \qquad
 \frac{\E[X_aU_{Q_0}]}{a^y|\log a|}=H_0 k_a+o(1),
\]
where $H_0>0$ is the response of $Q_0$ to closing a disk at its center,
as defined in Section~\ref{cf:subsec:calibration}.
\end{lemma}
\begin{proof}
Write $A_\infty$ for connection in the plane. Sign averaging gives
$\E[X_aU_{Q_0}]=\operatorname{Cov}(\one_{A_\infty},U_{Q_0})$.
On $A_\infty\setminus A_d$ the two open components must both reach
the cut at $d$ while still separate. The four-arm bound in
Lemma~\ref{cf:lem:localization} gives probability $O_d(a^y)$,
which also bounds the difference of the covariances since $0\le U_{Q_0}\le1$.
Now choose the truncation radius $r_0<d/2$ in \eqref{cf:eq:cesaro}.
The events $A_m$ there are disjoint and their union is connection by
the last retained radius $r_M\in[r_0/2,r_0)$. The preceding argument,
with $r_M$ in place of $d$, gives an error $O_{r_0}(a^y)$ uniformly
in the mesh. Hence $a^y\sum_{m\le M}t_{a,m}$ differs from $\E[X_aU_{Q_0}]$
by $O_{r_0}(a^y)$. Divide by $a^y|\log a|$ and apply
\eqref{cf:eq:cesaro}.
\end{proof}

\begin{lemma}[The central site and its two opposite neighbors]\label{cf:lem:square-switch}
Let $U_{Q_0}^i$ be the crossing indicator with the central site forced to
color $i\in\{0,1\}$ and all other colors held fixed. Write
$\mathcal P_a=\{U_{Q_0}^1=1,\ U_{Q_0}^0=0\}$ and
$\pi_a^\square=\Prob(\mathcal P_a)$. A second intervention leaves the
central site at its sampled color and adds an edge between $-a$ and
$a$ whenever both are open. Let $q_a^{\rm edge}$ be the probability
that this edge creates the crossing. In the configuration with the
center closed, let $H_a$ denote the event that $-a$ and $a$ are in
distinct open clusters in the square, one reaching the left side
and the other the right side, in either order. Then
\begin{equation}\label{cf:eq:square-switch}
 \E[2(2\omega_0-1)U_{Q_0}]=\pi_a^\square,\qquad
 q_a^{\rm edge}=\tfrac12\pi_a^\square\theta_a,\qquad
 \theta_a=\Prob(H_a\mid\mathcal P_a).
\end{equation}
There is a constant $c>0$ such that $c\le\theta_a\le1-c$ for all
sufficiently small $a$.
\end{lemma}
\begin{proof}
Monotonicity gives $U_{Q_0}^1-U_{Q_0}^0=\one_{\mathcal P_a}$ on each
configuration off the central site. The first identity follows from
\eqref{cf:eq:single-site}. If both neighbors and the central site are
open, the two neighbors are already joined through the center. When
the center is closed, the edge creates a crossing precisely on
$\mathcal P_a\cap H_a$. Indeed a new crossing must use the edge,
and opening the center would supply the same connection. Conversely
on this event the edge joins the two clusters reaching opposite sides.
Both events are functions of the colors off the center. The probability
that the center is closed is $1/2$, proving the second identity.

For the lower bound, prescribe the colors in a disk of fixed radius
in lattice units to give open branches from the west and east
neighbors to separate landing arcs, with closed branches from the
neighbors of the center above and below them. Extend these four
branches to the left, top, right and bottom sides in alternating
order. For the upper bound, prescribe instead the northwest and
southeast neighbors as the two open branches, the northeast and
southwest neighbors as the closed branches, and keep the west
neighbor closed. Extend the open branches to the left and right
sides and the closed branches to the top and bottom sides, respecting
their cyclic order. These two configurations give
$\mathcal P_a\cap H_a$ and $\mathcal P_a\setminus H_a$, respectively.
Each fixed prescription has positive probability. Arm separation and
extension from its four separated landings to the designated sides
give probability at least $c'\alpha_4^a(Ca,1/2)$ in each case,
for fixed sufficiently large $C$. Pivotality requires four alternating
arms in the same annulus. Dividing by $\pi_a^\square$ proves both
bounds.
\end{proof}

\begin{lemma}[Pivotal normalization of the square test]\label{cf:lem:square-normalization}
The limit $P_\square=\lim_{a\downarrow0}a^{-y}\pi_a^\square$ exists
in $(0,\infty)$. In the normalization of \eqref{cf:eq:source}, put
\[
 T_a=\frac{\E[X_aU_{Q_0}]}{\pi_a^\square |\log a|}.
\]
Then $T_a$ is bounded and
\begin{equation}\label{cf:eq:square-ratio}
 k_a=\frac{P_\square}{H_0}\,T_a+o(1).
\end{equation}
\end{lemma}
\begin{proof}
Let $u_a^\circ$ and $u_a^\square$ be the unrestricted alternating
four-arm probabilities from the hexagon at zero to the unit circle
and the boundary of $Q_0$, respectively. Theorem~1.3 of \cite{DGLZ}
gives $a^{-y}u_a^\circ\to C_4\in(0,\infty)$ with its lattice-circle
convention. Pivotality for $U_{Q_0}$ requires the two open arms to reach
left and right and the two closed arms to reach top and bottom. By
\cite[Proposition~4.9, (4.29)]{GPS}, $\pi_a^\square/u_a^\square$
has a strictly positive finite limit.

For completeness consider the change of outer shape in
$u_a^\square/u_a^\circ$. For $B$ equal to the square or the disk,
let $G_B(r)$ require four alternating arms from the same inner square
of radius $r$ to $\partial B$. Write $u_a^B$ for the corresponding
probability starting at the central hexagon. Since the latter event
implies $G_B(r)$, factor $u_a^B$ into $\Prob(G_B(r))$ and its
conditional probability of extension to the hexagon. Under the two
conditionings the coupling of \cite[Proposition~3.6]{GPS}, with the disk
as its domain, matches the four induced faces except with probability
$O(r^\delta)$, for some $\delta>0$ uniformly in $a<r/10$. On a match
the inner extensions have identical laws. On failure, an extension
still needs four arms inside the untouched square of radius $r/2$,
of probability at most $C\alpha_4^a(a,r)$. The coupling determines
the match from the outer configurations before filling this inner
square. Thus the two conditional extension probabilities differ by
$O(r^\delta\alpha_4^a(a,r))$. Each is at least
$c\alpha_4^a(a,r)$ by separation and quasi-multiplicativity. This is
the relative comparison used in the proof of \cite[(4.28)]{GPS}.
The ratio $u_a^\square/u_a^\circ$ therefore equals
$\Prob(G_{Q_0}(r))/\Prob(G_{\rm disk}(r))$ times $1+O(r^\delta)$.
At fixed $r$ both positive-scale probabilities converge
\cite[Lemma~2.9]{GPS}. Their ratio stays between positive constants
by separation. Its mesh limit approximates every accumulation point
of $u_a^\square/u_a^\circ$ within $O(r^\delta)$. Letting $r\downarrow0$
gives a single positive finite limit and hence the claimed $P_\square$.

Finally, Lemma~\ref{cf:lem:square-pair} gives
$(\pi_a^\square/a^y)T_a=H_0k_a+o(1)$. Theorem~\ref{thm:energy-identification}
bounds $k_a$. The positive pivotal limit bounds $T_a$ and gives
\eqref{cf:eq:square-ratio}.
\end{proof}

We return to the limit of $T_a$ in Paper~III, using the scales at which
the two marked clusters first merge. Equations \eqref{cf:eq:square-switch}
and \eqref{cf:eq:square-ratio} fix the site-flip and disk normalizations
for that calculation.

\section{The mixed four-point function}\label{sec:fourpoint}
The null identity turns a geometric connection response into an ordinary differential equation. Its two local solutions describe two different rates of change as a scalar source approaches a density mark. We determine their coefficients from leading fusion and single-valuedness. The second solution will provide a nonzero correlation for the field extracted in Section~\ref{nf:sec:fusion}.

\subsection{The differential equation for the response}
Write
\begin{equation}\label{eq:four-F}
 F(z,\bar z)=\langle\Eo(\infty)\Phi(1)\Eo(z)\Phi(0)\rangle,
 \qquad h_\Phi=\frac5{96},\quad h_E=\frac58.
\end{equation}
The insertion at infinity uses the spherical chart convention:
\[
 F(z,\bar z)=\lim_{|w|\to\infty}|w|^{5/2}
 \langle\Eo(w)\Phi(1)\Eo(z)\Phi(0)\rangle.
\]
The continuation is taken in the chart $1/w$ while $z\notin\{0,1\}$ remains fixed. Primary covariance and the continuous two-root representatives of Theorem~\ref{thm:scalarjoint} make this definition well posed. The function is real and single-valued because it is obtained from real percolation observables.

Before fixing the two density coordinates, translation and dilation covariance give
\begin{equation}\label{eq:global-ward}
 \partial_0F+\partial_1F+\partial_zF=0,
 \qquad \partial_1F+z\partial_zF=-2h_\Phi F.
\end{equation}
Thus $\partial_1F=-zF'-2h_\Phi F$ and $\partial_0F=(z-1)F'+2h_\Phi F$, where a prime denotes $\partial_z$. The null equation at $z$ becomes
\[
 -\frac23F''+\frac{1-2z}{z(z-1)}F'
 +h_\Phi\left[\frac1{z^2}+\frac1{(z-1)^2}
                        -\frac2{z(z-1)}\right]F=0.
\]
Consequently,
\begin{equation}\label{eq:four-ODE}
 F''+\frac32\frac{1-2z}{z(1-z)}F'
      -\frac5{64z^2(1-z)^2}F=0.
\end{equation}
The conjugate equation holds as well.

\subsection{From the weak equation to conformal blocks}
Away from $0,1$, the operator in \eqref{eq:four-ODE} is elliptic as a complex operator on two real variables: its principal symbol is a nonzero constant times $(i\xi_1+\xi_2)^2$, which does not vanish on a nonzero real covector. Interior elliptic regularity makes a distributional solution smooth on this punctured domain \cite[Theorem~15.2]{Dyatlov}.

Choose a simply connected patch and a holomorphic fundamental system $f_0,f_1$ of the ordinary differential equation. Its Wronskian is nonzero, so
\[
 Y(z)=\begin{pmatrix}f_0&f_1\\f'_0&f'_1\end{pmatrix},\qquad
 c=Y^{-1}\begin{pmatrix}F\\\partial_zF\end{pmatrix}
\]
is well defined. The holomorphic equation gives $\partial_zc=0$. Let $\overline{\mathcal L}$ denote the differential operator in the conjugate of \eqref{eq:four-ODE}. Applying the antiholomorphic equation to $F$ and then differentiating that equation once in $z$ gives $Y\overline{\mathcal L}c=0$. Thus each component of $c$ solves the conjugate second-order equation. On the patch,
\begin{equation}\label{eq:block-matrix}
 F=\sum_{j,k=0}^1H_{jk}f_j\overline{f_k}
\end{equation}
for a constant matrix $H$. Reality of $F$ makes this matrix Hermitian.

The substitution $f=[z(1-z)]^{-5/8}u$ gives
\begin{equation}\label{eq:gauss-reduction}
 z(1-z)u''+\left(\frac14-\frac z2\right)u'
                  +\frac{15}{16}u=0.
\end{equation}
Its two solutions normalized at zero are \eqref{eq:blocks}. Their local exponents are $-5/8$ and $1/8$. Because their difference $3/4$ is not integral, single-valuedness around zero eliminates the off-diagonal terms in \eqref{eq:block-matrix}. Hence
\begin{equation}\label{eq:diagonal-blocks}
 F=A_0|f_0|^2+A_1|f_1|^2,\qquad A_0,A_1\in\mathbb R.
\end{equation}
The leading fusion of Theorem~\ref{thm:leading-fusion} and
\eqref{eq:three-input} give
\begin{equation}\label{eq:leading-four-amplitude}
 A_0=\lim_{z\to0}|z|^{5/4}F(z,\bar z)=\CC^2.
\end{equation}
This limit can first be read in the weak topology; the block representation identifies its scalar coefficient uniquely.
The solutions are the standard hypergeometric solutions \cite[15.10.2]{DLMF}; leading mixed fusion fixes their normalization.

\subsection{The connection matrix}
On $0<z<1$, write $g_j(z)=f_j(1-z)$. The Gauss connection formula gives
\begin{equation}\label{eq:fusing-matrix}
 \begin{pmatrix}f_0\\f_1\end{pmatrix}
 =\begin{pmatrix}-\sqrt2&-\kk\\1/\kk&\sqrt2\end{pmatrix}
   \begin{pmatrix}g_0\\g_1\end{pmatrix},
 \qquad
 \kk=\frac5{12}\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2.
\end{equation}
The four coefficients are
\begin{align}
 \frac{\Gamma(1/4)\Gamma(3/4)}{\Gamma(3/2)\Gamma(-1/2)}&=-\sqrt2,
 &\frac{\Gamma(1/4)\Gamma(-3/4)}{\Gamma(-5/4)\Gamma(3/4)}&=-\kk,
 \notag\\
 \frac{\Gamma(7/4)\Gamma(3/4)}{\Gamma(9/4)\Gamma(1/4)}&=1/\kk,
 &\frac{\Gamma(7/4)\Gamma(-3/4)}{\Gamma(-1/2)\Gamma(3/2)}&=\sqrt2.
 \label{eq:fusing-gammas}
\end{align}
The matrix squares to the identity. In the $g$ basis the off-diagonal coefficient in \eqref{eq:diagonal-blocks} is
$\sqrt2(A_0\kk+A_1/\kk)$. Single-valuedness around one therefore implies
\begin{equation}\label{eq:second-four-amplitude}
 A_1=-\kk^2A_0=-\kk^2\CC^2.
\end{equation}
Equations \eqref{eq:diagonal-blocks} and \eqref{eq:second-four-amplitude} prove \eqref{eq:F-formula}. Monodromy invariance around zero and one also establishes branch independence on the entire punctured sphere.
The connection algebra is standard \cite[15.10.21]{DLMF}. Equations~\eqref{eq:fusing-matrix}--\eqref{eq:second-four-amplitude} also specialize \cite[(A.3)--(A.5)]{He} at $\beta^2=2/3$, $P_2=P_4=1/(4\beta)$ and $P_3=1/\beta-\beta/2$. The two-channel fusion and mixed four-point problem appear in \cite[(4.28a), (4.40)--(4.41), and (4.52)]{HJS}. Their derivation here fixes the disk-response normalization; the formal CFT coefficients are known.

\section{The second odd fusion coefficient}\label{nf:sec:fusion}

Bring a scalar source close to a density mark and average over the direction of approach. The leading term is a density insertion. The null equations control the remaining angular modes and reveal the next scalar coefficient. We work with the class $\mathscr C_0$ and the source-distribution topology defined in Section~\ref{sec:inputs}.

Put $x=5/48$, $y=5/4$, and $p=3/2$.  For separated spectators $Y$, let
\begin{equation}\label{nf:eq:P}
 \begin{aligned}
 H(z,s)&=\langle\Eo(z)\Phi(z+s)Y\rangle,
 \qquad P(z,s)=|s|^yH(z,s),\\
 P_n(z,r)&=\frac1{2\pi}\int_0^{2\pi}e^{-in\theta}
                   P(z,re^{i\theta})\,d\theta.
 \end{aligned}
\end{equation}
All spectator variables that require testing are included among the
distribution variables.  Constants in distribution seminorms may depend
on a fixed separated compact set and on the finite spectator word.
Theorem~\ref{thm:leading-fusion} says, uniformly in the angle,
\begin{equation}\label{nf:eq:leading}
 P=C+O_{\D'}(r^\gamma),\qquad
 C=\CC\langle\Phi(z)Y\rangle,
 \qquad 0<\gamma<x.
\end{equation}
Thus $P_0-C=O_{\D'}(r^\gamma)$ and
$P_n=O_{\D'}(r^\gamma)$ for $n\ne0$.

\subsection{Continuity of the collision family}

\begin{lemma}[Weak continuity in the collision displacement]
\label{nf:lem:radial-continuity}
Fix a compact set of the variables tested in the correlation and a compact
set of nonzero displacements $s$ such that all the resulting insertion
configurations are separated.  For every fixed smooth test in those variables,
the family
\[
 P(z,s)=|s|^{5/4}\langle E^\circ(z)\Phi(z+s)Y\rangle
\]
is continuous in $s$ after pairing with that test.  The continuity is locally
uniform on these compact displacement sets.  In particular, its angular
averages $P_n(r)$ are weakly continuous for every $r>0$ for which the insertions
remain separated.
\end{lemma}
\begin{proof}
First keep the scalar source apart from a fixed outgoing cut by a distance
comparable with $d>0$.  For a displacement $\eta\in\C$, write $h=|\eta|$.  The source centers
$z$ and $z+\eta$ can use the same cut when $h$ is sufficiently small.  Replace their scalar regulators by
the same positive radius $\epsilon$, with $h<c\epsilon<cd$.
The scalar Cauchy estimate \eqref{eq:scalar-input} and the translated-disk
case of the strip estimate \eqref{eq:strip-input} give
\[
 \|E^\circ(z+\eta)-E^\circ(z)\|_{d,*}
 \le C d^{-5/4}\left[
       (\epsilon/d)^{11/15}
       +(h/d)(\epsilon/d)^{-21/20}\right].
\]
The second term follows by multiplying the ordinary hole difference by $\epsilon^{-5/4}$; a translation by $h$ has normal
displacement bounded by $Ch$. We used the four-arm upper bound with exponent
$6/5$, so that $6/5-5/4-1=-21/20$. The comparison is made on the same
finite-mesh outgoing record, followed by the specified upper limits.
Choosing $\epsilon/d=(h/d)^{60/107}$ yields
\[
 \|E^\circ(z+\eta)-E^\circ(z)\|_{d,*}
 \le C d^{-5/4}(h/d)^{44/107}.
\]

To apply this estimate to a collision displacement, make the change of
variables $q=z+s$ in the source test, first at finite positive source
regulators.  The density is then at $q$, the scalar is at $q-s$, and a test
$\psi(z,\boldsymbol\xi)$ becomes
$\psi(q-s,\boldsymbol\xi)$.  On replacing $s$ by $s+t$, the density and the
spectators stay fixed.  Only the scalar center and the smooth test move.
Use the preceding common-cut estimate for the former change and the ordinary
smooth-test translation estimate for the latter.  The bounded root and
spectator completions of Lemma~\ref{lem:parity-completion} and
Theorem~\ref{thm:scalarjoint} supply constants uniform on the fixed
separated compact sets. The comparison is made before removing the
regulators and passes to their joint limits by
\eqref{sc:joint-cauchy}.  It is therefore an estimate for the original family at every positive displacement.  It proves the asserted
weak continuity; the factor $|s|^{5/4}$ is smooth away from zero.
Uniformity for $s=re^{i\theta}$ on compact annuli and bounded angular
integration give the last assertion.
\end{proof}
This continuity will identify the family at every positive radius with the representatives obtained from the radial equations.

\subsection{A distributional Euler lemma}

For a family $u(r)$ of distributions on a fixed open set, the notation
$O_{\D'}(r^\beta)$ means a uniform bound by $Cr^\beta$ times one finite smooth-test
seminorm on each compact test set.  Derivatives in $\log r$ are interpreted
distributionally until the estimates below establish the necessary
representatives.  Write $T_r=r\partial_r$.

\begin{lemma}[Euler equations with a derivative in the forcing]
\label{nf:lem:euler}
Let $a\ne b$ and $\beta\notin\{a,b\}$ be real numbers. Suppose $f,g$ are weakly
measurable families of distributions, $f,g=O_{\D'}(r^\beta)$, and
\begin{equation}\label{nf:eq:euler}
 (T_r-a)(T_r-b)u=T_rf+g
\end{equation}
on $0<r<r_0$.  Then there are distributions $A,B$ and a particular
solution $v$ such that
\begin{equation}\label{nf:eq:euler-solution}
 u=Ar^a+Br^b+v,
 \qquad v,T_rv=O_{\D'}(r^\beta).
\end{equation}
If the right side of \eqref{nf:eq:euler} is simply
$O_{\D'}(r^\beta)$, the same conclusion holds.
\end{lemma}
The derivative in the forcing is handled by an explicit right inverse. In the application below the families are weakly continuous at every positive radius by Lemma~\ref{nf:lem:radial-continuity}.

\begin{proof}
For $c\ne \beta$, define a right inverse of $T_r-c$ on a family
$F=O_{\D'}(r^\beta)$ by
\[
 I_cF(r)=
 \begin{cases}
 r^c\displaystyle\int_0^r t^{-c-1}F(t)\,dt,&\beta>c,\\[5pt]
 -r^c\displaystyle\int_r^{r_0}t^{-c-1}F(t)\,dt,&\beta<c.
 \end{cases}
\]
The integrals are weak integrals against source tests.  Elementary power
integration gives $I_cF=O_{\D'}(r^\beta)$ and
$T_rI_cF=cI_cF+F=O_{\D'}(r^\beta)$.  Set
\[
 v=I_bf+I_bI_a(af+g).
\]
Then $(T_r-a)(T_r-b)v=T_rf+g$ and $v,T_rv$ have the stated bounds.
After the change of variable $t=\log r$, the homogeneous equation is an
ordinary constant-coefficient distributional equation.  Its solutions are
$Ae^{at}+Be^{bt}$, with distribution-valued coefficients.  This proves
\eqref{nf:eq:euler-solution}.  The case without a derivative in the
forcing is obtained by setting $f=0$.
\end{proof}

\subsection{The two null equations and their first angular modes}

Let $\mathcal W_z^Y$ denote the constructed holomorphic Ward
operator acting on the spectator word.  Its coefficients
are smooth on the separated compact sets used here and it does not depend
on $s$.  Define
\[
 \mathcal A=4\partial_z^2-6\mathcal W_z^Y,
 \qquad
 \overline{\mathcal A}=4\partial_{\bar z}^2
                          -6\overline{\mathcal W}_z^Y.
\]
In the variables $(z,s)$, differentiation of the scalar coordinate with
the density coordinate held fixed is $\partial_z-\partial_s$.
Theorem~\ref{nf:thm:null} consequently gives
\[
 \left[-\frac23(\partial_z-\partial_s)^2
       +\frac{h_\Phi}{s^2}-\frac1s\partial_s
       +\mathcal W_z^Y\right]H=0.
\]
Substitute $H=(s\bar s)^{-5/8}P$ and put $D=s\partial_s$.  Multiplication
by $-6s^2$ yields
\begin{equation}\label{nf:eq:normalized-null}
 \left[4D^2-3D+s(5-8D)\partial_z+s^2\mathcal A\right]P=0,
\end{equation}
together with its conjugate.
The constant term vanishes because $4(5/8)^2-2(5/8)-6(5/96)=0$.

On the $n$th angular mode, $D=(T_r+n)/2$.  Thus
\begin{align}
 (T_r+n)(T_r+n-p)P_n
 &=-r(9-4n-4T_r)\partial_zP_{n-1}
       -r^2\mathcal A P_{n-2},\label{nf:eq:mode-hol}\\
 (T_r-n)(T_r-n-p)P_n
 &=-r(9+4n-4T_r)\partial_{\bar z}P_{n+1}
       -r^2\overline{\mathcal A}P_{n+2}.
       \label{nf:eq:mode-anti}
\end{align}
These equations initially hold as joint source and logarithmic-radius
distributions.

Apply \eqref{nf:eq:mode-anti} with $n=1$.  Its left side is
$(T_r-1)(T_r-5/2)P_1$.  Its right side has the form $T_rf+g$, where
\[
 f=4r\partial_{\bar z}P_2,
 \qquad
 g=-17r\partial_{\bar z}P_2
       -r^2\overline{\mathcal A}P_3.
\]
By \eqref{nf:eq:leading}, $f,g=O_{\D'}(r^{1+\gamma})$.
Lemma~\ref{nf:lem:euler}, with $1<1+\gamma<5/2$, gives
\begin{equation}\label{nf:eq:first-temporary}
 P_1=a_1r+O_{\D'}(r^{1+\gamma}),
 \qquad T_rP_1=a_1r+O_{\D'}(r^{1+\gamma}).
\end{equation}
The possible $r^{5/2}$ homogeneous term is absorbed by the remainder.
Substitute into the holomorphic equation
\eqref{nf:eq:mode-hol}.  At order $r$, its left coefficient is $a_1$,
whereas its right coefficient is $-5\partial_zC$.  To compare these
coefficients rigorously, write $r=\epsilon e^v$, test in a fixed compact
$v$ interval, and divide the equation by $\epsilon$.  Derivatives of
the error are moved to this test; they still vanish as $O(\epsilon^\gamma)$.
Thus $a_1=-5\partial_zC$ follows from the distributional equation and the uniform leading remainder.

Use the holomorphic equation with $n=-1$ first, and then the
antiholomorphic equation, to obtain the conjugate conclusion.  Therefore
\begin{align}
 P_1&=-5r\partial_z C+O_{\D'}(r^{1+\gamma}),
 &T_rP_1&=-5r\partial_z C+O_{\D'}(r^{1+\gamma}),\label{nf:eq:mode-one}\\
 P_{-1}&=-5r\partial_{\bar z} C+O_{\D'}(r^{1+\gamma}),
 &T_rP_{-1}&=-5r\partial_{\bar z} C+O_{\D'}(r^{1+\gamma}).
 \label{nf:eq:mode-minus-one}
\end{align}
The two null equations together eliminate the lower angular homogeneous mode that either equation alone would leave undetermined.

\subsection{Extraction of the scalar second coefficient}

Set $n=0$ in \eqref{nf:eq:mode-hol}.  Equations
\eqref{nf:eq:mode-minus-one} and \eqref{nf:eq:leading} show that
\begin{equation}\label{nf:eq:scalar-forcing}
 T_r(T_r-p)P_0
 =25r^2\partial_z\partial_{\bar z}C
       +O_{\D'}(r^{2+\gamma}).
\end{equation}
Indeed $9-4T_r$ applied to the leading term
$-5r\partial_{\bar z}C$ produces $-25r\partial_{\bar z}C$,
and $r^2\mathcal A P_{-2}=O_{\D'}(r^{2+\gamma})$.
The Euler operator multiplies $r^2$ by $2(2-p)=1$.
Lemma~\ref{nf:lem:euler} thus gives distributions $C_0,\Psi_Y$ with
\[
 P_0=C_0+r^{3/2}\Psi_Y
        +25r^2\partial_z\partial_{\bar z}C
        +O_{\D'}(r^{2+\gamma}).
\]
The leading estimate identifies $C_0=C$.  The Euler calculation first
identifies the radial distribution, and therefore the family for
almost every radius.  The right-inverse formulas give weakly continuous
representatives on compact positive-radius intervals; the inputs to these
formulas are weakly continuous by Lemma~\ref{nf:lem:radial-continuity}.
That lemma also gives weak continuity of the original family.
The two representatives consequently agree at every positive radius.
The same continuity extends the uniform remainder bounds from almost every
radius to every radius.  This proves the following statement through all
positive radii tending to zero, including uniformity on each fixed
multiplicative window.

\begin{theorem}[A weak second odd fusion insertion]\label{nf:thm:extraction}
There is a linear correlation insertion $\Psi$, against the inherited
finite separated spectator class, defined by
\begin{equation}\label{nf:eq:psi-definition}
 \Psi(z)=\lim_{r\downarrow0}r^{-3/2}
 \left[\frac{r^{5/4}}{2\pi}\int_0^{2\pi}
       \Eo(z)\Phi(z+re^{i\theta})\,d\theta-\CC\Phi(z)\right].
\end{equation}
The limit is in source distributions and has the sharper expansion
\begin{equation}\label{nf:eq:expansion}
 \frac{r^{5/4}}{2\pi}\int_0^{2\pi}
       \Eo(z)\Phi(z+re^{i\theta})\,d\theta
 =\CC\Phi(z)+r^{3/2}\Psi(z)
   +25\CC r^2\partial_z\partial_{\bar z}\Phi(z)
   +O_{\D'}(r^{2+\gamma}).
\end{equation}
In particular the convergence in \eqref{nf:eq:psi-definition} is
$O_{\D'}(r^{1/2})$.  If $B_r$ denotes the square bracket in that
definition, then, uniformly for $b\in[1/2,1]$,
\begin{equation}\label{nf:eq:two-scale}
 B_r-b^{-3/2}B_{br}
 =25\CC(1-\sqrt b)r^2\partial_z\partial_{\bar z}\Phi
       +O_{\D'}(r^{2+\gamma}).
\end{equation}
The field regulators are removed at fixed $r$ before this collision limit.
\end{theorem}

\subsection{Conformal covariance of the extracted insertion}

\begin{theorem}[M\"obius covariance and Ward action]
\label{nf:thm:primary}
For plane correlations and M\"obius maps of the sphere, interpreted in finite source charts, the insertion $\Psi$ has weights
\begin{equation}\label{nf:eq:weight}
 h_\Psi=\bar h_\Psi=\frac{77}{96}.
\end{equation}
With the known spectator transformation factors understood,
\begin{equation}\label{nf:eq:covariance}
 \Psi(z)=|f'(z)|^{77/48}\Psi(f(z)).
\end{equation}
In the plane, its separated stress insertion obeys
\begin{equation}\label{nf:eq:psi-ward}
 \langle T(w)\Psi(z)Y\rangle
 =\left[\frac{77/96}{(w-z)^2}
       +\frac1{w-z}\partial_z+\mathcal D_w^Y\right]
                    \langle\Psi(z)Y\rangle,
\end{equation}
and the conjugate identity holds as well.
\end{theorem}
The first angular modes control the change from a small circle to its conformal image and hence determine the transformation of the extracted coefficient.

\begin{proof}
Let $f$ be a M\"obius map whose pole lies outside the chosen source neighborhoods, and set $\lambda=f'(z)$, $a=f''(z)/(2f'(z))$, and $s=re^{i\theta}$. Write $P'$ for the correlation in the transformed coordinates, with the known spectator transformation factors absorbed into it.
Taylor expansion gives
\begin{align*}
 S=f(z+s)-f(z)&=\lambda s(1+as+O(r^2)),\\
 |S|&=|\lambda|r\{1+r\Re(ae^{i\theta})+O(r^2)\},\\
 \arg S&=\theta+\arg\lambda
                       +r\Im(ae^{i\theta})+O(r^2).
\end{align*}
Exact covariance of the original fields gives
\begin{equation}\label{nf:eq:P-transport}
 P=|\lambda|^x
 \{1+(2x-y)r\Re(ae^{i\theta})+O(r^2)\}
 P'(f(z),|S|,\arg S).
\end{equation}

The estimates for $P$ and its angular modes are uniform in the angle and on compact logarithmic-radius windows. They therefore also bound pairings with tests that depend smoothly on the source variables, the angle, and the logarithmic radius, with one common finite test seminorm. We use this joint topology to transport the family before taking its coefficient.
Choose $\chi\in C_c^\infty(\mathbb R)$, $\chi\ge0$,
$\int\chi=1$, and average the raw radius as $r e^v$ against
$\chi(v)\,dv$.  Write
$m_p=\int e^{pv}\chi(v)\,dv>0$.  Formula
\eqref{nf:eq:expansion} implies
\begin{equation}\label{nf:eq:averaged-extraction}
 \int\chi(v)P_0(z,re^v)\,dv
 =C(z)+m_pr^p\Psi(z)+O_{\D'}(r^2).
\end{equation}
All tests may now be transported jointly in the source variables, angle,
and logarithmic radius.  The shift
$v'=v+\log|\lambda(z)|$ is a smooth diffeomorphism on the fixed compact
set.  It permits the transported radius to be included in the smooth test.

After the fixed rotation $\arg\lambda$ is removed, the first-order
angular and radial distortion in \eqref{nf:eq:P-transport} involves only
$P'_{1},P'_{-1}$ and their Euler derivatives.  Explicitly, with
$c=ae^{-i\arg\lambda}$ and $r'=|\lambda|r$, the first variation is
\[
 r\left(T_{r'}+2x-y-1\right)
                 \frac{cP'_{-1}+\bar cP'_1}{2}.
\]
The $-1$ is the angular integration-by-parts term.  Equations
\eqref{nf:eq:mode-one}--\eqref{nf:eq:mode-minus-one} make this
$O_{\D'}(r^2)$.  The second-order Taylor remainder is also
$O_{\D'}(r^2)$: move the transformation to the smooth tests and radius
kernel and use the inherited bound $P=O_{\D'}(1)$.

To evaluate the remaining averaged leading transport, change variables
from $v$ to $v'$ in the smooth test.  The coefficient of $r^p\Psi(f(z))$ is multiplied by
\[
 \int\chi(v'-\log|\lambda(z)|)e^{pv'}\,dv'
 =m_p|\lambda(z)|^p.
\]
The leading density term has its previously established factor
$|\lambda|^x$.  Subtract it, divide by $m_pr^p$, and use $p<2$ in
\eqref{nf:eq:averaged-extraction}.  The result is
\eqref{nf:eq:covariance}, since $x+p=77/48$.  The coefficient on the left is the original raw extraction, identified by its uniform expansion on logarithmic-radius windows.

For the Ward statement, start from the separated $T\Eo\Phi Y$
identity and put $d=w-z$.  Since $\partial_z|_{z+s}=\partial_z-\partial_s$,
its normalized local part expands as
\begin{align}
 &\left[\frac1d\partial_z+\frac1{d^2}(h_\Phi+D)
               +\mathcal D_w^Y\right]P\notag\\
 &\hspace{8mm}+\frac{s}{d^3}
                    \left(2h_\Phi+D-\frac y2\right)P
           +O(s^2P\text{ and Euler/angular derivatives}).
 \label{nf:eq:local-ward}
\end{align}
Angular averaging sends $DP_0$ to $T_rP_0/2$.
The term with one explicit $s$ sees only $P_{-1}$ and its Euler
derivative and is $O_{\D'}(r^2)$.  For the remainder use the temporary
logarithmic-radius averaging above and transfer derivatives to its
kernel; the uniform bound on $P$ again gives $O_{\D'}(r^2)$.
Insert \eqref{nf:eq:expansion}, subtract the leading density Ward
identity, and take the $r^p$ coefficient.  The double-pole coefficient is
$h_\Phi+p/2=5/96+3/4=77/96$, which proves
\eqref{nf:eq:psi-ward}.  The same argument applies to the conjugate stress.
The correlation with a separated stress is obtained by including that stress in the spectator word before extraction.
\end{proof}

\begin{remark}[Testing class]\label{nf:rem:scope}
The insertion constructed here acts on the fixed class $\mathscr C_0$ in source distributions. Section~\ref{sec:joint-psi} gives controlled local representations for its finite separated products. Section~\ref{sec:normalization} evaluates a nonzero mixed correlation from the four-point function of Section~\ref{sec:fourpoint}.
\end{remark}

\section{Joint construction of separated subleading insertions}
\label{sec:joint-psi}

Several pairs can approach each other at very different speeds. To control them together, we express each extracted coefficient as an integral of the original scalar, density, and stress sources inside its own region. The integral has a uniform bound after testing the source coordinate. The exterior configuration then joins these regions through the same connectivity completion used for the original fields.

We extend the one-slot limit of Theorem~\ref{nf:thm:extraction} from the testing class in Remark~\ref{nf:rem:scope} to finitely many separated new insertions.

The exact inputs are the completion bound for finite words in $\mathscr C_0$ from
Theorem~\ref{thm:scalarjoint}, the leading complete-record estimate
\eqref{eq:leading-input}, and the null and Ward identities on
$\mathscr C_0$. We also use weak continuity at positive displacements.
For finitely many disjoint pairs this follows from
Lemma~\ref{nf:lem:radial-continuity} by a finite telescoping argument:
put each density point at $q_i=z_i+s_i$ in the source test, then vary
$s_i$ by moving only its scalar center and the smooth test. The bound
\eqref{sc:scalar-center} and bounded disjoint completions apply one slot
at a time on compact sets of positive displacement tuples. This proves joint weak continuity on compact sets of positive displacement tuples.
Boundary-SLE fusion provides a related use of null equations and regularity \cite[Sections 4--5]{Dubedat}. Here the bounds on the complete connectivity record permit the local integral representations needed for the joint bulk limit.

\subsection{Local integral representatives and their topology}\label{jp:sec:local}

Put $p=3/2$, $y=5/4$, and fix $0<\gamma<5/48$.
A \emph{source cap} is an open disk with a fixed outgoing cut, assigned to one collision and separated from all other collision regions and spectator sources. Choose nested caps $D^-\Subset D$, a compact set $K\Subset D^-$ of collision centers, and $R>0$ such that every pair $(z,z+s)$ with $z\in K$ and $|s|\le R$ lies in $D^-$ and stays a positive distance from its boundary. Choose a fixed positively oriented smooth Jordan contour $\Gamma\subset D\setminus\overline{D^-}$ enclosing $D^-$. The inner cut $\partial D^-$ is used for the leading fusion estimate; after inserting a stress on $\Gamma$, we complete to the outer cut $\partial D$. Both cuts are independent of $z$ and $s$. All remaining sources lie outside $D$.

Local packets are those of Section~\ref{subsec:scalar-rows}, with the
outgoing cut of the chosen cap. All statements below are in distributions
in $z$ and the spectator coordinates. The radius $R$ is fixed throughout
the construction. Constants may depend on $R$, the caps, the compact
source patches, the contour, and the chosen moment kernels.

An expression has \emph{representation bound} $O(t^a)$ of differential order at most $k$ if it is a finite sum, or an absolutely convergent integral, of controlled signed local packets and at most $k$ source derivatives, with the following bound: after moving the derivatives to a smooth source test, its common-cut completion is at most $Ct^a$ times a fixed $C^{k+1}$ seminorm of the test. The extra derivative permits convergence of parameter quadratures in this norm. Angular and contour integrals are included. The bound is uniform over common bounded outer completions of the constituent rows. Equalities between representations are identities of correlations against $\mathscr C_0$.

These integral representations can be defined first with every radial
integral bounded away from zero and with finite quadratures, after the
original mesh and source-regulator limits. Their positive-cutoff quadratures
converge in the source-tested completion norm. Indeed, put $q=z+s$ in the integrated local row, so that
changing $s$ moves the scalar and the test while the density stays fixed.
On a compact nonzero-displacement set, the translated-scalar bound gives
\[
 \left\|\int\varphi(z)\bigl[P(z,s+h)-P(z,s)\bigr]\,d^2z\right\|_{D,*}
 \le C_\delta\left(|h|^{44/107}\|\varphi\|_\infty
                         +|h|\|\varphi\|_{C^1}\right).
\]
Here the smooth factor $|s|^y$ is included, and $\delta>0$ records the
fixed positive separation. With $k$ source derivatives, use
$C^{k+1}$ tests. The stress-center modulus in Section~\ref{sec:scalar-construction}
gives the same conclusion for stress-contour quadratures. Uniformity
along the contour and in the collision angle is established below in
\eqref{jp:eq:stress-angle-bound}. Thus compact positive-radius parameter
integrals are limits in this source-tested norm. Lemma~\ref{jp:lem:radial-integrals}
will remove the radial truncations. Throughout this construction, mesh
comparisons use the same finite record space. The fixed outgoing cuts
ensure that source derivatives act only on the local expression and its
smooth test.

\subsection{Replacing the exterior Ward operator by a local contour}

For $Y\in\mathscr C_0$ supported outside $D$, write
\[
 \begin{aligned}
 P_Y(z,s)&=|s|^y\langle E^\circ(z)\Phi(z+s)Y\rangle,
 & C_Y&=C_\circ\langle\Phi(z)Y\rangle,\\
 (P_Y)_n(z,r)&=\frac1{2\pi}\int_0^{2\pi}
       e^{-in\theta}P_Y(z,re^{i\theta})\,d\theta.
 \end{aligned}
\]
Let $\mathcal J$ act on a local expression in $\mathscr C_0$ by adding the contour source
\[
 (\mathcal J F)(z)
   =\frac1{2\pi i}\int_\Gamma\frac{T(w)F(z)}{w-z}\,dw,
 \qquad \mathcal A=4\partial_z^2-6\mathcal J.
\]
Here $\Gamma$ encloses both points of the local pair. The holomorphy in a separated stress coordinate established in Section~\ref{sec:scalar-construction}, after testing the scalar and density coordinates, justifies restriction of the stress correlation to this contour.
The separated Ward identity gives
\begin{equation}\label{jp:eq:local-contour-identity}
 \mathcal J P_Y=\mathcal W_z^Y P_Y.
\end{equation}
To verify this, the scalar self terms have zero residue.  The density
terms have residues $h_\Phi/s^2-(1/s)\partial_{z+s}$ at $w=z$
and their negatives at $w=z+s$, so these residues cancel.  Each exterior
spectator term is analytic inside $\Gamma$ before multiplication by
$(w-z)^{-1}$ and contributes its value at $w=z$.  This proves the
identity also with stress spectators, since the central term is zero.
The local representation $\mathcal J P$ therefore expresses the exterior Ward action using fields inside $D$. We apply the identity to the unnormalized pair and multiply by $|s|^y$, which is independent of the contour coordinate.

The contour remains separated from the whole collision region. Choose
$d>0$ so that every disk $B(w,2d)$, $w\in\Gamma$, lies in
$D\setminus\overline{D^-}$, and so that all local pairs with
$z\in K$ and $|s|\le R$ have distance at least $2d$ from
$\partial D^-$. Decrease $R$ once, if necessary, so that the leading
fusion estimate applies for $0<r\le R$. The stress bound recalled in
Section~\ref{subsec:formal-stress} gives
\[
 \sup_{w\in\Gamma}\|T(w)\|_{B(w,d),*}\le C d^{-2}.
\]
Apply Theorem~\ref{thm:leading-fusion} on the fixed inner cut,
tensor its difference row with this stress row, and use the
completion contraction of Lemma~\ref{lem:parity-completion}. This gives
\begin{equation}\label{jp:eq:stress-angle-bound}
 \begin{aligned}
 \sup_{\substack{z\in K\\0\le\theta\le2\pi}}
 \|P(z,re^{i\theta})-C(z)\|_{D^-,*}&\le C r^\gamma,\\
 \sup_{\substack{z\in K,\ w\in\Gamma\\0\le\theta\le2\pi}}
 \|T(w)[P(z,re^{i\theta})-C(z)]\|_{D,*}&\le C r^\gamma,
 \qquad 0<r\le R.
 \end{aligned}
\end{equation}
Here $P$ and $C$ denote the local packet and density row before
completion by $Y$. The estimates use the common finite-mesh record
convention before the mesh and source-radius upper limits. Their constants are independent
of the contour point and collision angle. The stress Cauchy bound is
uniform over $w\in\Gamma$ because the same radius $d$ works everywhere.
The stress-center modulus on finitely many overlapping neighborhoods
of $\Gamma$ gives norm convergence of its contour quadratures.

For $n\ne0$, keep the leading subtraction inside the Fourier packet:
\[
 P_n(z,r)=\frac1{2\pi}\int_0^{2\pi}e^{-in\theta}
             [P(z,re^{i\theta})-C(z)]\,d\theta.
\]
The first line of \eqref{jp:eq:stress-angle-bound} gives
$P_n=O(r^\gamma)$ and $P_0-C=O(r^\gamma)$ in the common-cut norm.
The second gives the same bounds after adding a stress anywhere on
$\Gamma$. Moreover, $|w-z|\ge d$, so for each fixed derivative order
the kernel $(w-z)^{-1}$ and all its source derivatives are bounded
uniformly on $\Gamma\times K$. Integrating the second bound along
the finite-length contour therefore shows that $\mathcal J P_n$
has representation bound $O(r^\gamma)$ of order zero. Moving up to
two source derivatives to the test gives the representation bound
$\mathcal A P_n=O(r^\gamma)$ of order at most two.

At every positive radial truncation the grouped packets are finite
linear combinations and angular integrals of separated words in
$\mathscr C_0$. The grouping is preserved in estimates when the
truncation is removed.

\subsection{A bounded representative for the first angular mode}

Set $T_r=r\partial_r$, $U=P_{-1}$, $a=1$, and $b=5/2$.
The holomorphic null equation in mode $-1$ is
\begin{equation}\label{jp:eq:first-mode-euler}
 \begin{aligned}
 (T_r-a)(T_r-b)U&=T_r f+g,\\
 f&=4r\partial_zP_{-2},\qquad
 g=-17r\partial_zP_{-2}-r^2\mathcal A P_{-3}.
 \end{aligned}
\end{equation}
This is \eqref{nf:eq:mode-hol} at $n=-1$, with the exterior Ward term replaced by the contour above. It holds against every original spectator word.  In particular
$f,g$ have representation bounds $O(r^{1+\gamma})$ of orders at most
one and two, respectively. With upper endpoint $R$, the right inverses
of Lemma~\ref{nf:lem:euler} are
\[
 I_c F(r)=
 \begin{cases}
 r^c\displaystyle\int_0^r t^{-c-1}F(t)\,dt,&c<1+\gamma,\\[4pt]
 -r^c\displaystyle\int_r^R t^{-c-1}F(t)\,dt,&c>1+\gamma.
 \end{cases}
\]
These integrals satisfy $(T_r-c)I_cF=F$, and their absolute kernel bounds
give $I_cF=O(r^{1+\gamma})$ in the same representation seminorm.  Put
\[
 v=I_bf+I_bI_a(af+g).
\]
Applying $T_r-b$ gives $(T_r-b)v=f+I_a(af+g)$, hence
$(T_r-a)(T_r-b)v=T_r f+g$.  Also $v,T_r v=O(r^{1+\gamma})$ of order at most two.

Choose fixed nonnegative nonzero smooth kernels
$\widehat\eta_1,\widehat\eta_2$ with disjoint ordered supports in
$(1/2,1)$, put $\eta_\ell(t)=\widehat\eta_\ell(t/R)$, and let
\[
 M_{\ell1}=\int\eta_\ell(t)t^a\,\frac{dt}{t},\qquad
 M_{\ell2}=\int\eta_\ell(t)t^b\,\frac{dt}{t},\qquad
 W_\ell=\int\eta_\ell(t)[U(t)-v(t)]\,\frac{dt}{t}.
\]
The matrix $M$ is invertible: the ratios $M_{\ell2}/M_{\ell1}$ are
weighted averages of the strictly increasing function $t^{b-a}$ on
ordered disjoint supports. The change of variables $t=Ru$ shows that
$M=M_*\operatorname{diag}(R,R^{5/2})$, where $M_*$ is the fixed
invertible moment matrix of the two kernels on $(1/2,1)$. Thus
$M^{-1}=\operatorname{diag}(R^{-1},R^{-5/2})M_*^{-1}$.
The coefficient bounds below include these factors of the fixed $R$.
Define the local representations
\[
 \binom{A}{B}=M^{-1}\binom{W_1}{W_2},\qquad
 \widetilde U(r)=Ar+Br^{5/2}+v(r).
\]
The constant-coefficient distribution equation shows that
$U-v=A'r+B'r^{5/2}$ against each word in $\mathscr C_0$.  Its two window moments
identify $A'=A$ and $B'=B$, so $\widetilde U=U$ against that word.
The construction uses only original packets, at most one stress-contour
insertion in each summand, and at most two source derivatives.
Moreover,
\[
 \widetilde U(r)=O(r)
\]
in the local representation seminorm.  The equality initially follows
as a distribution in $\log r$; weak continuity of the local packets and the
weakly continuous integral formulas imply equality at every positive
radius.  The $O(r)$ bound applies to this source-tested integral representation.

\subsection{The coefficient representation and a uniform tail}

The zero-mode holomorphic null equation is
\begin{equation}\label{jp:eq:zero-mode-euler}
 T_r(T_r-p)P_0
 =-r(9-4T_r)\partial_z U-r^2\mathcal A P_{-2}.
\end{equation}
Replace $U$ by its local representative and put
\[
 f_0=4r\partial_z\widetilde U,
 \qquad
 g_0=-13r\partial_z\widetilde U-r^2\mathcal A P_{-2}.
\]
Then the right side is $T_r f_0+g_0$.  Both $f_0$ and $g_0$ have
representation bounds $O(r^2)$ of order at most three.  Derivatives of $\mathcal J$ act on the smooth kernel $(w-z)^{-1}$ and on the source expression, so each summand still contains at most one stress insertion.

For forcing of order $r^2$, the inverses $I_0,I_p$ of
Lemma~\ref{nf:lem:euler} both integrate from zero to $r$.  Define
\[
 v_0=I_p f_0+I_pI_0g_0.
\]
Then $T_r(T_r-p)v_0=T_r f_0+g_0$ and
\[
 v_0,T_r v_0=O(r^2)
\]
in the representation seminorm of order at most three.  Consequently
$P_0-v_0=C'+r^p\Psi'$ against each word in $\mathscr C_0$.  The leading fusion bound identifies $C'=C$ as a functional on $\mathscr C_0$.  Choose a nonnegative nonzero smooth
$\widehat\eta_0$ supported in $(1/2,1)$, put
$\eta_0(t)=\widehat\eta_0(t/R)$, and set
\[
 m_p=\int\eta_0(t)t^p\,\frac{dt}{t}>0,
 \qquad
 \mathfrak P
 =m_p^{-1}\int\eta_0(t)[P_0(t)-C-v_0(t)]\,\frac{dt}{t}.
\]
Here $m_p=R^p\int\widehat\eta_0(u)u^p\,du/u$, so its inverse is
another constant depending on the fixed $R$. This is a bounded local
integral representation of order at most three, made from original
fields and at most one stress insertion in each summand.  The window identity identifies $\Psi'=\mathfrak P$.
As before, weak continuity upgrades the equality to every positive
radius.  Thus, for every $Y\in\mathscr C_0$ supported outside $D$,
\begin{equation}\label{jp:eq:local-representative-tail}
 \begin{aligned}
 \left\langle r^{-p}(P_0(r)-C)Y\right\rangle
 &=\langle(\mathfrak P+\mathfrak E_r)Y\rangle,\\
 \mathfrak E_r&=r^{-p}v_0(r)=O_{\rm rep}(r^{1/2}).
 \end{aligned}
\end{equation}
The last bound is a local representation bound uniform over bounded
outer completions of its constituent original rows.  The expression on the
left is schematic field notation: $P_0$ and $C$ denote the corresponding
local packet and density source before the exterior completion by $Y$.
The correlation limit is the constructed one-slot $\Psi$, so
$\mathfrak P$ represents that insertion against the initial class.

The radial convergence in these formulas can be stated together.

\begin{lemma}[Absolute convergence of the radial representatives]
\label{jp:lem:radial-integrals}
Every radial integral defining $v$, $\widetilde U$, $v_0$,
$\mathfrak P$, and $\mathfrak E_r$ converges absolutely in the
source-tested row norm of its stated differential order. At every
positive value of its radial parameters, its grouped integrand is a
finite linear combination or a compact angular and contour integral
of separated words in $\mathscr C_0$, with source derivatives moved
to the test. Truncating all radial parameters away from zero and then
removing the truncations gives the same representative for every
order of these integrations.
\end{lemma}
\begin{proof}
For a grouped family with representation bound $F(t)=O(t^\beta)$,
the absolute kernel integrals for either right inverse satisfy
\begin{align*}
 r^c\int_0^r t^{\beta-c-1}\,dt
   &=\frac{r^\beta}{\beta-c},&&\beta>c,\\
 r^c\int_r^R t^{\beta-c-1}\,dt
   &=\frac{r^\beta-R^{\beta-c}r^c}{c-\beta}
     \le\frac{r^\beta}{c-\beta},&&\beta<c.
\end{align*}
The same inequalities hold for the source-tested row seminorm after
moving the finitely many source derivatives to the test. For the
first-mode forcing, $\beta=1+\gamma$: $I_a$ integrates
$t^{\gamma-1}$ at zero, while $I_b$ has lower endpoint $r>0$.
These estimates also apply to $I_bI_a(af+g)$ by iteration. The
window integrals for $A,B$ stay in $(R/2,R)$ and use the finite
matrix $M^{-1}$ at this fixed $R$.

For $f_0,g_0$ the exponent is $\beta=2$. The kernels of $I_0$
and $I_p$ are integrable against these bounds; the more singular
one is $t^{2-p-1}=t^{-1/2}$. Iterating the displayed inequalities
therefore gives $v_0=O(r^2)$ and
$r^{-p}v_0=O(r^{1/2})$ in the tested row norm. The window defining
$\mathfrak P$ has positive lower endpoint and its normalization
$m_p^{-1}$ is finite for the fixed $R$.

In each integrand the scalar and density points have distance $t>0$,
the stress point lies on the fixed separated contour, and every
exterior source lies outside $D$. Positive truncations consequently
use the correlations of $\mathscr C_0$ established in
Theorem~\ref{thm:scalarjoint}. The leading subtractions stay grouped:
\eqref{jp:eq:stress-angle-bound} bounds their norms before the radial
integration. These bounds give an integrable majorant for each
nested integral. The tails tend to zero in the same tested norm,
and the usual absolute-integrability argument proves Fubini and
independence of the truncation order. The compact-parameter
quadrature convergence of Section~\ref{jp:sec:local} identifies
these limits with the local integral representatives.
\end{proof}

\paragraph{Auxiliary choices.}
The contour, $R$, and the moment kernels may change the representative
as a formal local expression.  Its pairing with every word in $\mathscr C_0$ is fixed by the raw extraction limit.  For products, choice independence will follow by identifying each choice with the same joint raw limit.

\subsection{The local expression space and its completion}
\label{jp:sec:psi-tensorization}

We now complete the space of source-tested local expressions in the norm supplied by the preceding construction.

Fix mutually disjoint source caps $D_i$ and relatively compact source
patches $U_i\Subset D_i$, $1\le i\le m$.  All collision pairs associated
with $z_i\in U_i$ and all contours used in their representations lie in
$D_i$.  The contours are fixed curves, independent of the source
coordinates and of the collision radii.  They have positive distance
from the source patches and from the outer cuts $\partial D_i$.
All original spectator sources are outside these caps.

The local representatives require at most three source derivatives.
Indeed, $f,g$ in \eqref{jp:eq:first-mode-euler} use at most two;
the radial inverses and the moment matrix act only on radial
parameters and add none. The formulas for $f_0,g_0$ add at most one
source derivative. Derivatives of the contour kernel contribute
bounded smooth coefficients because the contour stays separated.
The norm convergence of parameter quadratures in
Section~\ref{jp:sec:local} uses one further test derivative.
We therefore fix the local smooth-test order
\begin{equation}\label{jp:eq:local-test-order}
 q=4.
\end{equation}
Every bound below uses this same order, independently of the collision
radius. Its constant depends on the fixed $R$ and geometric choices.

A finite local original-field expression is a finite linear combination
of separated words in the constructed fields inside one cap, with at
most three source derivatives, optionally integrated over compact
parameter sets on which all constituent insertions stay separated.
Source derivatives are understood distributionally. Thus an expression
of the form
\[
 V(z)=\sum_{|\alpha|\le3}\partial_z^\alpha
       \int_{\mathcal T_\alpha} V_\alpha(z,t)\,d\mu_\alpha(t)
\]
is evaluated against a source test $\varphi$ by moving every derivative
to $\varphi$ and to any displayed smooth coefficient. Here a real
multi-index is used for derivatives in the two source coordinates.
Each $V_\alpha(z,t)$ has an outgoing row on the fixed cut, with all
connectivity and parity labels retained. Additional derivatives of
a completed expression are evaluated by moving them to the joint
test, increasing its order by the number of derivatives.

The sufficient local bound is
\begin{equation}\label{jp:eq:tested-row-bound}
 \left\|\int_{U_i}\varphi(z)V(z)\,d^2z\right\|_{D_i,*}
 \le K\|\varphi\|_{C^q(U_i)}.
\end{equation}
The norm on the left is the upper completed-row norm, evaluated on the
same finite-mesh label space before taking the specified upper limits.
Consequently the bound controls every bounded exterior completion of the integrated row. Write $K_i(V)$ for the least constant $K$ in \eqref{jp:eq:tested-row-bound}; equivalently, take the supremum of its left side over all $\varphi\in C_c^\infty(U_i)$ with $\|\varphi\|_{C^q}\le1$. The patch, cut, and order $q$ are fixed when taking this seminorm.

We also admit limits of finite expressions that are Cauchy for the
bound \eqref{jp:eq:tested-row-bound}.  First identify expressions whose difference has seminorm zero, and then take the completion. Two approximation sequences represent the same element when their difference has limiting seminorm zero. The comparisons defining this space use the common finite-mesh record convention.  Absolutely convergent parameter
integrals define such elements by truncation, since their tails are
bounded by the corresponding integrals of the source-tested row
bounds.  Every bounded multilinear exterior completion extends to this
space by the same estimate.

\subsection{A tensor estimate}

\begin{lemma}[Disjoint local expressions]
\label{jp:lem:tested-row-tensor}
Suppose $V_i$ obeys \eqref{jp:eq:tested-row-bound} with constants $K_i$.
Fix a finite original spectator word $Y$ and a compact set of
separated source configurations. If $d_Y$ real spectator coordinates
are also tested, one may take
\begin{equation}\label{jp:eq:joint-test-order}
 N=6m+d_Y+1,\qquad
 p_N(\psi)=\max_{|\alpha|\le N}\|\partial^\alpha\psi\|_\infty.
\end{equation}
With $d_Y=0$ when the spectator coordinates are fixed, the estimate is
\begin{equation}\label{jp:eq:tested-row-tensor}
 \left|\left\langle V_1(z_1)\cdots V_m(z_m)Y;\psi\right\rangle\right|
 \le C_Y\left(\prod_{i=1}^m K_i\right)p_N(\psi).
\end{equation}
The same estimate holds for the completed local expressions, and
their correlations are independent of the particular finite-expression
approximations.
\end{lemma}

\begin{proof}
First use a product source test $\psi=\prod_i\varphi_i$ and keep
all finite-expression parameters in compact separated sets.  Sample
the disjoint caps separately.  The exterior percolation filling and
the final parity rule form a multilinear completion of norm at most
one.  The root normalizations and the rows of the fixed original spectators
give the finite factor $C_Y$.  Integrate each local source test before
gluing.  Finite-mesh variation duality and
\eqref{jp:eq:tested-row-bound} give
\[
 |\langle V_1\cdots V_mY;\prod_i\varphi_i\rangle|
 \le C_Y\prod_i K_i\|\varphi_i\|_{C^q}.
\]
The same inequality survives the regulator limits for $\mathscr C_0$.

For a general smooth joint test, take a finite partition of unity
subordinate to products of source patches and separated spectator
patches. On each product, use coordinate boxes and smooth cutoffs
equal to one on the test support, and expand the extended test in a
periodic Fourier series. Write $n$ for the full frequency vector,
of dimension $2m+d_Y$. A local factor of frequency $n_i$ has
$C^4$ norm at most $C(1+|n_i|)^4$. Their product is bounded by
$C(1+|n|)^{4m}$.

The original spectator completion has order zero on these separated
patches: disjoint root-arm extraction and the bounded scalar and
stress rows give a constant times the $L^1$ norm of its test, by
Lemma~\ref{lem:parity-completion} and Theorem~\ref{thm:scalarjoint}.
Its Fourier factors thus add no derivative loss. Repeated integration
by parts in a coordinate with largest $|n_j|$ bounds the Fourier
coefficient by $C p_N(\psi)(1+|n|)^{-N}$. Hence the sum of the
product estimates is bounded by
\[
 C_Y\Bigl(\prod_i K_i\Bigr)p_N(\psi)
       \sum_{n\in\mathbb Z^{2m+d_Y}}(1+|n|)^{4m-N}.
\]
The series converges whenever $N>4m+2m+d_Y$, giving
\eqref{jp:eq:joint-test-order} and \eqref{jp:eq:tested-row-tensor}.
If an identity contains a further total of $\ell$ source derivatives,
move them to the joint test and use $p_{N+\ell}$ instead.

Finally truncate each parameter integral and approximate each
completed local expression.  The multilinear telescoping identity
and the bound proved show that the resulting correlations
are Cauchy and do not depend on the approximations.  The same argument
justifies Fubini for every absolutely convergent local representation.
\end{proof}

\begin{lemma}[Local decomposition and its exterior testing class]
\label{jp:lem:local-decomposition}
Fix the caps, source patches, contours, moment kernels, and positive
radii $R$ used above. For each patch there are elements $V_i$ and
$E_{i,r}$ of the completed local expression space, with local test
order $q=4$, such that
\begin{align}
 K_i(V_i)&\le C_i,\label{jp:eq:psi-representative-bound}\\
 K_i(E_{i,r})&\le C_i r^{1/2},\qquad 0<r<r_0,
 \label{jp:eq:psi-error-representative-bound}
\end{align}
where $r_0$ and $C_i$ depend on the fixed choices, including $R$.
Define
\begin{equation}\label{jp:eq:raw-Q}
 Q_r(z)=r^{-3/2}\left[
  \frac{r^{5/4}}{2\pi}\int_0^{2\pi}
   E^\circ(z)\Phi(z+re^{i\theta})\,d\theta-C_\circ\Phi(z)
 \right].
\end{equation}
Then
\begin{equation}\label{jp:eq:psi-representative-identity}
 \left\langle Q_r(z_i)Y\right\rangle
 =\left\langle[V_i(z_i)+E_{i,r}(z_i)]Y\right\rangle
\end{equation}
in source distributions for every finite separated word
$Y\in\mathscr C_0$ outside $D_i$. The identity also holds for
source derivatives and absolutely convergent parameter integrals
of such words, with a fixed finite derivative order. Here absolute
convergence means integrability of the source-tested row bounds on
fixed exterior cuts; leading-subtracted packets are kept grouped
in those bounds. In particular, it holds when the exterior is a
finite product of completed local integral representatives in
disjoint caps outside $D_i$, together with a finite original
spectator word.
\end{lemma}
\begin{proof}
Take $V_i=\mathfrak P$ and $E_{i,r}=\mathfrak E_r$ from
\eqref{jp:eq:local-representative-tail} in the corresponding cap.
Lemma~\ref{jp:lem:radial-integrals} places both in the completed
expression space and gives the two bounds, with the test order
derived in \eqref{jp:eq:local-test-order}. Equation
\eqref{jp:eq:local-representative-tail} gives
\eqref{jp:eq:psi-representative-identity} against each finite
original word, at every positive $r$.

For a parameter integral of exterior words, first truncate to compact
parameter sets with all constituent points separated. Linearity,
finite quadrature convergence, and distributional integration by
parts give the identity at this truncation. The absolute exterior
row bounds, together with the fixed finite local bounds for $Q_r$,
$V_i$, and $E_{i,r}$, allow the truncation to be removed. In particular, \eqref{eq:leading-input} gives
\[
 K_i(Q_r)\le C_i r^{\gamma-3/2}<\infty
 \qquad\text{for each fixed }r>0.
\]
The bounds on $V_i,E_{i,r}$ are those above.

For several completed exterior representatives, approximate each by
finite original-field integrals at positive parameter truncations.
The identity holds for their product at every such approximation.
Lemma~\ref{jp:lem:tested-row-tensor}, followed by the finite
multilinear telescoping identity, shows that both sides converge
as the approximations converge in their respective tested row
seminorms. This proves the last assertion. The same argument gives
the claimed extension after source derivatives are transferred to
the joint test.
\end{proof}

\subsection{Joint extraction}

\begin{theorem}[Any fixed finite number of separated new insertions]
\label{jp:thm:joint-psi}
Fix $m<\infty$, separated centers $z_1,\ldots,z_m$, and a finite
separated original spectator word $Y$.  Remove the mesh and all source regulators of the fields in $\mathscr C_0$ at fixed positive collision radii.  Then
\begin{equation}\label{jp:eq:joint-psi-limit}
 \lim_{r_1,\ldots,r_m\downarrow0}
 \left\langle\prod_{i=1}^m Q_{r_i}(z_i)Y\right\rangle
 =\left\langle\Psi(z_1)\cdots\Psi(z_m)Y\right\rangle
\end{equation}
exists in source distributions at arbitrary relative rates of the
collision radii.  On each compact separated configuration set,
\begin{equation}\label{jp:eq:joint-psi-error}
 \left\langle\prod_{i=1}^m Q_{r_i}(z_i)Y\right\rangle
 =\left\langle\Psi(z_1)\cdots\Psi(z_m)Y\right\rangle
   +O_{\mathcal D'}\!\left(\sum_{i=1}^m r_i^{1/2}\right).
\end{equation}
The error is bounded using the seminorm $p_N$ in
\eqref{jp:eq:joint-test-order}. Its constant depends on $m$, the
spectator word, the compact separation geometry, and the fixed
auxiliary radii $R$ and kernels.
The definition agrees with the previous one-source insertion,
is symmetric under permuting the new slots, and is independent of
the auxiliary caps, fixed contours, radial windows, and integration
cutoffs used in the local representations.  All iterated limits of
the disjoint collision radii have the same value.
\end{theorem}

\begin{proof}
Define the proposed right side by
\[
 \langle\Psi(z_1)\cdots\Psi(z_m)Y\rangle
 :=\langle V_1(z_1)\cdots V_m(z_m)Y\rangle.
\]
Lemma~\ref{jp:lem:tested-row-tensor} makes this definition meaningful.
It remains to identify it with the original joint extraction.
All equalities can first be made in joint source and displacement
distributions. The positive-displacement continuity established at the start of this section then gives joint weak continuity at each
positive displacement tuple. The local representations inherit that
continuity by compact truncation and the uniform grouped tail bounds.
Hence their restrictions to the angular integrations and all positive
collision radii agree with the correlations defined by the lattice prescription.

At fixed positive $r_1,\ldots,r_m$, every remaining raw factor
$Q_{r_j}$ is an angular integral of a finite linear combination of
separated words in $\mathscr C_0$ and has a finite tested row bound.
Apply Lemma~\ref{jp:lem:local-decomposition} to the first slot.
Its exterior is a product of these finite-radius expressions and
the original word $Y$, so the identity replaces $Q_{r_1}$ by
$V_1+E_{1,r_1}$. For the second slot the exterior also contains
this completed representative in the disjoint first cap. The last
assertion of the lemma applies: truncate that representative
to finite original-field integrals, use the identity on every
constituent, and remove the truncation using the tensor estimate.
The bound of any raw factor still present is used only at its fixed
positive radius.

Repeating this operation for all $m$ slots gives the exact identity
of tested correlations
\begin{equation}\label{jp:eq:joint-representation}
 \left\langle\prod_{i=1}^m Q_{r_i}(z_i)Y\right\rangle
 =\left\langle\prod_{i=1}^m
       [V_i(z_i)+E_{i,r_i}(z_i)]Y\right\rangle.
\end{equation}
Expand the right side by subsets.  Every nonempty error subset $S$
is bounded by
\[
 C_{m,Y}\left(\prod_{i\in S}r_i^{1/2}\right)p_N(\psi),
\]
using \eqref{jp:eq:psi-representative-bound},
\eqref{jp:eq:psi-error-representative-bound}, and the tensor lemma.
For $0<r_i\le r_0$ these finitely many terms have total bound
$C_{m,Y}\sum_i r_i^{1/2}p_N(\psi)$, after absorbing fixed powers of
$r_0$ into the constant.  This proves
\eqref{jp:eq:joint-psi-error} and the unrestricted joint limit.

For $m=1$, the limit is the previously extracted coefficient, since
both are limits of the same raw $Q_r$.  Symmetry follows from symmetry
of the original separated correlations before any collision.
Two choices of local representation both approximate the same raw
joint correlation with an error tending to zero; their limits are
therefore identical.  For any fixed positive values of the other radii, the exact product
representation also gives the one-radius limit by replacing its factor
$V_i+E_{i,r_i}$ with $V_i$. Repeating this observation proves existence
of every iterated limit and equality with the joint limit. 
\end{proof}

\subsection{Covariance and Ward identities of the joint fields}\label{jp:sec:joint-covariance}

\begin{corollary}[Covariance, Ward identities, and scalar null identities for the enlarged class]
\label{cor:joint-structure}
Let $\mathscr C_1$ be the class defined in \eqref{eq:joint-class-main}.
These plane correlations are jointly M\"obius covariant in every $\Psi$ slot, with weights $(77/96,77/96)$. Let $f$ be a M\"obius transformation, regular at the displayed sources. With spherical charts used at infinity and the established transformation factors of the spectator word $Y$ understood,
\begin{equation}\label{eq:joint-covariance-main}
 \left\langle\prod_{i=1}^m\Psi(z_i)Y\right\rangle
 =\prod_{i=1}^m|f'(z_i)|^{77/48}
    \left\langle\prod_{i=1}^m\Psi(f(z_i))f_*Y\right\rangle.
\end{equation}
Here $f_*Y$ denotes the spectator word at its image points, with its primary transformation factors included. For a separated stress point $w$,
\begin{equation}\label{eq:joint-ward-main}
 \left\langle T(w)\prod_{i=1}^m\Psi(z_i)Y\right\rangle
 =\left[\sum_{i=1}^m
   \left\{\frac{77/96}{(w-z_i)^2}
          +\frac{1}{w-z_i}\partial_{z_i}\right\}
      +\mathcal D_w^Y\right]
    \left\langle\prod_{i=1}^m\Psi(z_i)Y\right\rangle,
\end{equation}
where $\mathcal D_w^Y$ is the Ward sum over the $Y$ slots in \eqref{eq:joint-Ward-main}. The antiholomorphic identity and the finite zero-central-term Ward hierarchy hold as well. For every $Y_1\in\mathscr C_1$ separated from $z$,
\begin{equation}\label{eq:joint-null-main}
 \left\langle\mathcal N_z\Eo(z)Y_1\right\rangle=0,
 \qquad
 \left\langle\mathcal N_{\bar z}\Eo(z)Y_1\right\rangle=0.
\end{equation}
These are correlation identities in source distributions. Correlations vanish when the total number of $\Phi$ and $\Psi$ slots is odd.
\end{corollary}

The joint construction extends the one-slot primary identities as well
as the one-slot limit.  Equality of local representations is preserved under disjoint gluing.
If two admissible local integral representations have equal pairings
with every original spectator word, then they have equal pairings with any
finite collection of admissible local representations in disjoint caps.
To prove this, truncate all other representations to finite original-field
integrals, use the given identity for each constituent, move source
derivatives to the joint test, and then remove the truncations using
the absolute tensor bound.

\subsubsection{Conformal transport}

Let $f$ be a M\"obius map, and choose the source caps with closures away from its pole in a fixed spherical chart.  Transport a local coefficient representation
term by term using the constructed covariance of the original fields.
To control the radial integrals after transport, write $\lambda=f'(z)$ and $s=te^{i\theta}$. The normalized
packet is transported to
\[
 |\lambda|^{5/48}(1+O(t))
 |f(z+s)-f(z)|^{5/4}
 E^\circ(f(z))\Phi(f(z+s)).
\]
The target leading-row estimate is uniform in the displacement angle
and in lengths comparable with $t$.  Consequently every transported
nonzero original Fourier mode is $O(t^\gamma)+O(t)=O(t^\gamma)$:
the angle-independent leading density term cancels, and the smooth
transport multiplier contributes only $O(t)$.  This is precisely the
bound needed in the radial integrals.  For source derivatives, first transport the entire grouped packet and change the source variable; then transfer each derivative to the transported smooth test and its coefficients. This retains the grouped $O(t^\gamma)$ bound with a finite test order. Fixed stress contours transform to fixed separated smooth contours, whose kernels remain bounded.
Hence the transported coefficient and error representations have the
same finite source-test order and integrable radial bounds as before.

Theorem~\ref{nf:thm:primary} identifies two local representations in the target chart: the transported representative of $\Psi(z)$ and $|f'(z)|^{77/48}\Psi(f(z))$.  Their equality against words in $\mathscr C_0$
extends to products by the closure observation.  For $Y=\prod_jX_j(\xi_j)$, with weights $(h_j,\bar h_j)$, this gives
\begin{align*}
 &\left\langle\prod_{i=1}^m\Psi(z_i)\prod_jX_j(\xi_j)\right\rangle\\
 &\quad=\prod_{i=1}^m|f'(z_i)|^{77/48}
   \prod_j f'(\xi_j)^{h_j}\overline{f'(\xi_j)}^{\bar h_j}
   \left\langle\prod_{i=1}^m\Psi(f(z_i))
                      \prod_jX_j(f(\xi_j))\right\rangle.
\end{align*}
This proves M\"obius covariance of the joint plane correlations in source distributions.

\subsubsection{Local conformal charges and the Ward identity}

Use the proved independence of the auxiliary caps to choose nested caps
$D_i^-\Subset D_i$, with the larger $D_i$ still mutually disjoint. Construct
the coefficient representative using the inner outgoing cut $\partial D_i^-$,
and place a fixed contour $\Sigma_i$ in the collar
$D_i\setminus\overline{D_i^-}$. It encloses every constituent of that
representative, including its first stress contour, and stays a positive
distance from them. Thus $T(\zeta)$ for $\zeta\in\Sigma_i$ is an admissible
exterior spectator from $\mathscr C_0$ for the representative identity at the inner cut.
Complete the resulting local expression to the outer cut $\partial D_i$
before the final gluing. If $v$ is holomorphic inside $\Sigma_i$, define
\[
 \mathcal Q_v^{(i)}
 =\frac{1}{2\pi i}\int_{\Sigma_i}v(\zeta)T(\zeta)\,d\zeta.
\]
The extra stress row is bounded on this fixed separated contour.  The
one-slot Ward identity, integrated in $\zeta$, gives against every original
exterior word
\[
 \langle\mathcal Q_v^{(i)}\Psi(z_i)Y\rangle
 =\left[h_\Psi v'(z_i)+v(z_i)\partial_{z_i}\right]
   \langle\Psi(z_i)Y\rangle,
 \qquad h_\Psi=77/96.
\]
The original exterior terms integrate to zero because they are analytic
inside $\Sigma_i$.  Both sides have admissible local representations;
the closure observation therefore extends this local-charge identity
with arbitrary finitely many other $\Psi$ representatives outside
the cap.

In the plane, for an external stress point $w$, use
$v(\zeta)=(w-\zeta)^{-1}$ separately on all source caps.  The original Ward
identity expresses its action on each finite original-field approximation
as the sum of these local charges and the ordinary original-spectator
contributions.  Absolute convergence permits the approximation limits.
The local-charge formula consequently yields
\[
 \left\langle T(w)\prod_{i=1}^m\Psi(z_i)Y\right\rangle
 =\left[\sum_{i=1}^m
   \left\{\frac{77/96}{(w-z_i)^2}
          +\frac{1}{w-z_i}\partial_{z_i}\right\}
     +\mathcal D_w^Y\right]
   \left\langle\prod_{i=1}^m\Psi(z_i)Y\right\rangle.
\]
The antiholomorphic identity follows by the same argument.  Additional
finite stress insertions can be included in $Y$ from the outset, so
the established zero-central-term Ward hierarchy extends to the
joint $\Psi$ class.  All source points remain separated in these identities.

\subsubsection{The common null identity and parity}

For the enlarged class $\mathscr C_1$ in \eqref{eq:joint-class-main},
the existing scalar null identity extends to
$Y\in\mathscr C_1$:
\[
 \left\langle\mathcal N_z\Eo(z)Y\right\rangle=0,
\]
and likewise for the conjugate. Indeed, realize the stress descendant
by a fixed contour in a cap around $z$, separated from all other caps.
Both the contour and the source derivative give controlled local
source distributions. Apply the original null identity with all other
coefficient representations truncated to finite original packets, and
remove the truncations using the same tensor bound. The resulting identity holds in source distributions.

Every raw $Q_r$ has one odd cluster-sign mark. Scalar and stress
sources are even. The joint limit therefore preserves the rule that
a correlation is zero when the total number of $\Phi$ and $\Psi$
slots is odd. For example, pure odd-point $\Psi$ correlations vanish,
whereas the two-point function in Section~\ref{jp:sec:joint-psi-two-point} is nonzero.
Together these identities and the parity rule prove Corollary~\ref{cor:joint-structure}.

\subsection{Removing the known quadratic descendant}

The raw regulator $Q_r$ contains the descendant error
$25\CC r^{1/2}\partial_z\partial_{\bar z}\Phi$. The same representative
argument can keep this term explicit. In the first-mode construction,
the conjugate null equation identifies its coefficient
$A=-5\partial_{\bar z}C$ against original spectators, as in
\eqref{nf:eq:mode-minus-one}. Replace that coefficient in the representative
by this original density derivative. The remaining terms satisfy
\[
 \widetilde U=-5r\partial_{\bar z}C+O_{\rm rep}(r^{1+\gamma}).
\]
Substitution in the zero-mode equation and its integrable right inverse gives
\[
 v_0=25r^2\partial_z\partial_{\bar z}C
             +O_{\rm rep}(r^{2+\gamma}).
\]
The leading terms of $f_0,g_0$ are respectively $-20r^2\partial_z\partial_{\bar z}C$ and $65r^2\partial_z\partial_{\bar z}C$, so $T_rf_0+g_0$ has coefficient $25$. The coefficient remains $25$ after inversion because $T_r(T_r-3/2)$ acts on $r^2$ by
$2(2-3/2)=1$. Thus the improved regulator
\begin{equation}\label{jp:eq:improved-regulator}
 \widehat Q_r=Q_r-25\CC r^{1/2}\partial_z\partial_{\bar z}\Phi
\end{equation}
has an equivalent coefficient representative with error $O_{\rm rep}(r^{1/2+\gamma})$. Equality against words in $\mathscr C_0$ and the joint independence of representatives show that it defines the same joint field.
This proves the sharpening in Theorem~\ref{thm:joint-psi}: the tensor argument improves \eqref{eq:joint-error-main} to
$O_{\D'}(\sum_i r_i^{1/2+\gamma})$ for products of $\widehat Q_{r_i}$.
The sharpened estimate uses the same source-distribution topology.

\section{Nonvanishing and low-point normalizations}\label{sec:normalization}
A local field becomes concrete when its correlations can be measured against simple configurations. The four-point formula of Section~\ref{sec:fourpoint} gives such measurements for $\Psi$: first a three-point correlation that detects it, then the coefficient of its two-point function.

\subsection{A finite-point detector for the extracted field}
Take distinct finite points $0,w,u$ and set
\[
 G(s)=\langle\Eo(w)\Phi(u)\Eo(0)\Phi(s)\rangle.
\]
The map
\begin{equation}\label{eq:detector-map}
 g(\zeta)=\frac{(\zeta-s)(u-w)}{(\zeta-w)(u-s)}
\end{equation}
sends $w,u,s$ to $\infty,1,0$ and sends zero to
$t=s(u-w)/[w(u-s)]$. Covariance of the constructed scalar and density fields gives
\begin{equation}\label{eq:finite-four-prefactor}
 G(s)=|w|^{-2y}|u-s|^{-2x}F(t,\bar t).
\end{equation}
To check the pole normalization, write $a_0=(u-w)/(u-s)$ and
$g'(\zeta)=a_0(s-w)/(\zeta-w)^2$. The scalar factor at the pole $w$ is $|a_0(w-s)|^{-y}$; its product with the factor at zero leaves $|w|^{-2y}$. The product of the two density factors is $|u-s|^{-2x}$.

Multiplying \eqref{eq:finite-four-prefactor} by $|s|^y$, the first block is real analytic in $s,\bar s$ near zero. Its angular average contains only even integer powers of $|s|$. The second block is $|s|^{3/2}$ times a real-analytic factor whose leading coefficient is
\begin{equation}\label{eq:detector-coefficient}
 -\kk^2\CC^2|w|^{-2y}|u|^{-2x}
 \left|\frac{u-w}{wu}\right|^{3/2-y}.
\end{equation}
Since $3/2-y=1/4$, the extraction formula and translation give
\begin{equation}\label{eq:nonzero-detector}
 \langle\Psi(z)\Eo(w)\Phi(u)\rangle
 =-\kk^2\CC^2
 \frac{|w-u|^{1/4}}{|z-w|^{11/4}|z-u|^{11/24}}.
\end{equation}
The strict positivity of $\CC$ makes this a nonzero matrix element. This completes the nonvanishing assertion in Theorem~\ref{thm:psi}.

With the extraction normalization fixed in \eqref{eq:joint-Q-main}, the mixed detector coefficient satisfies
\begin{equation}\label{eq:intro-ratio}
 \frac{C_{\Psi\Eo\Phi}}{C_{\Eo\Phi\Phi}^{\,2}}
 =-\kk^2
 =-\frac{25}{144}\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^4.
\end{equation}
Here the numerator denotes the coefficient in \eqref{eq:main-detector} and the denominator is $\CC^2$. The normalization of $\Psi$ is fixed by the extraction, so this ratio has no remaining rescaling freedom.

\subsection{The two-point normalization from two disjoint collisions}
\label{jp:sec:joint-psi-two-point}

Two disjoint scalar--density pairs give the two-point correlation of $\Psi$. The explicit four-point formula permits both radii to tend to zero together, at arbitrary relative rates, and gives a pointwise error estimate.

Write
\[
 x=\frac5{48},\qquad y=\frac54,\qquad p=\frac32,\qquad
 \kk=\frac5{12}
       \left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2,
\]
and retain the disk-response amplitude $\CC>0$ in \eqref{eq:three-input}.
For a positive collision radius $r$, after the mesh and original source
regulators have been removed, put
\begin{equation}\label{jp:eq:two-point-Q}
 Q_r(z)=r^{-p}\left[
       \frac{r^y}{2\pi}\int_0^{2\pi}
           E^\circ(z)\Phi(z+r e^{i\theta})\,d\theta
       -C_\circ\Phi(z)\right].
\end{equation}
Every correlation of finitely many such expressions at positive,
separated radii is a finite linear combination
and angular integral of original-field correlations.

\begin{proposition}[Two-point normalization and a joint error bound]
\label{jp:prop:joint-psi-two-point}\label{cor:joint-two-point}
For distinct points $z,w$, the two-source extraction satisfies
\begin{equation}\label{jp:eq:joint-psi-two-point}
 \lim_{r,\rho\downarrow0}
       \langle Q_r(z)Q_\rho(w)\rangle
 =\langle\Psi(z)\Psi(w)\rangle
 =-\kk^2 C_\circ^2|z-w|^{-77/24}.
\end{equation}
The limit holds at arbitrary relative rates.  If
$r,\rho\le c|z-w|$ for a sufficiently small fixed $c>0$, then
\begin{align}
 &\left|\langle Q_r(z)Q_\rho(w)\rangle
        +\kk^2 C_\circ^2|z-w|^{-77/24}\right|
 \notag\\[-2pt]
 &\hspace{10mm}\le
 C|z-w|^{-77/24}
 \left[
       \frac{\sqrt{r\rho}}{|z-w|}
       +\frac{r^2+\rho^2}{|z-w|^2}
 \right].\label{jp:eq:joint-psi-two-point-error}
\end{align}
Here $C$ depends on the fixed normalization and on $c$, and the estimate
is uniform on compact separated sets of $z,w$.
\end{proposition}

\begin{proof}
By translation, take $z=0$ and write $d=w\ne0$.  Place the two density
points at $s$ and $d+t$, where $|s|,|t|\ll|d|$. In the generic
cross-ratio formula \eqref{eq:intro-crossratio}, choose the density
labels $u=d+t$ and $v=s$. The finite-point transport used in
Theorem~\ref{thm:four} then gives
\begin{equation}\label{jp:eq:two-collision-four-point}
 \begin{aligned}
 G(s,t)&=\langle E^\circ(0)\Phi(s)
                    E^\circ(d)\Phi(d+t)\rangle\\
       &=|d|^{-2y}|d+t-s|^{-2x}F(\xi,\bar\xi),\qquad
 \xi=\frac{st}{d(d+t-s)}.
 \end{aligned}
\end{equation}
The hypergeometric functions in \eqref{eq:blocks}, with the 
normalization established in Theorem~\ref{thm:four}, are
\begin{align*}
 F(\xi,\bar\xi)
 &=C_\circ^2\bigl(|f_0(\xi)|^2-\kk^2|f_1(\xi)|^2\bigr),\\
 f_0(\xi)&=[\xi(1-\xi)]^{-5/8}U_0(\xi),
 &U_0(\xi)&={}_2F_1\left(-\frac54,\frac34;\frac14;\xi\right),\\
 f_1(\xi)&=[\xi(1-\xi)]^{-5/8}\xi^{3/4}U_1(\xi),
 &U_1(\xi)&={}_2F_1\left(-\frac12,\frac32;\frac74;\xi\right).
\end{align*}
In particular $U_0(0)=U_1(0)=1$.  Analytic branches can be chosen on a
fixed neighborhood of $(s,t)=(0,0)$; the absolute-value expressions
below are independent of those local branch choices.

Normalize both pairs at once:
\[
 N(s,t)=|st|^yG(s,t).
\]
Substitution gives the exact decomposition
\begin{equation}\label{jp:eq:two-collision-analytic-decomposition}
 N(s,t)=A(s,t)+|st|^p B(s,t),
\end{equation}
where
\begin{align}
 A(s,t)
 &=C_\circ^2|d|^{-y}|d+t-s|^{y-2x}
       |1-\xi|^{-y}|U_0(\xi)|^2,\label{jp:eq:two-collision-A}\\
 B(s,t)
 &=-\kk^2C_\circ^2|d|^{-(y+p)}
       |d+t-s|^{y-p-2x}
       |1-\xi|^{-y}|U_1(\xi)|^2.\label{jp:eq:two-collision-B}
\end{align}
Both $A$ and $B$ are real analytic in
$(s,\bar s,t,\bar t)$ near the origin.  Their relevant values are
\begin{align*}
 A(0,t)&=C_\circ^2|d|^{-y}|d+t|^{y-2x},\\
 A(s,0)&=C_\circ^2|d|^{-y}|d-s|^{y-2x},\\
 A(0,0)&=C_\circ^2|d|^{-2x},\\
 B(0,0)&=-\kk^2 C_\circ^2|d|^{-2(x+p)}.
\end{align*}
The first three expressions are the terms in the
leading fusion and the density two-point normalization.  Consequently,
expanding the two brackets in \eqref{jp:eq:two-point-Q}, and using the
known scalar--density three-point function for the two cross terms,
gives the exact identity
\begin{align}
 \langle Q_r(0)Q_\rho(d)\rangle
 &=r^{-p}\rho^{-p}
    \frac1{(2\pi)^2}\int_0^{2\pi}\int_0^{2\pi}
    \bigl[A(s,t)-A(0,t)-A(s,0)+A(0,0)\bigr]
    \,d\theta\,d\varphi\notag\\
 &\quad+\frac1{(2\pi)^2}\int_0^{2\pi}\int_0^{2\pi}
    B(s,t)\,d\theta\,d\varphi,
 \qquad s=re^{i\theta},\quad t=\rho e^{i\varphi}.
 \label{jp:eq:two-collision-exact-subtraction}
\end{align}

Under the two independent angular averages, a
real-analytic monomial $s^a\bar s^b t^c\bar t^e$ survives only
when $a=b$ and $c=e$.  The four-term subtraction in the first integral
also removes every monomial independent of either pair of variables.
Thus its first possible surviving term has $a=b=c=e=1$, and that
integral is $O(r^2\rho^2)$.  The second integral is
$B(0,0)+O(r^2+\rho^2)$.  Since $2-p=1/2$, division of the first
integral by $r^p\rho^p$ gives $O(\sqrt{r\rho})$.  This proves a joint
limit, without restricting $r/\rho$.

For the scale-explicit estimate, apply these convergent power-series
bounds to $s/d$ and $t/d$ on a fixed polydisk.  The first integral is
bounded by
$C|d|^{-2x}(r/|d|)^2(\rho/|d|)^2$, and the second differs from
$B(0,0)$ by at most
$C|d|^{-2(x+p)}(r^2+\rho^2)/|d|^2$.
Equation~\eqref{jp:eq:joint-psi-two-point-error} follows, because
$2(x+p)=77/24$.
\end{proof}

\paragraph{Sign convention.}
The coefficient in \eqref{jp:eq:joint-psi-two-point} is negative. Its sign and magnitude are fixed by the specified signed disk-response extraction, with the same normalization in each new slot.

\paragraph{Normalization and order of limits.}
The mesh and the scalar and density regulators are removed at fixed nonzero $s,t$ first. The two collision radii $r,\rho$ then tend to zero while the centers $z,w$ remain separated. This is the order of limits used in Theorem~\ref{jp:thm:joint-psi}.

\subsection{The scalar vacuum channel}
The local regulators \eqref{eq:source} have mean zero and depend on independent sets of Bernoulli variables when their disks are disjoint. Hence every separated scalar vacuum product vanishes, including $\langle\Eo\Eo\rangle$. Density spectators depend on connections through both source regions, so the mixed correlation $F$ can be nonzero.

The two blocks exhibit the same cancellation in the $\Eo\Eo$ channel. Put $r_\Gamma=\Gamma(1/4)/\Gamma(3/4)$. The magnitudes of the constant leading terms of the two blocks at infinity are
\[
 a_0=\frac{2r_\Gamma}{\sqrt\pi},\qquad
 a_1=\frac{24}{5r_\Gamma\sqrt\pi},\qquad a_0=\kk a_1.
\]
Thus the candidate identity contribution cancels:
\begin{equation}\label{eq:vacuum-cancel}
 A_0a_0^2+A_1a_1^2=0.
\end{equation}
This agrees with the exact scalar vacuum property and checks the relative normalization of the two blocks.

\subsection{Two scalar sources approach the stress channel}
\label{subsec:scalar-scalar-stress}

When two circular obstacles approach one another, their joint effect on a
distant connection first records the direction between their centers.
The constant term cancels, and the surviving angular dependence is that
of the stress tensor. We compute its coefficient in the two-density
correlations of Theorem~\ref{thm:four}. Keep $r_\Gamma$, $a_0$ and $a_1$ from
the preceding subsection.

\begin{proposition}[The two-scalar collision with two densities]
\label{prop:scalar-scalar-stress}
The mixed four-point function of Theorem~\ref{thm:four} satisfies
\begin{equation}\label{eq:scalar-infinity-asymptotic}
 F(\eta,\bar\eta)
 =\frac5{16}\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2
       \CC^2\operatorname{Re}(\eta^{-2})
   +O(|\eta|^{-3}),\qquad |\eta|\longrightarrow\infty.
\end{equation}
The numerical coefficient is $2.735549519033\ldots$.
Consequently, as $w\to z$ with $z,u,v$ distinct,
\begin{align}
 &\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle\notag\\
 &\quad=3\left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2
       \CC^2|w-z|^{-5/2}
       \bigl[(w-z)^2\langle T(z)\Phi(u)\Phi(v)\rangle\notag\\
 &\hspace{48mm}
       +(\bar w-\bar z)^2
          \langle\bar T(z)\Phi(u)\Phi(v)\rangle\bigr]
       +O(|w-z|^{1/2}).\label{eq:scalar-scalar-stress}
\end{align}
The error is locally uniform in separated triples $(z,u,v)$. All source
regulators are removed at each fixed nonzero separation $|w-z|$ before
the collision is taken.
\end{proposition}

\begin{proof}
Continue the two blocks in \eqref{eq:blocks} from $0<\eta<1$ through the
upper half-plane to the negative real axis. Their constant limits there
are $e^{-5\pi i/8}a_0$ and $e^{\pi i/8}a_1$, respectively. The leading
terms of the resonant hypergeometric expansion at infinity give
\[
 a_0=\frac{\Gamma(1/4)}{\Gamma(3/4)\Gamma(3/2)},\qquad
 a_1=\frac{\Gamma(7/4)}{\Gamma(3/2)\Gamma(9/4)};
\]
these are the constants evaluated above. The expansion is the
integer-difference case of the Gauss continuation formula
\cite[15.8.8 and Section~15.12(i)]{DLMF}. Normalize the two solutions on
this branch by
\[
 q_0(\eta)=e^{5\pi i/8}f_0(\eta)/a_0,\qquad
 q_1(\eta)=e^{-\pi i/8}f_1(\eta)/a_1.
\]
Both tend to one as $\eta=-R$ with $R\to\infty$, and both are real on
that ray. Since $a_0=\kk a_1$, the four-point formula becomes
\begin{equation}\label{eq:scalar-infinity-normalized}
 F=\CC^2a_0^2\bigl(|q_0|^2-|q_1|^2\bigr).
\end{equation}

For functions of $R$, write their Wronskian as
$\mathcal W(g,h)=gh'-g'h$, where the prime is the $R$ derivative.
The differential equation \eqref{eq:four-ODE}, or Abel's identity
applied to it, gives
\begin{equation}\label{eq:scalar-infinity-wronskian}
 \mathcal W\bigl(q_0(-R),q_1(-R)\bigr)
 =\frac{3}{4a_0a_1}[R(1+R)]^{-3/2}.
\end{equation}
The constant $3/4$ follows directly from the exponents $-5/8$ and $1/8$
and the unit leading coefficients of the blocks at zero; compare
\cite[15.10.3]{DLMF}.

The exponents of \eqref{eq:four-ODE} at infinity are $0$ and $-2$.
Substituting a Frobenius expansion with constant term one shows that
the coefficient of $\eta^{-1}$ is zero and that the logarithmic term
is $-(5/128)\eta^{-2}\log(-\eta)$. In particular,
$q_j(-R)=1+O(R^{-2}\log R)$. For large $R$ the function $q_0(-R)$ is
nonzero, so integration of \eqref{eq:scalar-infinity-wronskian}, with
the ratio tending to one at infinity, gives
\[
 1-\frac{q_1(-R)}{q_0(-R)}
 =\frac{3}{4a_0a_1}\int_R^\infty
   \frac{[t(1+t)]^{-3/2}}{q_0(-t)^2}\,dt
 =\frac{3}{8a_0a_1}R^{-2}+O(R^{-3}).
\]
The normalized constant terms, and hence the logarithmic terms, cancel
in $q_0-q_1$. The decaying Frobenius solution therefore gives
\[
 q_0(\eta)-q_1(\eta)
 =\frac{3}{8a_0a_1}\eta^{-2}+O(|\eta|^{-3})
 =\frac{5\pi}{128}\eta^{-2}+O(|\eta|^{-3}).
\]
These expansions hold on closed angular sectors of the chosen branch.
The single-valued four-point function is covered by finitely many such
sectors. Substitution in \eqref{eq:scalar-infinity-normalized} yields
\[
 F=\CC^2\frac{3a_0}{4a_1}\operatorname{Re}(\eta^{-2})
       +O(|\eta|^{-3}),
 \qquad
 \frac{3a_0}{4a_1}=\frac34\kk=\frac5{16}r_\Gamma^2,
\]
which proves \eqref{eq:scalar-infinity-asymptotic}.

In the original coordinates use the cross ratio
\eqref{eq:intro-crossratio}. Conformal covariance and the forcing
identity identify the normalized mixed correlation as
\[
 \frac{\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle}
      {\langle\Phi(u)\Phi(v)\rangle}
 =|z-w|^{-5/2}F(\eta,\bar\eta).
\]
As $w\to z$,
\[
 \eta^{-2}
 =(w-z)^2\frac{(u-v)^2}{(z-u)^2(z-v)^2}+O(|w-z|^3).
\]
The one-stress Ward identity is
\begin{equation}\label{eq:scalar-channel-stress-check}
 \frac{\langle T(z)\Phi(u)\Phi(v)\rangle}
      {\langle\Phi(u)\Phi(v)\rangle}
 =\frac5{96}\frac{(u-v)^2}{(z-u)^2(z-v)^2},
\end{equation}
with the conjugate formula for $\bar T$
\cite[Appendix~A.2, (A.6), and Appendix~B.3, (B.4)]{StressPaper}.
Combining these equations proves \eqref{eq:scalar-scalar-stress}, since
$(5/16)/(2\cdot5/96)=3$. The same computation gives the stated uniformity
and error on every compact set of separated triples.
\end{proof}

The identity contribution in this channel is zero by
\eqref{eq:vacuum-cancel}. Its first nonzero terms have the stress weights
$(2,0)$ and $(0,2)$: after $w-z=\rho e^{i\theta}$, their angular factors
are $e^{2i\theta}$ and $e^{-2i\theta}$ and their size is $\rho^{-1/2}$.
Equation~\eqref{eq:scalar-scalar-stress} identifies their action on two
density insertions with the stress sources of Paper~I. This
exhibits the $c=0$ structure discussed in \cite[Section~2.5]{StressPaper}:
the stress source has vanishing vacuum correlations and a nonzero Ward
action on density observations.

\section{Two-point connections and two small obstacles}
\label{prob:section}\label{sec:probabilities}

A connection can pass through two small regions in different ways. The regions may form successive bottlenecks, so that either obstacle destroys the connection, or they may provide alternative routes, so that both obstacles are needed. The mixed four-point function measures the signed balance between these two possibilities. Throughout this section, $y=5/4$ and $x=5/48$.

Let $u,v,z,w$ be four distinct points of the plane. At mesh $a$, choose
vertices $u^a,v^a$ tending to $u,v$, and let
\[
 C=\{u^a\leftrightarrow v^a\},\qquad p_0^a=\mathbb P_a(C).
\]
For disjoint disks $D_z=B_\varepsilon(z)$ and $D_w=B_\delta(w)$,
whose cell approximations avoid the two marked sites, write $C_z,C_w,C_{zw}$
for the events that an open connection from $u^a$ to $v^a$ exists avoiding,
respectively, $D_z$, $D_w$, and $D_z\cup D_w$. Define
\begin{equation}\label{prob:q}
 q_z^a=\frac{\mathbb P_a(C_z)}{p_0^a},\qquad
 q_w^a=\frac{\mathbb P_a(C_w)}{p_0^a},\qquad
 q_{zw}^a=\frac{\mathbb P_a(C_{zw})}{p_0^a}.
\end{equation}
All three are conditional probabilities given $C$. They concern the
existence of an avoiding path in the whole cluster. Closing every site in the forbidden set gives precisely the same
connection event.
The forced-closed interpretation follows from the Bernoulli identity \eqref{eq:forcing}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 openpath/.style={blue!65!black,line width=1.2pt},
 obstacle/.style={draw=orange!80!black,fill=orange!20,fill opacity=.7}]
 \begin{scope}[shift={(-3.3,0)}]
  \node at (0,1.75) {(a) Successive bottlenecks};
  \node at (0,1.35) {$\mathbf1_{C_z}=\mathbf1_{C_w}=\mathbf1_{C_{zw}}=0$};
  \draw[openpath] (-2.35,0)
       .. controls (-1.8,.5) and (-1.2,.35) .. (-.9,0)
       .. controls (-.25,-.45) and (.4,.4) .. (.9,0)
       .. controls (1.45,-.35) and (1.9,.2) .. (2.35,0);
  \draw[obstacle] (-.9,0) circle (.34);
  \draw[obstacle] (.9,0) circle (.34);
  \fill (-2.35,0) circle (.045) node[left] {$u$};
  \fill (2.35,0) circle (.045) node[right] {$v$};
  \node at (-.9,-.65) {$D_z$};
  \node at (.9,-.65) {$D_w$};
  \node at (0,-1.16) {signed contribution $+1$};
 \end{scope}
 \begin{scope}[shift={(3.3,0)}]
  \node at (0,1.75) {(b) Alternative routes};
  \node at (0,1.35) {$\mathbf1_{C_z}=\mathbf1_{C_w}=1,\quad\mathbf1_{C_{zw}}=0$};
  \draw[openpath] (-2.35,0)
       .. controls (-1.35,.92) and (1.35,.92) .. (2.35,0);
  \draw[openpath] (-2.35,0)
       .. controls (-1.35,-.92) and (1.35,-.92) .. (2.35,0);
  \draw[obstacle] (0,.69) circle (.30);
  \draw[obstacle] (0,-.69) circle (.30);
  \fill (-2.35,0) circle (.045) node[left] {$u$};
  \fill (2.35,0) circle (.045) node[right] {$v$};
  \node[right=7pt] at (.3,.69) {$D_z$};
  \node[right=7pt] at (.3,-.69) {$D_w$};
  \node at (0,-1.16) {signed contribution $-1$};
 \end{scope}
\end{tikzpicture}
\caption{The two nonzero contributions to
$\mathbf1_C-\mathbf1_{C_z}-\mathbf1_{C_w}+\mathbf1_{C_{zw}}$.
Both panels have an open connection from $u$ to $v$, so $\mathbf1_C=1$.
On the left every connecting path uses each obstacle; closing either
disk breaks the connection. On the right each disk can be bypassed
separately, while their union blocks every connecting path. The events
refer to all paths in the configuration. The drawn paths show representative
geometries of the two events.}
\label{fig:two-obstacles}
\end{figure}

\subsection{The one-obstacle comparison}

The scalar--density three-point
function gives
\begin{equation}\label{prob:onehole}
 1-q_z(\varepsilon)
 =\CC\left(
 \frac{\varepsilon|u-v|}{|z-u||z-v|}
 \right)^{5/4}+O(\varepsilon^{5/4+11/15}),
 \qquad q_z(\varepsilon)=\lim_{a\downarrow0}q_z^a.
\end{equation}
The constants are locally uniform on separated configurations. The
quantity on the left is the probability, conditional on the two sites
being connected, that every connecting path uses the small disk. Thus
\eqref{prob:onehole} measures the chance that the disk is an unavoidable
bottleneck for the connection.
Apply Theorems~\ref{thm:scalarrow} and~\ref{thm:scalarjoint} to \eqref{eq:forcing} and \eqref{eq:three-input}. The scalar Cauchy error $O(\varepsilon^{11/15})$ is multiplied by the factor $\varepsilon^{5/4}$.

\subsection{The signed two-obstacle observable}

\begin{lemma}[Serial bottlenecks and alternative routes]
\label{prob:serialparallel}
At every mesh and for every pair of disjoint forbidden disks,
\begin{align}
 1-q_z^a-q_w^a+q_{zw}^a
 ={}&\mathbb P_a\bigl(C\setminus(C_z\cup C_w)\mid C\bigr)
 \notag\\
 &-\mathbb P_a\bigl((C_z\cap C_w)\setminus C_{zw}\mid C\bigr).
 \label{prob:inclusionexclusion}
\end{align}
The first event means that each disk separately destroys every connection.
The second means that either disk can be avoided separately, but their
union cannot be avoided.
\end{lemma}

\begin{proof}
The inclusions $C_{zw}\subseteq C_z\cap C_w\subseteq C$ give the
pointwise indicator identity
\[
 \mathbf1_C-\mathbf1_{C_z}-\mathbf1_{C_w}+\mathbf1_{C_{zw}}
 =\mathbf1_{C\setminus(C_z\cup C_w)}
  -\mathbf1_{(C_z\cap C_w)\setminus C_{zw}}.
\]
Take expectations and divide by $p_0^a$.
\end{proof}

\begin{theorem}[The two-obstacle interaction]
\label{prob:twohole}
For the signed difference in Lemma~\ref{prob:serialparallel}, remove the mesh at fixed positive $\varepsilon,\delta$ and set
\begin{equation}\label{prob:Ireg}
 \mathcal I_{\varepsilon,\delta}(z,w;u,v)
 =\varepsilon^{-5/4}\delta^{-5/4}
 \bigl[1-q_z(\varepsilon)-q_w(\delta)
                  +q_{zw}(\varepsilon,\delta)\bigr].
\end{equation}
The limit $\mathcal I=\lim_{\varepsilon,\delta\downarrow0}\mathcal I_{\varepsilon,\delta}$
exists jointly at arbitrary relative rates. On separated compact
configurations,
\begin{equation}\label{prob:rate}
 \mathcal I_{\varepsilon,\delta}=\mathcal I+
 O(\varepsilon^{11/15}+\delta^{11/15}).
\end{equation}
With
\begin{equation}\label{prob:crossratio}
 \eta=\frac{(z-v)(u-w)}{(z-w)(u-v)},
\end{equation}
the exact coefficient is
\begin{equation}\label{prob:Iformula}
 \mathcal I(z,w;u,v)=
 \CC^2|z-w|^{-5/2}
       \bigl(|f_0(\eta)|^2-\kk^2|f_1(\eta)|^2\bigr),
\end{equation}
where
\begin{align}
 f_0(\eta)&=[\eta(1-\eta)]^{-5/8}
 {}_2F_1\left(-\frac54,\frac34;\frac14;\eta\right),
 \label{prob:f0}\\
 f_1(\eta)&=[\eta(1-\eta)]^{-5/8}\eta^{3/4}
 {}_2F_1\left(-\frac12,\frac32;\frac74;\eta\right),
 \label{prob:f1}\\
 \kk&=\frac5{12}
 \left[\frac{\Gamma(1/4)}{\Gamma(3/4)}\right]^2.
 \label{prob:k}
\end{align}
The complete combination in \eqref{prob:Iformula} is independent of the
choice of continuation branch.
\end{theorem}

\begin{proof}
Let $\Phi_a=g_aS$ denote the canonically normalized cluster-sign field.
For two roots, averaging the cluster signs gives
$\mathbb E[\Phi_a(u)\Phi_a(v)]=g_a^2p_0^a$. For the two disjoint disks,
the exact forcing identity gives
\begin{align}
 &\mathbb E\bigl[\Eo_{a,\varepsilon}(z)
 \Eo_{a,\delta}(w)\Phi_a(u)\Phi_a(v)\bigr]
 \notag\\
 &\qquad =g_a^2\varepsilon^{-y}\delta^{-y}
 \bigl[p_0^a-\mathbb P_a(C_z)-\mathbb P_a(C_w)
                         +\mathbb P_a(C_{zw})\bigr].
 \label{prob:forcing}
\end{align}
Here the product of the two forcing weights closes their union because
their underlying sets of Bernoulli variables are disjoint. Divide
\eqref{prob:forcing} by the unforced two-point correlation. The
fixed-hole mesh limits, followed by the joint two-scalar construction,
then give
\begin{equation}\label{prob:fieldratio}
 \mathcal I(z,w;u,v)=
 \frac{\langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle}
      {\langle\Phi(u)\Phi(v)\rangle}.
\end{equation}
Theorem~\ref{thm:scalarrow}, applied to the two
slots by multilinear telescoping, gives \eqref{prob:rate}. These
pointwise two-root statements use the pointwise root-arm completion and
source-center continuity proved in Theorem~\ref{thm:scalarjoint}.

The map
\[
 g(\zeta)=\frac{(\zeta-v)(u-w)}{(\zeta-w)(u-v)}
\]
sends $w,u,v$ to $\infty,1,0$ and sends $z$ to $\eta$. The covariance factors
for the constructed scalar and density fields yield
\[
 \langle\Eo(z)\Eo(w)\Phi(u)\Phi(v)\rangle
 =|z-w|^{-2y}|u-v|^{-2x}
   \langle\Eo(\infty)\Phi(1)\Eo(\eta)\Phi(0)\rangle.
\]
Divide by $|u-v|^{-2x}$ and insert the mixed four-point theorem.
\end{proof}

\subsection{An explicit subleading connection asymptotic}

The exponent $3/2$ can now be detected in an ordinary connectivity
experiment with two obstacles. A single disk and two roots give the
known expression \eqref{prob:onehole}; the two-obstacle formula of Theorem~\ref{prob:twohole} supplies the additional test which detects the subleading field.

\begin{corollary}[A hole approaches a marked endpoint]
\label{prob:nearroot}\label{cor:near}
Fix three distinct points $z,w,u$, and put
\begin{align}
 Q_\rho(z,w;u)
 &=\frac{\rho^{5/4}}{2\pi}\int_0^{2\pi}
 \mathcal I(z,w;u,z+\rho e^{i\theta})\,d\theta,
 \label{prob:Q}\\
 A&=\CC^2\frac{|u-z|^{5/4}}
                    {|w-z|^{5/4}|u-w|^{5/4}},
 \label{prob:A}\\
 a_*&=\frac{u-w}{(w-z)(u-z)},\qquad
 b_* =\frac{5}{2(u-z)}-\frac{25}{8(w-z)}.
 \label{prob:ab}
\end{align}
Then, locally uniformly in the separated triple,
\begin{equation}\label{prob:expansion}
 Q_\rho=A\left[
 1-\kk^2|a_*|^{3/2}\rho^{3/2}
       +|b_*|^2\rho^2+O(\rho^{7/2})\right].
\end{equation}
In particular, the $\rho^{3/2}$ coefficient is nonzero and negative.
The limits defining $\mathcal I$ are taken first, at each fixed $\rho>0$;
only subsequently is $\rho$ sent to zero.
\end{corollary}

\begin{proof}
Translate $z$ to zero and abbreviate $U=u-z$, $W=w-z$ and
$s=\rho e^{i\theta}$. Then
\[
 \eta(s)=\frac{a_*s}{1-s/U},\qquad
 1-\eta(s)=\frac{1-s/W}{1-s/U},\qquad
 A=\CC^2|W|^{-2y}|a_*|^{-y}.
\]
Choose analytic powers near $s=0$, normalized to have value one there,
and define the two analytic germs
\begin{align}
 G_0(s)&=(1-s/U)^{5/4}(1-s/W)^{-5/8}
 {}_2F_1\left(-\frac54,\frac34;\frac14;\eta(s)\right),
 \label{prob:G0}\\
 G_1(s)&=(1-s/U)^{1/2}(1-s/W)^{-5/8}
 {}_2F_1\left(-\frac12,\frac32;\frac74;\eta(s)\right).
 \label{prob:G1}
\end{align}
Both equal one at zero. Direct substitution in \eqref{prob:Iformula}
gives the exact local identity
\begin{equation}\label{prob:germidentity}
 \frac{\rho^{5/4}\mathcal I(z,w;u,z+s)}{A}
 =|G_0(s)|^2-
   \kk^2|a_*|^{3/2}\rho^{3/2}|G_1(s)|^2.
\end{equation}
For $G(s)=\sum_{n\ge0}g_ns^n$ analytic in a fixed disk,
orthogonality of the angular exponentials gives
\begin{equation}\label{prob:angularparseval}
 \frac1{2\pi}\int_0^{2\pi}|G(\rho e^{i\theta})|^2\,d\theta
 =\sum_{n\ge0}|g_n|^2\rho^{2n}.
\end{equation}
The coefficient of $s$ in $G_0$ is
\[
 -\frac{5}{4U}+\frac{5}{8W}-\frac{15}{4}a_*
 =\frac{5}{2U}-\frac{25}{8W}=b_*.
\]
Consequently, the angular means of $|G_0|^2$ and $|G_1|^2$ are
$1+|b_*|^2\rho^2+O(\rho^4)$ and $1+O(\rho^2)$, respectively.
Applying these identities to \eqref{prob:germidentity} proves
\eqref{prob:expansion}.  On a compact set of separated triples
$(z,w,u)$, the denominators in $G_0$ and $G_1$ stay bounded away
from zero, and the argument of each hypergeometric germ stays in
one fixed disk about zero when $|s|$ is sufficiently small.
Choose one such radius for the whole compact set.  The germs and
their prefactors are bounded on a slightly larger common disk;
Cauchy's coefficient estimate then bounds the Taylor tails uniformly.
The angular-average remainders $O(\rho^4)$ and $O(\rho^2)$ above
consequently have constants uniform on that set.
\end{proof}

The exponent agrees with the one-cluster spectral description in \cite[(77), p.~26]{JS}; the weight $(77/96,77/96)$ also appeared in \cite[(2.7)]{PRS}. The formula above gives its coefficient for the disk-deletion connection experiment.

The quantity $Q_\rho$ is the rescaled angular average of the signed conditional-probability difference in \eqref{prob:inclusionexclusion}. Its explicit remainder follows from the analytic four-point formula. The obstacle limits are taken before the endpoint collision, as specified in Corollary~\ref{prob:nearroot}.

A Monte Carlo comparison of the signed formula in Theorem~\ref{prob:twohole} is given in Appendix~\ref{app:monte-carlo}.

\section{Conclusions}\label{sec:conclusions}
A circular obstacle measures where a connection is vulnerable. Retaining its full boundary record makes that response usable with other separated sources. The scalar Cauchy estimate, odd-parity screening, and positive three-point calibration yield the leading mixed fusion and the fixed-shape density-triple projection.

The six-tip calculation identifies the scalar response in each boundary-partition coordinate. Its stress variation and the eight-arm localization estimate establish the level-two null identities. These determine the mixed scalar--density four-point function, including its signed second conformal block.

The same null equations control the local angular modes of a collision. Their second scalar coefficient defines $\Psi$ with weights $(77/96,77/96)$. The fixed-contour and radial integral representations give joint convergence for every fixed finite collection of separated insertions, at arbitrary relative extraction radii. The error is $O_{\D'}(\sum_i r_i^{1/2})$, and subtraction of the quadratic density descendant improves it to $O_{\D'}(\sum_i r_i^{1/2+\gamma})$ for $0<\gamma<5/48$.

The two-point normalization
\[
 \langle\Psi(z)\Psi(w)\rangle=-\kk^2\CC^2|z-w|^{-77/24}
\]
is identified by a simultaneous two-radius calculation. The two-obstacle probability gives the same subleading coefficient a direct geometric interpretation, through the signed balance between successive bottlenecks and alternative routes. When the two scalar sources approach one another, their correlation with two density marks has a leading spin-two term. Proposition~\ref{prop:scalar-scalar-stress} identifies its exact coefficient and its agreement with the stress Ward correlation of Paper~I.

For the microscopic energy of Camia and Feng, Theorem~\ref{thm:energy-identification} compares any fixed number of separated insertions with the corresponding disk responses. The square-crossing measurement \eqref{cf:eq:square-ratio} recovers the same coefficient $k_a$ up to $o(1)$ using the pivotal probability of the central site. Here we prove that $k_a$ is bounded and nonnegative. Its convergence and the strict positivity of a limiting value are unresolved in this paper. The disk correlations satisfy the null identities, and the correlation of two disk responses with two densities takes both signs. Correlations containing only microscopic energies at separated points tend to zero along the full mesh sequence.

The finite-lattice experiment in Appendix~\ref{app:monte-carlo}
tests the disk observable and reproduces the predicted sign reversal
under rotation of the obstacle pair. The amplitudes continue to change
with the outer domain size; the sampled sizes do not yet show
saturation at the plane predictions.

Further steps toward a percolation field algebra include a domain Ward identity incorporating boundary variation, extension of the $\Psi$ construction to domains with holes, estimates for overlapping fusion regions, the construction and comparison of logarithmic fields, and control of complete expansions near the diagonals. A variation estimate for the untested second-mode record would give a stronger testing class than the source-distribution construction developed here. These questions connect the present local identities with the compatibility and convergence problems that arise in a full conformal field theory.

\appendix
\section{Leading projection of three density marks}
\label{odd:sec:triple}\label{sec:triple-projection}

The screening argument of Section~\ref{sec:leading-fusion} also applies when three nearby density marks initially belong to three different clusters. Their odd blocks are allowed
to merge during the exploration; only their total parity is relevant.
At leading order, the exterior sees the total odd mark carried by the
three roots. Throughout this appendix, $x=5/48$.

Fix three distinct complex numbers $\zeta_1,\zeta_2,\zeta_3$ in a bounded
set. We will show that the following limit exists:
\begin{equation}\label{odd:triple-amplitude}
 \mathcal C(\boldsymbol\zeta)
 =\lim_{R\to\infty}R^{2x}
   \langle\Phi(\zeta_1)\Phi(\zeta_2)\Phi(\zeta_3)\Phi(R)\rangle.
\end{equation}
The correlation at each finite $R$ is the fixed-distinct-point density
correlation constructed in \cite[Theorem~10.1]{StressPaper}. The limit will also
be independent of the direction in which the fourth root tends to
infinity. The proof uses its conformal covariance and the row projection \eqref{odd:physical-projection}.

\begin{proposition}[Leading triple projection]\label{odd:prop:triple}\label{prop:triple-main}
The limit \eqref{odd:triple-amplitude} exists and is symmetric in the
three arguments. For every $0<\gamma<x$ and $\rho\ll d$,
\begin{equation}\label{odd:triple-projection}
 \left\|\rho^{2x}\prod_{i=1}^3\Phi(z+\rho\zeta_i)
       -\mathcal C(\boldsymbol\zeta)\Phi(z)\right\|_{d,*}
 \le C_{\boldsymbol\zeta,\gamma}d^{-x}(\rho/d)^\gamma.
\end{equation}
The constants are uniform when the template stays in a bounded set and
its three points have a fixed positive mutual separation. All original
outgoing occupations, connections, and parity marks are retained.
\end{proposition}

\begin{proof}
Translation permits $z=0$. Choose $s=c\rho$ large enough to contain
three disjoint root disks of radii comparable with $\rho$, centered at
$\rho\zeta_i$. Their independent normalized root arms bound the local
packet row $\xi_\rho^a$ by
\begin{equation}\label{odd:triple-local-bound}
 \limsup_{a\downarrow0}\|\xi_\rho^a\|_{\var}
 \le C\rho^{2x}\rho^{-3x}=C\rho^{-x}.
\end{equation}
This is the same root-arm extraction used in
\eqref{odd:packet-norm}, now in three disjoint disks. The packet has
odd total parity, with one or three surviving odd blocks. Consequently
\eqref{odd:physical-projection} gives, with
$R_{\rho,d}^a=\xi_\rho^aK_{s,d}^a$,
\begin{equation}\label{odd:triple-local-projection}
 \limsup_{a\downarrow0}
 \|R_{\rho,d}^a-b_{\rho,d}^a F_d^a\|_{\var}
 \le Cd^{-x}(\rho/d)^\gamma,
 \qquad
 b_{\rho,d}^a=
 \frac{R_{\rho,d}^a(\one)}{m_d^a}.
\end{equation}
The coefficients are bounded by \eqref{odd:propagation} and will be
calibrated through their finite-mesh pairings.

For $D\ge20d$, finite partition gluing propagates the density reference
exactly: $F_d^aK_{d,D}^a=F_D^a$. Every row in the difference in
\eqref{odd:triple-local-projection} has odd total parity. Applying
\eqref{odd:propagation} and the one-arm ratio
\eqref{odd:arm-ratio} therefore yields
\begin{equation}\label{odd:triple-propagated-error}
 \limsup_{a\downarrow0}
 \|R_{\rho,D}^a-b_{\rho,d}^a F_D^a\|_{\var}
 \le CD^{-x}(\rho/d)^\gamma.
\end{equation}
For a unit complex number $u$, test the last equation with the
remote density at $2Du$, multiplied by $D^x$. As in
\eqref{odd:detector-bound}, this completion has bounded supremum norm,
and its pairing with $F_D^a$ tends to
$2^{-2x}D^{-x}>0$. Denote the finite-mesh ratio of its pairings with
$R_{\rho,D}^a$ and $F_D^a$ by $A_D^a(u)$. From
\eqref{odd:triple-propagated-error},
\begin{equation}\label{odd:triple-detector-comparison}
 \limsup_{a\downarrow0}|A_D^a(u)-b_{\rho,d}^a|
 \le C(\rho/d)^\gamma.
\end{equation}
At each fixed positive geometry, the even-partition sum of Paper~I \cite[Theorem~10.1 and Lemma~11.1]{StressPaper} gives the
limit
\begin{equation}\label{odd:triple-detector-limit}
 A_D(u)=\rho^{2x}(2D)^{2x}
 \left\langle\prod_{i=1}^3\Phi(\rho\zeta_i)\Phi(2Du)\right\rangle.
\end{equation}

For any $D,D'\ge20d$ and any unit $u,u'$, compare their finite-mesh
ratios to the \emph{same} $b_{\rho,d}^a$ in
\eqref{odd:triple-detector-comparison}, and then remove the mesh. This
gives
\[
 |A_D(u)-A_{D'}(u')|\le C(\rho/d)^\gamma.
\]
Letting $d\to\infty$ at fixed $\rho$ proves a common far-root limit,
independent of direction. Dilation covariance of the density field
\cite[Theorem~10.1]{StressPaper} rewrites
\eqref{odd:triple-detector-limit} as
\[
 A_D(u)=(2D/\rho)^{2x}
 \left\langle\prod_{i=1}^3\Phi(\zeta_i)\Phi((2D/\rho)u)\right\rangle.
\]
Thus the common limit is
$\mathcal C(\boldsymbol\zeta)$ in \eqref{odd:triple-amplitude},
independently of $\rho$.

For the fixed cut $d$, first fix $D\ge20d$, take
the mesh upper limit in
\eqref{odd:triple-detector-comparison}, and then send $D\to\infty$.
The triangle inequality gives
\[
 \limsup_{a\downarrow0}
 |b_{\rho,d}^a-\mathcal C(\boldsymbol\zeta)|
 \le C(\rho/d)^\gamma.
\]
Since $\|F_d^a\|_{\var}=m_d^a\to c_\Phi d^{-x}$, substitution into
\eqref{odd:triple-local-projection} proves
\eqref{odd:triple-projection}.  Symmetry follows from the finite
four-density correlation.  On a compact set of separated bounded
templates, choose one radius smaller than a fixed fraction of the
minimum distance between the three template points.  The three root
disks, the arm-ratio bounds, and the screening constants can then be
chosen uniformly.  In particular, the detector comparison has the
same $C(\rho/d)^\gamma$ bound for every template in that set.
Taking the far-root limit in this inequality preserves this common
bound, and substituting it into the local projection proves the stated
uniformity.
\end{proof}

\section{A Monte Carlo comparison}
\label{app:monte-carlo}

The two-obstacle formula distinguishes two ways of keeping a connection
alive. Rotating the line between the obstacles changes the balance
between successive bottlenecks and alternative routes. We test this
dependence directly on finite triangular lattices.
The simulation samples the disk observable of Theorem~\ref{prob:twohole}. Measuring $k_a$ would require sampling the microscopic energy \eqref{cf:eq:source} at the same mesh.

\subsection{A comparison independent of normalization}

Use the connection probabilities of \eqref{prob:q}. Dividing the
two-obstacle response of Theorem~\ref{prob:twohole} by the product of
the two one-obstacle responses in \eqref{prob:onehole} cancels
$C_\circ$ and the leading powers of the disk radii. The resulting
plane prediction is
\begin{equation}\label{eq:mc-ratio}
 \lim_{\varepsilon,\delta\downarrow0}\lim_{a\downarrow0}
 \frac{1-q_z^a-q_w^a+q_{zw}^a}
      {(1-q_z^a)(1-q_w^a)}
 =
 |\eta(1-\eta)|^{5/4}
 \bigl(|f_0(\eta)|^2-\mathfrak k^2|f_1(\eta)|^2\bigr).
\end{equation}
The blocks and cross ratio are those of \eqref{prob:Iformula}--\eqref{prob:f1}
and \eqref{prob:crossratio}. For marked sites $u=1$, $v=-1$, we use
two arrangements of obstacle centers:
\[
 (z,w)=(-1/4,1/4),\qquad
 (z,w)=(-i/4,i/4).
\]
Their cross ratios are $-9/16$ and $1/2+15i/16$, respectively.
The corresponding predictions in \eqref{eq:mc-ratio} are
$2.5130414637$ and $-2.9651524071$.

\subsection{Sampling and results}

We sample independent site colors with open probability $1/2$ on
the triangular lattice
$\{(i+j/2,\sqrt3\,j/2):i,j\in\mathbb Z\}$ inside a disk of radius $L$.
Paths use only the sampled vertices inside this disk, with no boundary identifications. The marked sites are $(D,0)$ and $(-D,0)$;
the two obstacle centers are $(\mp D/4,0)$ or $(0,\mp D/4)$, and both
obstacles have radius $r$. Rescaling by $D$ gives mesh $1/D$, obstacle
radius $r/D$, and outer radius $L/D$.

The two marked sites are fixed open. This conditioning multiplies
all four connection probabilities by the same factor, which cancels
from \eqref{eq:mc-ratio}. Each configuration is used for the original
connection and for the three disk deletions. We count the two
nonzero signed events directly using Lemma~\ref{prob:serialparallel}.
Let $n_C$ count original connections, let $n_z,n_w$ count connections
destroyed by the corresponding single disk, and let $n_{\rm s},n_{\rm p}$
count successive-bottleneck and alternative-route configurations.
The estimator is
\begin{equation}\label{eq:mc-estimator}
 \widehat R=\frac{n_C(n_{\rm s}-n_{\rm p})}{n_z n_w}.
\end{equation}
The five categories of a connected configuration are survival after
both deletions, loss only after the first deletion, loss only after the
second, successive bottlenecks, and alternative routes. For each run,
we draw $n_C$ independent category labels with probabilities equal to
their observed relative frequencies and recompute \eqref{eq:mc-estimator}.
The empirical $2.5\%$ and $97.5\%$ quantiles of $30\,000$ such resamples
form the intervals in Table~\ref{tab:mc-results}. This bootstrap
calculation keeps the dependence between the numerator and denominators.

The six unstarred parameter sets in the table were fixed after a pilot run of
$20\,000$ configurations. Two further controls were selected to
examine the boundary dependence seen in those runs. The production
and follow-up runs contain $3.1$ million independent configurations
in total, each tested in both arrangements. The pilot is excluded
from Table~\ref{tab:mc-results}. The connectivity implementation was
checked on $10\,000$ fully sampled configurations against a separate
depth-first search, including all disk deletions and the exact
indicator identity \eqref{prob:inclusionexclusion}.

\begin{table}[!ht]
\centering
\small
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}crrrrcc@{}}
\toprule
Run & $D$ & $r$ & $L/D$ & $N/10^3$
 & $\widehat R_{\parallel}$ & $\widehat R_{\perp}$\\
\midrule
1 & 24 & 2.75 & 4 & 500 & $1.816\ [1.702,1.928]$ & $-1.896\ [-2.081,-1.713]$\\
2 & 24 & 2.75 & 8 & 500 & $2.182\ [2.040,2.321]$ & $-2.455\ [-2.694,-2.219]$\\
3$^*$ & 24 & 2.75 & 16 & 200 & $2.672\ [2.408,2.928]$ & $-3.060\ [-3.538,-2.607]$\\
4 & 48 & 5.5 & 4 & 300 & $1.722\ [1.560,1.880]$ & $-1.680\ [-1.915,-1.453]$\\
5 & 24 & 1.75 & 4 & 500 & $1.794\ [1.590,1.994]$ & $-2.100\ [-2.423,-1.784]$\\
6 & 48 & 3.5 & 4 & 500 & $1.893\ [1.664,2.122]$ & $-1.996\ [-2.348,-1.659]$\\
7 & 72 & 5.25 & 4 & 300 & $1.883\ [1.562,2.201]$ & $-1.395\ [-1.821,-0.988]$\\
8$^*$ & 24 & 1.75 & 8 & 300 & $2.038\ [1.697,2.380]$ & $-2.297\ [-2.857,-1.754]$\\
\bottomrule
\end{tabular}
\caption{Finite-lattice ratios with $95\%$ sampling intervals.
The plane predictions are $2.5130414637$ for the parallel arrangement
and $-2.9651524071$ for the perpendicular arrangement.
Stars mark the two follow-up controls.}
\label{tab:mc-results}
\end{table}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=.62cm,y=1cm,font=\small]
\begin{scope}[xshift=0cm]
\draw[black!15] (.5,0.33333)--(8.5,0.33333);
\node[left] at (.4,0.33333) {$ 1.5 $};
\draw[black!15] (.5,1.16667)--(8.5,1.16667);
\node[left] at (.4,1.16667) {$ 2 $};
\draw[black!15] (.5,2.00000)--(8.5,2.00000);
\node[left] at (.4,2.00000) {$ 2.5 $};
\draw[black!15] (.5,2.83333)--(8.5,2.83333);
\node[left] at (.4,2.83333) {$ 3 $};
\draw (.5,3.12)--(.5,0)--(8.5,0);
\node at (4.5,3.6) {Parallel};
\draw[densely dashed,thick] (.5,2.02174)--(8.5,2.02174);
\draw[blue!65!black,thick] (1,0.66958)--(1,1.04621);
\draw[blue!65!black,thick] (0.88,0.66958)--(1.12,0.66958) (0.88,1.04621)--(1.12,1.04621);
\fill[blue!65!black] (1,0.85965) circle (2pt);
\node[below] at (1,-.04) {1};
\draw[blue!65!black,thick] (2,1.23308)--(2,1.70140);
\draw[blue!65!black,thick] (1.88,1.23308)--(2.12,1.23308) (1.88,1.70140)--(2.12,1.70140);
\fill[blue!65!black] (2,1.47031) circle (2pt);
\node[below] at (2,-.04) {2};
\draw[blue!65!black,thick] (3,1.84661)--(3,2.71333);
\draw[blue!65!black,thick] (2.88,1.84661)--(3.12,1.84661) (2.88,2.71333)--(3.12,2.71333);
\fill[blue!65!black] (3,2.28703) circle (2pt);
\node[below] at (3,-.04) {3*};
\draw[blue!65!black,thick] (4,0.43333)--(4,0.96695);
\draw[blue!65!black,thick] (3.88,0.43333)--(4.12,0.43333) (3.88,0.96695)--(4.12,0.96695);
\fill[blue!65!black] (4,0.70332) circle (2pt);
\node[below] at (4,-.04) {4};
\draw[blue!65!black,thick] (5,0.48299)--(5,1.15727);
\draw[blue!65!black,thick] (4.88,0.48299)--(5.12,0.48299) (4.88,1.15727)--(5.12,1.15727);
\fill[blue!65!black] (5,0.82256) circle (2pt);
\node[below] at (5,-.04) {5};
\draw[blue!65!black,thick] (6,0.60746)--(6,1.37019);
\draw[blue!65!black,thick] (5.88,0.60746)--(6.12,0.60746) (5.88,1.37019)--(6.12,1.37019);
\fill[blue!65!black] (6,0.98851) circle (2pt);
\node[below] at (6,-.04) {6};
\draw[blue!65!black,thick] (7,0.43623)--(7,1.50139);
\draw[blue!65!black,thick] (6.88,0.43623)--(7.12,0.43623) (6.88,1.50139)--(7.12,1.50139);
\fill[blue!65!black] (7,0.97170) circle (2pt);
\node[below] at (7,-.04) {7};
\draw[blue!65!black,thick] (8,0.66176)--(8,1.79947);
\draw[blue!65!black,thick] (7.88,0.66176)--(8.12,0.66176) (7.88,1.79947)--(8.12,1.79947);
\fill[blue!65!black] (8,1.23081) circle (2pt);
\node[below] at (8,-.04) {8*};
\node at (4.5,-.65) {Run in Table~\ref{tab:mc-results}};
\end{scope}
\begin{scope}[xshift=7.4cm]
\draw[black!15] (.5,0.20690)--(8.5,0.20690);
\node[left] at (.4,0.20690) {$ -3.5 $};
\draw[black!15] (.5,0.72414)--(8.5,0.72414);
\node[left] at (.4,0.72414) {$ -3 $};
\draw[black!15] (.5,1.24138)--(8.5,1.24138);
\node[left] at (.4,1.24138) {$ -2.5 $};
\draw[black!15] (.5,1.75862)--(8.5,1.75862);
\node[left] at (.4,1.75862) {$ -2 $};
\draw[black!15] (.5,2.27586)--(8.5,2.27586);
\node[left] at (.4,2.27586) {$ -1.5 $};
\draw[black!15] (.5,2.79310)--(8.5,2.79310);
\node[left] at (.4,2.79310) {$ -1 $};
\draw (.5,3.12)--(.5,0)--(8.5,0);
\node at (4.5,3.6) {Perpendicular};
\draw[densely dashed,thick] (.5,0.76019)--(8.5,0.76019);
\draw[red!65!black,thick] (1,1.67489)--(1,2.05539);
\draw[red!65!black,thick] (0.88,1.67489)--(1.12,1.67489) (0.88,2.05539)--(1.12,2.05539);
\fill[red!65!black] (1,1.86619) circle (2pt);
\node[below] at (1,-.04) {1};
\draw[red!65!black,thick] (2,1.04060)--(2,1.53175);
\draw[red!65!black,thick] (1.88,1.04060)--(2.12,1.04060) (1.88,1.53175)--(2.12,1.53175);
\fill[red!65!black] (2,1.28816) circle (2pt);
\node[below] at (2,-.04) {2};
\draw[red!65!black,thick] (3,0.16744)--(3,1.13039);
\draw[red!65!black,thick] (2.88,0.16744)--(3.12,0.16744) (2.88,1.13039)--(3.12,1.13039);
\fill[red!65!black] (3,0.66194) circle (2pt);
\node[below] at (3,-.04) {3*};
\draw[red!65!black,thick] (4,1.84700)--(4,2.32498);
\draw[red!65!black,thick] (3.88,1.84700)--(4.12,1.84700) (3.88,2.32498)--(4.12,2.32498);
\fill[red!65!black] (4,2.09004) circle (2pt);
\node[below] at (4,-.04) {4};
\draw[red!65!black,thick] (5,1.32057)--(5,1.98157);
\draw[red!65!black,thick] (4.88,1.32057)--(5.12,1.32057) (4.88,1.98157)--(5.12,1.98157);
\fill[red!65!black] (5,1.65502) circle (2pt);
\node[below] at (5,-.04) {5};
\draw[red!65!black,thick] (6,1.39913)--(6,2.11182);
\draw[red!65!black,thick] (5.88,1.39913)--(6.12,1.39913) (5.88,2.11182)--(6.12,2.11182);
\fill[red!65!black] (6,1.76276) circle (2pt);
\node[below] at (6,-.04) {6};
\draw[red!65!black,thick] (7,1.94340)--(7,2.80591);
\draw[red!65!black,thick] (6.88,1.94340)--(7.12,1.94340) (6.88,2.80591)--(7.12,2.80591);
\fill[red!65!black] (7,2.38441) circle (2pt);
\node[below] at (7,-.04) {7};
\draw[red!65!black,thick] (8,0.87183)--(8,2.01303);
\draw[red!65!black,thick] (7.88,0.87183)--(8.12,0.87183) (7.88,2.01303)--(8.12,2.01303);
\fill[red!65!black] (8,1.45105) circle (2pt);
\node[below] at (8,-.04) {8*};
\node at (4.5,-.65) {Run in Table~\ref{tab:mc-results}};
\end{scope}
\end{tikzpicture}
\caption{The signed ratios in Table~\ref{tab:mc-results}.
Error bars give the sampling intervals; dashed lines give
\eqref{eq:mc-ratio}. Runs 1--3 increase the outer radius at fixed
mesh and obstacle size.}
\label{fig:mc-comparison}
\end{figure}

All sixteen run--arrangement estimates have the sign predicted by
\eqref{eq:mc-ratio}. The boundary comparison in runs 1--3 is particularly
informative. At fixed $D=24$ and $r=2.75$, increasing $L/D$ from $4$
to $8$ to $16$ changes the parallel estimate from $1.816$ to $2.182$
to $2.672$, and the perpendicular estimate from $-1.896$ to $-2.455$
to $-3.060$. Both amplitudes continue to change substantially as the
domain grows. These data show the predicted sign reversal, but not
yet saturation at the plane predictions.

The smaller-obstacle and finer-mesh runs preserve the sign reversal,
while their amplitudes at $L/D=4$ show substantial finite-domain effects
and a nonmonotone mesh dependence. Figure~\ref{fig:mc-comparison}
displays these effects alongside the sampling intervals. These runs
provide an independent finite-lattice comparison with the signed
formula. A quantitative continuum extrapolation would require further
control of the three scale ratios $1/r$, $r/D$, and $D/L$.
The accompanying simulation archive contains the source code, all
category counts, run parameters, random seeds, and analysis scripts.

\section{Use of generative AI}
The author conceived the research program before using generative AI. ChatGPT 6 (OpenAI) assisted extensively with proof strategies, mathematical arguments, calculations, and the drafting and revision of the manuscript. The author used Claude Fable 5.2 Max (Anthropic) for partial checks of selected arguments and calculations. The author takes responsibility for the manuscript.

\equationalias{eq:triple-amplitude-main}{odd:triple-amplitude}
\equationalias{eq:triple-main}{odd:triple-projection}
\equationalias{eq:main-K}{six:Kdisk}
\equationalias{eq:joint-two-main}{jp:eq:joint-psi-two-point}
\equationalias{eq:near-constants}{prob:ab}
\equationalias{eq:main-near}{prob:expansion}

\end{document}